\documentclass[10pt]{amsart}
\usepackage{mathtools,amssymb}
\usepackage[scr=boondox]{mathalfa}
\usepackage{booktabs,longtable,tabularx,array}
\usepackage{enumitem,needspace,setspace,etoolbox}
\setlist[enumerate]{font=\normalfont}
\usepackage[a4paper,left=2.8cm,right=2.8cm,top=3cm,bottom=3cm]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}
\AddToHook{cmd/subsection/before}{\Needspace{4\baselineskip}}
\AddToHook{cmd/subsubsection/before}{\Needspace{6\baselineskip}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{condition}[theorem]{Condition}
\newcommand{\breakbeforetarget}[1]{\AddToHook{env/#1/before}{\Needspace{3\baselineskip}}}
\forcsvlist{\breakbeforetarget}{theorem,proposition,lemma,corollary,maintheorem,definition,condition}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Out}{Out}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\PSU}{PSU}
\DeclareMathOperator{\Hom}{Hom}
\newcommand{\Cent}{\mathrm{C}}
\newcommand{\Norm}{\mathrm{N}}
\newcommand{\Zent}{\mathrm{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Qab}{{\mathbb{Q}^{\mathrm{ab}}}}
\makeatletter
\patchcmd{\@tocline}{\hfil\hbox}
  {\nobreak\leaders\hbox{\normalfont\kern.25em.\kern.25em}\hfill\hbox}
  {}{}
\patchcmd{\abstract}{\leftmargin3pc}{\leftmargin4.5pc}{}{}
\newcounter{proofstep}
\newcommand{\proofstep}[1]{\stepcounter{proofstep}\if@inlabel\else\par\medskip\fi\noindent\textbf{Step~\arabic{proofstep}.}\ #1\par\nobreak\medskip\nobreak}
\newcommand{\proofcase}[2]{\if@inlabel\else\par\medskip\fi\noindent\textbf{Case~#1.}\ #2\par\nobreak\medskip\nobreak}
\makeatother
\numberwithin{equation}{section}
\numberwithin{table}{section}
\hypersetup{pdftitle={Feit's conjecture on character conductors}}
\allowdisplaybreaks
\renewcommand{\le}{\leqslant}

\renewcommand{\ge}{\geqslant}

\makeatletter
\expandafter\let\expandafter\oldproof\csname\string\proof\endcsname
\let\oldendproof\endproof
\renewenvironment{proof}[1][\proofname]{\setcounter{proofstep}{0}\oldproof[#1]}{\oldendproof}
\makeatother
\title{Feit's conjecture on character conductors}
\date{}
\begin{document}
\begin{abstract}
Let $G$ be a finite group, let $\chi$ be an irreducible complex
character of $G$, and let
$c(\chi)=\min\{m\in\Z_{>0}:\Q(\chi)\subseteq\Q(\exp(2\pi i/m))\}$. We prove
a well-known conjecture of Walter Feit from 1967 that $G$ contains an
element of order $c(\chi)$. We introduce a new condition on
quasisimple groups and prove a variant of
the reduction theorem in [R.~Boltje, A.~Kleshchev, G.~Navarro and
P.~H.~Tiep, \emph{A reduction theorem for the Feit conjecture},
J.~Eur.\ Math.\ Soc.\ (2025)]. We then verify
this condition for the universal covering groups of all nonabelian
finite simple groups.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\setcounter{tocdepth}{2}

\section{Introduction}
Let $G$ be a finite group, and let $\Irr(G)$ be the set of irreducible
complex characters of $G$. The \emph{field of values} $\Q(\chi)$ of
$\chi\in\Irr(G)$ is the field generated over $\Q$ by the values of
$\chi$. Each value $\chi(g)$ is a sum of roots of unity whose orders
divide the order of $g$. Writing $\zeta_m=\exp(2\pi i/m)$, we
therefore have $\Q(\chi)\subseteq\Q(\zeta_e)$, where $e$ is the
exponent of $G$. The \emph{conductor} $c(K)$ of a subfield $K$ of a
cyclotomic field is the least positive integer $m$ such that
$K\subseteq\Q(\zeta_m)$, and the conductor $c(\chi)$ of $\chi$ is that
of $\Q(\chi)$. It is a standard fact that $c(\chi)$ divides $e$. Walter Feit asked in 1967
\cite[p.~41]{Feit1967} whether, more strongly, $G$ must contain an
element of order $c(\chi)$. This question became well known as \emph{Feit's
conjecture}. In the present work, we answer it in the affirmative.

\begin{maintheorem}[Feit's conjecture]\label{thm:feit-conjecture}
Let $G$ be a finite group and let $\chi\in\Irr(G)$. Then $G$
contains an element of order $c(\chi)$.
\end{maintheorem}

Early results relating fields of values to orders of elements are due
to Burnside and Blichfeldt. Burnside showed in the 1911 edition of the
classic monograph \cite[\S 254, Theorem~X, p.~347]{Burnside1911}
that if, for each of several distinct primes, some value of $\chi$
generates a field whose conductor is a power of that prime, then $G$
contains an element whose order is the product of these prime powers.
Blichfeldt had proved a special case \cite[Theorem~13]{Blichfeldt1904}
of this theorem in 1904, for elements of two distinct odd prime orders
under a condition on their eigenvalues. Richard Brauer gave a short proof of this
theorem and generalised it in 1962
\cite[\S 4]{Brauer1964}. In his famous 1963 list of problems, now
known as \emph{Brauer's Problems}, Brauer posed the following
Problem~41 \cite[p.~161]{Brauer1963}, a question related to this
theorem, and wrote that he could not answer it. Let $p$, $q$ and $r$
be distinct primes, and suppose that $G$ has an irreducible character
$\chi$ and elements $x$, $y$ and $z$ such that $\chi(x)$, $\chi(y)$
and $\chi(z)$ are irrational, with
\[
 \chi(x)\in\Q\bigl(\sqrt{\pm qr}\bigr),\qquad
 \chi(y)\in\Q\bigl(\sqrt{\pm pr}\bigr),\qquad
 \chi(z)\in\Q\bigl(\sqrt{\pm pq}\bigr).
\]
Does $G$ contain an element of order $pqr$? The three values generate
quadratic subfields of $\Q(\chi)$ whose conductors are divisible by
$qr$, $pr$ and $pq$. These conductors are not prime powers, and
Burnside's theorem does not apply. However, $pqr$
divides $c(\chi)$, and a power of an element of order $c(\chi)$ has
order $pqr$. By Theorem~\ref{thm:feit-conjecture}, the answer to Brauer's
Problem~41 is therefore positive. A direct elementary proof of this is given in the recent
paper \cite[Corollary~B]{Zhang2026Brauer}, where only two of the three irrational values are needed. When proposing his Problem~41, Brauer \cite[p.~161]{Brauer1963} remarked:
``If the answer should be affirmative, various generalizations could be
tried.'' Indeed, Feit's conjecture itself is a generalisation of
Brauer's Problem~41. Feit referred to this problem when he asked
his question in \cite{Feit1967}. In 1979, before the classification of
finite simple groups was complete, he gave a talk at the
\emph{Santa Cruz Conference on Finite Groups} on how deeply the
classification would affect questions in the theory of modular
representations and related areas. In the published version of this talk, he stated the question again
\cite[3.2(b)]{Feit1980}, among those well-known problems that he expected the
classification to make accessible.

Feit's conjecture has been established in many special cases over the
past half century. Gow \cite{Gow1981} settled the case of groups of odd order by
continuing Brauer's argument \cite{Brauer1964}. For solvable groups, Feit's conjecture was
proved independently by Amit and Chillag
\cite{AmitChillag1986} and by Ferguson and Turull
\cite{FergusonTurull1986}, who showed more generally that $G$ contains
an element of order $c(\chi)$ whenever $G$ is $\pi$-solvable, where
$\pi$ is the set of prime divisors of $\chi(1)$. Ferguson and Turull \cite[Theorem~A]{FergusonTurull1987} then treated the
groups whose nonabelian composition factors are minimal simple groups. In a further paper
\cite{FergusonTurull1986Brauer}, they studied the generalisation of
Brauer's Problem~41 that asks for an element of order $m$ whenever $m$ divides
$c(\chi)$ and has at most three prime divisors. For characters of odd
degree, they showed that this question has a positive answer for $G$ if a
condition holds for the perfect central extensions of the nonabelian
simple groups involved in $G$, and they
checked this condition for the alternating groups, the sporadic groups
and Thompson's $N$-groups. After the work of Ferguson
and Turull, the conjecture saw little progress for more than 30 years,
as noted in \cite[\S 1]{BKNT} and \cite[\S 1]{Tapp}. Very
recently, Hung, Tiep and Zalesski \cite[Theorem~C]{HungTiepZalesski2025}
have established Feit's conjecture for the characters of prime degree.
By \cite[Theorem~D]{Zhang2026Brauer}, the group $G$ contains an element of order $m$ for every divisor
$m$ of $c(\chi)$ with at most six prime divisors. This answers the question of Ferguson and Turull in the
affirmative and proves Feit's conjecture if $c(\chi)$ has at most six prime divisors. By
\cite[Theorem~E]{Zhang2026Brauer}, the conjecture also holds if the Galois group of $\Q(\chi)$ over $\Q$
has at most one noncyclic Sylow subgroup.

Theorem~\ref{thm:feit-conjecture} is elementary when $\chi$ is linear. If $\chi$
is induced from a character $\psi$ of a proper subgroup, then
$\Q(\chi)\subseteq\Q(\psi)$, and this inclusion implies that $c(\chi)$
divides $c(\psi)$. By induction on the order of the group, the
theorem therefore holds for induced characters. Recall that a character is
\emph{primitive} if it is not induced from a character of a proper
subgroup. The difficulty lies in the primitive characters of degree
greater than $1$.

Boltje, Kleshchev, Navarro and Tiep \cite{BKNT} addressed this
difficulty by comparing a primitive character $\chi$ with characters
of proper subgroups. Suppose that $\chi(1)>1$ and that a proper subgroup $H$ has an
irreducible character $\psi$ with $\Q(\psi)=\Q(\chi)$. Then
$c(\psi)=c(\chi)$, and by induction $H$ contains an element of order
$c(\chi)$. To find such characters, they introduced the \emph{inductive Feit condition}
\cite[Definition~3.1]{BKNT} on nonabelian simple groups, and they proved
\cite[Corollary~B]{BKNT} that Feit's conjecture holds for a finite group if every nonabelian
simple group involved in it satisfies this condition. Roughly speaking,
for each irreducible character of the universal covering group of the
simple group, the condition asks for a proper self-normalising subgroup
and a character of it with the same field of values and the
same behaviour under group automorphisms and Galois automorphisms. The inductive
Feit condition builds on the inductive McKay condition and its Galois
version, and Malle, Navarro and Tiep \cite[\S 6.4]{MalleNavarroTiep2026}
explicitly call Feit's conjecture a ``well-known old conjecture'' that
``can be seen as global/local''. Isaacs likewise places Feit's conjecture beside the
global/local conjectures. In the preface of his book on characters of
solvable groups \cite[p.~x]{Isaacs2018}, he says: ``Other outstanding
general problems, such as the Alperin weight conjecture and the Feit
question on fields of character values, have also been settled for
solvable groups.''

For nonabelian simple groups, Boltje, Kleshchev, Navarro and Tiep
verified the inductive Feit condition for the alternating and sporadic
groups, for the
groups $\PSL_2(q)$ with $q$ a power of $2$ or an odd power of an odd
prime, and for the Ree groups ${}^2G_2(q)$. Tapp \cite{Tapp} then proved it for the
Suzuki groups and for the rest of the groups $\PSL_2(q)$.
For the universal covering groups of all nonabelian simple groups, we directly verify
Condition~\ref{cond:quasisimple-groups}, which is a variant of the
inductive Feit condition and still sufficient for proving Feit's conjecture.

The new condition differs from the inductive Feit condition mainly in
three ways: the character of the subgroup may have a larger field of
values, the subgroup need not be self-normalising, and only
nilpotent groups of outer automorphisms are considered. We show
in Theorem~\ref{thm:reduction-to-universal-covering-groups} that Feit's conjecture holds for a finite
group if the universal covering group of every nonabelian simple
group involved in it satisfies the new
condition.

The verification of the new condition uses the classification of finite
simple groups. For the alternating groups and the sporadic groups, we extend the argument of
\cite[Theorem~A]{Zhang2026Brauer} and deduce from Brauer's induction theorem that some proper subgroup has a
linear character with the required properties. Most of the present work is devoted to
the simple groups of Lie type, where the main difficulty is usually caused by
the field automorphisms. To overcome this difficulty, we use the
Lang--Steinberg theorem to construct extensions of characters with
sufficiently small fields of values.

\section{Reduction to simple groups}\label{sec:reduction-to-simple-groups}

In this section, we show that Feit's conjecture holds for a finite group $G$ if the universal
covering group of every nonabelian simple group involved in $G$ satisfies Condition~\ref{cond:quasisimple-groups}. This is a variant of the reduction theorem of Boltje, Kleshchev, Navarro and Tiep \cite[Corollary~B]{BKNT}. Here a group is \emph{involved} in $G$ if it is isomorphic to a quotient of a subgroup of $G$. As in the
proof of \cite[Corollary~4.8]{BKNT}, we argue by induction on $|G|$. For a character
$\chi\in\Irr(G)$ that is not linear, we look for a proper subgroup $U$ of $G$ and a character
$\psi\in\Irr(U)$ with $\Q(\chi)\subseteq\Q(\psi)$. For this purpose, we define a relation between
an irreducible character of a finite group $N$ and an irreducible character of a proper subgroup
of $N$. In the proof of Theorem~\ref{thm:reduction-to-universal-covering-groups}, the group $N$ is a direct product of copies of the universal
covering group of a nonabelian simple group involved in $G$.

Let $\Qab$ be the subfield of $\C$ generated by all roots of unity and let
$\mathcal{G}=\Gal(\Qab/\Q)$. For a subfield $K$ of $\Qab$, let $\mathcal{G}_K=\Gal(\Qab/K)$. The
group $\mathcal{G}$ acts on the characters of a finite group by
$\chi^\sigma(x)=\sigma(\chi(x))$ for $\sigma\in\mathcal{G}$. For positive integers $k$ and $m$,
we have
\begin{equation}\label{eq:intersection-of-cyclotomic-fields}
 \Q(\zeta_k)\cap\Q(\zeta_m)=\Q(\zeta_{\gcd(k,m)}).
\end{equation}
In particular, if $\Q(\chi)\subseteq\Q(\zeta_m)$ for a character $\chi$ of a finite group, then
$c(\chi)$ divides $m$.

Let $N$ be a normal subgroup of a finite group $A$ and let $\theta\in\Irr(N)$. For $g\in A$ and
$a\in\Aut(N)$, we define characters $\theta^g$ and $\theta^a$ of $N$ by
$\theta^g(x)=\theta(gxg^{-1})$ and $\theta^a(x)=\theta(a(x))$ for $x\in N$. We denote
stabilisers by subscripts. The characters of a quotient of $A$ are regarded as characters of $A$ by inflation.

\subsection{A relation between character triples}

Let $N$ be a finite group. For $y\in N$, let $\operatorname{Int}(y)$ be the inner automorphism
$x\mapsto yxy^{-1}$ of $N$, and let $\operatorname{Inn}(N)$ be the group of inner automorphisms.
For a subgroup $R$ of $\Aut(N)$, let $M=\operatorname{Int}^{-1}(R)$. The group $R$ stabilises $M$.
Let $N\rtimes R$ be the semidirect product with the multiplication $(x,r)(y,s)=(x\,r(y),rs)$.
The map $m\mapsto(m^{-1},\operatorname{Int}(m))$ is a homomorphism from $M$ to $N\rtimes R$, and
its image centralises $N$. Therefore the map
\begin{equation}\label{eq:homomorphism-to-the-semidirect-product}
 j\colon N\times M\to N\rtimes R,\qquad
 j(x,m)=(xm^{-1},\operatorname{Int}(m)),
\end{equation}
is a homomorphism. Its kernel is $\{(z,z):z\in\Zent(N)\}$, and its image is
$N\rtimes\operatorname{Int}(M)$. We have
\begin{equation}\label{eq:conjugation-in-the-semidirect-product}
 (1,r)\,j(x,m)\,(1,r)^{-1}=j(r(x),r(m))
 \qquad\text{for $r\in R$, $x\in N$ and $m\in M$.}
\end{equation}
For $\theta\in\Irr(N)$ and $\alpha\in\Irr(M)$, let $\theta\times\overline{\alpha}$ be the
irreducible character of $N\times M$ with the value $\theta(x)\overline{\alpha(m)}$ at $(x,m)$.

Let $A$ be a finite group that contains $N$ as a normal subgroup, and let $H$ be a subgroup of
$A$ with $\Cent_A(N)\le H$. If $R$ is the group of automorphisms that $H$ induces on $N$ by
conjugation, then $\operatorname{Int}^{-1}(R)=N\cap H$.

\begin{definition}\label{def:relation-between-character-triples}
Let $N$ be a finite group and let $\theta\in\Irr(N)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppose that $N$ is a normal subgroup of a finite group $A$, that $\theta$ is
$A$-invariant and that $H$ is a proper subgroup of $A$ with $A=NH$ and $\Cent_A(N)\le H$. Let
$M=N\cap H$ and let $R$ be the group of automorphisms that $H$ induces on $N$ by conjugation.
For $\alpha\in\Irr(M)$, we write
\[
 (A,N,\theta)\succeq(H,M,\alpha)
\]
if for the homomorphism ${j\colon N\times M\to N\rtimes R}$ in \eqref{eq:homomorphism-to-the-semidirect-product} there is a
character $\xi\in\Irr(N\rtimes R)$ such that
\begin{equation}\label{eq:direct-product-of-characters}
 \xi\circ j=\theta\times\overline{\alpha}
 \qquad\text{and}\qquad
 \Q(\xi)\subseteq\Q(\alpha).
\end{equation}
\item Suppose that $D$ is a group with $\operatorname{Inn}(N)\le D\le\Aut(N)_\theta$. We say
that the relation $\succeq$ holds for $\theta$ with respect to $D$ if for some subgroup
$R$ of $D$ with $D=\operatorname{Inn}(N)R$ and $M=\operatorname{Int}^{-1}(R)\ne N$ there is a
character $\alpha\in\Irr(M)$ such that
\[
 (N\rtimes R,N,\theta)\succeq(M\rtimes R,M,\alpha).
\]
\end{enumerate}
\end{definition}

In part (ii), the element $(x,r)$ of $N\rtimes R$ induces the automorphism
$\operatorname{Int}(x)r$ on $N$. Hence $N\rtimes R$ induces $D$ on $N$, and $M\rtimes R$ is the
inverse image of $R$ in $N\rtimes R$. More generally, let $A$ be a finite group that contains $N$
as a normal subgroup and induces $D$ on $N$, and let $H$ be the inverse image of $R$ in $A$. Since
$D=\operatorname{Inn}(N)R$ and $M\ne N$, the group $H$ is a proper subgroup of $A$ with $A=NH$,
$N\cap H=M$ and $\Cent_A(N)\le H$. The condition \eqref{eq:direct-product-of-characters} depends only on $N$,
$\theta$, $\alpha$ and $R$. Therefore we have $(A,N,\theta)\succeq(H,M,\alpha)$ for every
character $\alpha$ as in part (ii).

In the proof of Theorem~\ref{thm:extensions-and-the-lang-steinberg-theorem}, we use the following lemma to obtain a character $\xi$ as in \eqref{eq:direct-product-of-characters}.

\begin{lemma}\label{lem:character-from-two-extensions}
Let $N$ be a normal subgroup of a finite group $A$ and let $H$ be a proper subgroup of $A$ with $A=NH$ and $\Cent_A(N)\le H$. Let $M=N\cap H$ and let $\pi\colon H\to R$ be the homomorphism onto the group $R$ of automorphisms of $N$ induced by $H$. Suppose that $\varphi\in\Irr(A)$ and $\omega\in\Irr(H)$ are extensions of $\theta\in\Irr(N)$ and $\alpha\in\Irr(M)$ that lie over the same linear character of $\Cent_A(N)$. Then there is a character $\xi$ of $N\rtimes R$ with
\[
 \xi(x,\pi(h))=\varphi(xh)\overline{\omega(h)}\qquad\text{for $x\in N$ and $h\in H$}
\]
and $\xi\circ j=\theta\times\overline{\alpha}$ for the homomorphism $j$ in \eqref{eq:homomorphism-to-the-semidirect-product}.
\end{lemma}

\begin{proof}
Let $H$ act on $N$ by conjugation. The maps $(x,h)\mapsto xh$ and $(x,h)\mapsto h$ are homomorphisms from $N\rtimes H$ onto $A$ and $H$, respectively. Thus $(x,h)\mapsto\varphi(xh)\overline{\omega(h)}$ is a character of $N\rtimes H$. Its kernel contains $\{1\}\times\Cent_A(N)$ since by Schur's lemma $\Cent_A(N)$ acts by the same scalars in representations with characters $\varphi$ and $\omega$. Hence it defines a character $\xi$ of $N\rtimes R$. Evaluating at $(xm^{-1},m)$ gives $\xi(j(x,m))=\theta(x)\overline{\alpha(m)}$ for $x\in N$ and $m\in M$.
\end{proof}

In the proof of Theorem~\ref{thm:reduction-to-universal-covering-groups}, we extend the character $\chi$ of $G$ to $N\rtimes G$. We restrict this extension to a subgroup containing $N$ and inflate the character $\xi$ in \eqref{eq:direct-product-of-characters} to the same subgroup. We then multiply the restriction by the complex conjugate of the inflated character. The unique irreducible constituent of the product whose kernel contains $N$ gives the required character of a proper subgroup of $G$.

Suppose that $(A,N,\theta)\succeq(H,M,\alpha)$ and let $R$ and $\xi$ be as in
Definition~\ref{def:relation-between-character-triples}. For $x\in N$ and $m\in M$, the values of $\xi$ at
$j(x,1)$ and $j(1,m)$ are $\alpha(1)\theta(x)$ and $\theta(1)\overline{\alpha(m)}$. Therefore we have
$\Q(\theta)\subseteq\Q(\xi)=\Q(\alpha)$. By \eqref{eq:conjugation-in-the-semidirect-product}, the character $\alpha$ is
$R$-invariant and hence $H$-invariant. Thus $(A,N,\theta)$ and $(H,M,\alpha)$ are character triples.

The relation $\succeq$ is compatible with isomorphisms of groups. In particular, for
$a\in\Aut(N)$ it holds for $\theta$ with respect to $D$ if and only if it holds for $\theta^a$
with respect to $a^{-1}Da$.

The relation $\succeq$ is a variant of the relation
$\boldsymbol{\succeq_{\mathsf{c}}}$ of Boltje, Kleshchev, Navarro and Tiep
\cite[Definition~2.3]{BKNT}. Navarro, Sp\"ath and Vallejo \cite[Definition~1.5]{NavarroSpathVallejo2020}
define this relation for a particular subgroup of $\mathcal{G}$. Both definitions use projective representations. In \cite[Definition~3.1]{BKNT}, the character of the universal covering group and the character of its subgroup have the
same stabiliser in $\mathcal{G}$ and hence the same field of values. Definition~\ref{def:relation-between-character-triples} allows $\Q(\alpha)$ to be larger than
$\Q(\theta)$, since the reduction needs only the inclusion $\Q(\chi)\subseteq\Q(\psi)$.

The next theorem is a criterion for the relation $\succeq$. Boltje, Kleshchev, Navarro and Tiep
\cite[Theorem~2.6]{BKNT} proved a similar criterion for their relation $\boldsymbol{\succeq_{\mathsf{c}}}$ under stronger assumptions
on the multiplicity $\langle\theta|_M,\alpha\rangle$, which is the multiplicity in condition (i) of Theorem~\ref{thm:multiplicity-and-fields-of-values} for the trivial
character $\eta$.

\begin{theorem}\label{thm:multiplicity-and-fields-of-values}
Let $N$ be a finite group, let $\theta\in\Irr(N)$ and let
$\operatorname{Inn}(N)\le D\le\Aut(N)_\theta$. For a subgroup $R$ of $D$ with
$D=\operatorname{Inn}(N)R$ and $M=\operatorname{Int}^{-1}(R)\ne N$, let $\alpha\in\Irr(M)$ be an
$R$-invariant character with $\Q(\theta)\subseteq\Q(\alpha)$. Suppose that at least one of the
following conditions holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a linear character $\eta$ of $R$ with values in $\Q(\alpha)$ such that the
multiplicity of $\alpha$ in the character $m\mapsto\theta(m)\,\eta(\operatorname{Int}(m))$ of $M$
is not $0$ and is prime to $|D:\operatorname{Inn}(N)|$.
\item For the homomorphism $j\colon N\times M\to N\rtimes R$ in \eqref{eq:homomorphism-to-the-semidirect-product}, there is a virtual character $\Omega$ of $N\rtimes R$ with values in $\Q(\alpha)$ such that
the integer $\langle\Omega\circ j,\theta\times\overline{\alpha}\rangle$ is not $0$ and is prime to
$|D:\operatorname{Inn}(N)|$.
\end{enumerate}
Then $(N\rtimes R,N,\theta)\succeq(M\rtimes R,M,\alpha)$. In particular, the relation $\succeq$ of Definition~\ref{def:relation-between-character-triples}
holds for $\theta$ with respect to $D$.
\end{theorem}

\begin{proof}
Let $P=N\rtimes R$ and let $J=N\rtimes\operatorname{Int}(M)$ be the image of $j$. Since
$\operatorname{Int}(M)=R\cap\operatorname{Inn}(N)$, the group $J$ is normal in $P$, and
$|P:J|=|D:\operatorname{Inn}(N)|$.

We first show that (i) implies (ii). For $\eta$ as in (i), let $\Omega$ be the product of the inflation of $\overline{\eta}$ to $P$ and the permutation character of the action $(x,r)\cdot y=x\,r(y)$ on $N$. The values of $\Omega$ lie in $\Q(\alpha)$. For $x,y\in N$ and $m\in M$, we have $j(x,m)\cdot y=xym^{-1}$. So $j(x,m)$ fixes $y$ if and only if $x=ymy^{-1}$. Thus by the second orthogonality relation,
\[
 \Omega(j(x,m))=\sum_{\chi\in\Irr(N)}\chi(x)\overline{\chi(m)\,\eta(\operatorname{Int}(m))}.
\]
Only the term for $\chi=\theta$ contributes to the scalar product in (ii), which therefore equals the multiplicity in (i).

Let $\Omega$ now be as in (ii) and let $K=\Q(\alpha)$. Since
$\langle\Omega\circ j,\theta\times\overline{\alpha}\rangle\ne0$, the character
$\theta\times\overline{\alpha}$ is a constituent of $\mu\circ j$ for some $\mu\in\Irr(P)$. It is
therefore trivial on the kernel of $j$, and there is a character $\xi_0\in\Irr(J)$ with
$\xi_0\circ j=\theta\times\overline{\alpha}$. The values of $\xi_0$ lie in $K$ because
$\Q(\theta)\subseteq K$. Since $\theta$ and $\alpha$ are $R$-invariant,
$\xi_0$ is $P$-invariant by \eqref{eq:conjugation-in-the-semidirect-product}. The integer
$\langle\Omega|_J,\xi_0\rangle=\langle\Omega\circ j,\theta\times\overline{\alpha}\rangle$ is prime
to $|P:J|$, and we have $\langle(\Ind_J^P\xi_0)|_J,\xi_0\rangle=|P:J|$. Therefore an integral
linear combination $\Omega_0$ of $\Omega$ and $\Ind_J^P\xi_0$ satisfies
$\langle\Omega_0|_J,\xi_0\rangle=1$. The values of $\Omega_0$ lie in $K$.

We extend the action of $J$ on a module $V$ with character $\xi_0$ to an action of $P$.
Let $W_+$ and $W_-$ be $P$-modules whose characters have difference $\Omega_0$ and no
common constituent. Since $\xi_0$ is $P$-invariant, for each $a\in P$ there is an element
$T\in\mathrm{GL}(V)$ with $T(yv)=(aya^{-1})T(v)$ for $y\in J$ and $v\in V$.
By Schur's lemma, the map $T$ is unique up to a scalar.

The map $f\mapsto afT^{-1}$ is an automorphism of each of the spaces $\Hom_J(V,W_\pm)$.
Since $\dim\Hom_J(V,W_+)-\dim\Hom_J(V,W_-)=\langle\Omega_0|_J,\xi_0\rangle=1$,
replacing $T$ by $cT$ for $c\in\C^\times$ multiplies the quotient of the determinants of these
two automorphisms by $c^{-1}$. Hence there is exactly one choice $T=T_a$ for which the two
determinants are equal. For $a,b\in P$, the composition of the maps for $b$ and $a$ is
$f\mapsto abf(T_aT_b)^{-1}$ on both spaces. The two determinants are again equal, and
therefore $T_aT_b=T_{ab}$. For $a\in J$, we have $T_a(v)=av$,
since this choice induces the identity on both spaces.

Let $\xi$ be the character of the representation $a\mapsto T_a$ of $P$. We extend $\sigma\in\mathcal{G}_K$ to an
automorphism of $\C$. The characters of $W_+$ and $W_-$ have no common constituent. Since $\sigma$ fixes $\xi_0$ and $\Omega_0$,
it therefore fixes the characters of the $J$-module $V$ and the $P$-modules $W_+$ and $W_-$. Applying $\sigma$ to the matrices of these representations gives isomorphic modules and
leaves the two determinants equal. By the uniqueness of each $T_a$, the representation of $P$ obtained in
this way is equivalent to $a\mapsto T_a$. Hence $\xi^\sigma=\xi$ and $\Q(\xi)\subseteq K$.
Since $\xi|_J=\xi_0$, the character $\xi$ is irreducible and satisfies \eqref{eq:direct-product-of-characters}.
\end{proof}

\subsection{Properties of the relation}
For the proofs of Theorems~\ref{thm:reduction-to-universal-covering-groups} and~\ref{thm:universal-covering-groups}, we need the relation $\succeq$ for smaller groups of automorphisms, for inflations of characters and for direct products of isomorphic groups.

\begin{lemma}\label{lem:surjective-homomorphism}
Let $\kappa\colon X\to N$ be a surjective homomorphism of finite groups, let $\theta\in\Irr(N)$ and let $\operatorname{Inn}(N)\le D\le\Aut(N)_\theta$. Suppose that the relation $\succeq$ of Definition~\ref{def:relation-between-character-triples} holds for $\theta$ with respect to $D$. Then it holds for $\theta\circ\kappa$ with respect to every subgroup $B$ of $\Aut(X)$ that contains $\operatorname{Inn}(X)$, stabilises $\ker\kappa$ and induces a subgroup of $D$ on $N$. In particular, if $\kappa$ is the identity on $N$, then the relation holds for $\theta$ with respect to every subgroup of $D$ containing $\operatorname{Inn}(N)$.
\end{lemma}

\begin{proof}
Let $R$, $M$ and $\alpha$ be as in part (ii) of Definition~\ref{def:relation-between-character-triples} for $\theta$ and $D$, and let $\xi\in\Irr(N\rtimes R)$ satisfy \eqref{eq:direct-product-of-characters}. Write $\pi\colon B\to D$ for the homomorphism given by $\kappa\circ b=\pi(b)\circ\kappa$ for $b\in B$. Let $T=\pi^{-1}(R)$ and $L=\operatorname{Int}^{-1}(T)$. Since $\pi(\operatorname{Int}(x))=\operatorname{Int}(\kappa(x))$ for $x\in X$, we have $L=\kappa^{-1}(M)\ne X$. Moreover, $B=\operatorname{Inn}(X)T$ because $\pi(\operatorname{Inn}(X))=\operatorname{Inn}(N)$ and $D=\operatorname{Inn}(N)R$.

Let $j_X$ be the map \eqref{eq:homomorphism-to-the-semidirect-product} for $X$ and $T$. The homomorphism $u\colon X\rtimes T\to N\rtimes R$ given by $(x,t)\mapsto(\kappa(x),\pi(t))$ satisfies $u(j_X(x,m))=j(\kappa(x),\kappa(m))$ for $x\in X$ and $m\in L$. Thus $(\xi\circ u)\circ j_X=(\theta\circ\kappa)\times\overline{\alpha\circ(\kappa|_L)}$. Since $\kappa(L)=M$, the character on the right is irreducible, and so is $\xi\circ u$. Finally, we have $\Q(\xi\circ u)\subseteq\Q(\xi)\subseteq\Q(\alpha)=\Q(\alpha\circ(\kappa|_L))$.
\end{proof}

For a positive integer $d$, let $\mathfrak{S}_d$ be the symmetric group of degree $d$. If $X$ is a nontrivial finite group, then the wreath product $\Aut(X)\wr\mathfrak{S}_d$ acts faithfully on $X^d$, and we regard it as a subgroup of $\Aut(X^d)$.

\begin{lemma}\label{lem:direct-products-of-isomorphic-groups}
Let $X$ be a finite group, let $\rho\in\Irr(X)$, let $\operatorname{Inn}(X)\le D\le\Aut(X)_\rho$ and let $d$ be a positive integer. Suppose that the relation $\succeq$ of Definition~\ref{def:relation-between-character-triples} holds for $\rho$ with respect to $D$. Then it holds for $\rho\times\dots\times\rho\in\Irr(X^d)$ with respect to $D\wr\mathfrak{S}_d$.
\end{lemma}

\begin{proof}
Let $R$, $M$ and $\alpha$ be as in part (ii) of Definition~\ref{def:relation-between-character-triples} for $\rho$ and $D$, and let $\xi\in\Irr(X\rtimes R)$ satisfy \eqref{eq:direct-product-of-characters}. The group $D\wr\mathfrak{S}_d$ fixes $\rho\times\dots\times\rho$ and is equal to $\operatorname{Inn}(X^d)(R\wr\mathfrak{S}_d)$. The elements of $X^d$ that induce elements of $R\wr\mathfrak{S}_d$ on $X^d$ form the proper subgroup $M^d$. By \cite[Lemma~4.1(a)]{BKNT}, we can regard $X^d\rtimes(R\wr\mathfrak{S}_d)$ as the wreath product $(X\rtimes R)\wr\mathfrak{S}_d$. This group acts on the tensor power $V^{\otimes d}$ of a module $V$ with character $\xi$. Let $\xi_d$ be the character of $V^{\otimes d}$. It is irreducible because its restriction to $(X\rtimes R)^d$ is $\xi\times\dots\times\xi$.

The homomorphism \eqref{eq:homomorphism-to-the-semidirect-product} for $X^d$ and $R\wr\mathfrak{S}_d$ maps $(x,m)\in X^d\times M^d$ to the element of $(X\rtimes R)^d$ with the components $j(x_i,m_i)$ for $1\le i\le d$. The value of $\xi_d$ at this element is $\prod_{i=1}^d\rho(x_i)\,\overline{\alpha(m_i)}$. Let $g_1,\dots,g_d\in X\rtimes R$ and $s\in\mathfrak{S}_d$. By \cite[Chapter~I, Appendix~B, (8.2)]{MacdonaldSymmetric}, the value of $\xi_d$ at $(g_1,\dots,g_d)s$ is a product of values of $\xi$ with one factor for each cycle of $s$. Hence $\Q(\xi_d)\subseteq\Q(\xi)\subseteq\Q(\alpha)$, and $\Q(\alpha)$ is the field of values of $\alpha\times\dots\times\alpha\in\Irr(M^d)$. Thus $\xi_d$ satisfies \eqref{eq:direct-product-of-characters} for $\rho\times\dots\times\rho$, $\alpha\times\dots\times\alpha$ and $R\wr\mathfrak{S}_d$.
\end{proof}

\subsection{The reduction theorem}
A \emph{quasisimple} group is a finite perfect group $X$ such that $X/\Zent(X)$ is simple. For a nonabelian finite simple group $S$, let $\widehat{S}$ be its \emph{universal covering group}, that is, the group in the universal central extension $\widehat{S}\to S$. It is quasisimple \cite[Theorem~B.4]{Navarro2018}. For a finite group $X$ and $\rho\in\Irr(X)$, let $\Out(X)_\rho=\Aut(X)_\rho/\operatorname{Inn}(X)$.

\begin{condition}\label{cond:quasisimple-groups}
Let $X$ be a quasisimple group. For every $\rho\in\Irr(X)$ and every nilpotent subgroup $B$ of $\Out(X)_\rho$, the relation $\succeq$ of Definition~\ref{def:relation-between-character-triples} holds for $\rho$ with respect to the full inverse image of $B$ in $\Aut(X)_\rho$.
\end{condition}

The reduction uses the condition only for the groups $\widehat{S}$. By Theorem~\ref{thm:universal-covering-groups}(ii), it is enough to verify it for certain quotients of these groups.

\begin{theorem}\label{thm:reduction-to-universal-covering-groups}
Let $G$ be a finite group. Suppose that for every nonabelian simple group $S$ involved in $G$ the universal covering group $\widehat{S}$ of $S$ satisfies Condition~\ref{cond:quasisimple-groups}. Then for every $\chi\in\Irr(G)$, the group $G$ contains an element whose order is the conductor $c(\chi)$ of $\chi$.
\end{theorem}

\begin{proof}
Let $\chi\in\Irr(G)$. We argue by induction on $|G|$. Suppose first that $\Q(\chi)\subseteq\Q(\psi)$ for an irreducible character $\psi$ of a proper subgroup $U$ of $G$. Every simple group involved in $U$ is involved in $G$. By induction, $U$ contains an element of order $c(\psi)$. The conductor $c(\chi)$ divides $c(\psi)$ by \eqref{eq:intersection-of-cyclotomic-fields}, and hence a power of this element has order $c(\chi)$. Suppose next that $\chi$ is linear. Then $\chi(G)$ is a cyclic group. Let $n$ be its order and let $x\in G$ be an element for which $\chi(x)$ generates $\chi(G)$. Since $\Q(\chi)=\Q(\zeta_n)$, the conductor $c(\chi)$ divides $n$ by \eqref{eq:intersection-of-cyclotomic-fields}, and $n$ divides the order of $x$. Hence a power of $x$ has order $c(\chi)$.

Suppose now that $\chi$ is not linear. We look for a proper subgroup $U$ of $G$ and a character $\psi\in\Irr(U)$ with $\Q(\chi)\subseteq\Q(\psi)$. If $\chi$ is induced from an irreducible character $\psi$ of a proper subgroup of $G$, then $\Q(\chi)\subseteq\Q(\psi)$ by the formula for induced characters. We may therefore assume that $\chi$ is primitive. Let $L$ be the smallest normal subgroup of $G$ such that $G/L$ is solvable. If $G/L$ is not nilpotent, then by \cite[proof of Theorem~4.7, Step~1]{BKNT} there are a proper subgroup $U$ of $G$ and a character $\psi\in\Irr(U)$ with $\Q(\psi)=\Q(\chi)$. The condition on composition factors in \cite[Theorem~4.7]{BKNT} is not used in this step. Suppose from now on that $G/L$ is nilpotent.

By \cite[Theorem~6.22 and the note after it]{Isaacs1976}, the restriction $\chi|_L$ is irreducible, because $\chi$ is primitive and $G/L$ is nilpotent. Since $\chi$ is not linear, we have $L\ne1$. As in \cite[proof of Theorem~4.7, Step~2]{BKNT}, let $L/Z$ be a chief factor of $G$. The group $L$ is perfect, and therefore $L/Z$ is isomorphic to $S^d$ for a positive integer $d$ and a nonabelian simple group $S$ that is involved in $G$. Since $\chi$ is primitive, by \cite[Corollary~6.12]{Isaacs1976} the restriction $\chi|_Z$ is a multiple of a $G$-invariant character $\lambda\in\Irr(Z)$.

The rest of the proof has three parts. First, we extend $\chi$ to a semidirect product $B=N\rtimes G$ with $N=\widehat{S}^d$ and obtain from this extension a character $\theta$ of $N$. Then we show that the relation $\succeq$ holds for $\theta$ with respect to the group of automorphisms of $N$ induced by $G$. In the last part, we use this relation to construct a character of a proper subgroup of $G$.

By \cite[Corollary~B.10]{Navarro2018}, there is a universal central extension $\nu\colon N\to L/Z$. Since $\ker\nu$ is central and $L/Z$ has trivial centre, we have $\ker\nu=\Zent(N)$. The action of $G$ on $L/Z$ by conjugation lifts uniquely to an action $\pi\colon G\to\Aut(N)$ by \cite[Corollary~B.8(a)]{Navarro2018}. If $g\in L$ and $\nu(x)=gZ$, then $\pi(g)=\operatorname{Int}(x)$ by uniqueness. Thus $D=\pi(G)$ contains $\operatorname{Inn}(N)=\pi(L)$, and $D/\operatorname{Inn}(N)$ is nilpotent, since it is a quotient of $G/L$.

Let $B=N\rtimes G$ for this action and let $K$ be the kernel of the homomorphism $(x,g)\mapsto\nu(x)gZ$ from $B$ onto $G/Z$. Thus $K$ consists of the pairs $(x^{-1},g)$ with $g\in L$ and $\nu(x)=gZ$. Since $\pi(g)=\operatorname{Int}(x)$ for these pairs, $K$ centralises $N$, and the map $\kappa\colon K\to N$ with $\kappa(x^{-1},g)=x$ is a surjective homomorphism with kernel $Z$.

The group $K$ acts on $Z$ through its projection to $L$, and hence $\lambda$ is $K$-invariant. By \cite[Lemma~B.6]{Navarro2018}, the identity map of $N$ is a universal central extension. This means that the Schur multiplier of $K/Z\cong N$ is trivial. Therefore $\lambda$ has an extension $\widetilde{\lambda}$ to $K$ by \cite[Theorem~11.7]{Isaacs1976}. Since $K/Z$ is perfect, this extension is unique by Gallagher's theorem \cite[Corollary~6.17]{Isaacs1976}. It is $G$-invariant, because $\lambda$ is $G$-invariant.

The homomorphism from $B$ onto $G/Z$ with kernel $K$ sends $(1,g)$ to $gZ$. Thus $B=KG$ and $K\cap G=Z$, and $\widetilde{\lambda}$ is $B$-invariant. Since $\widetilde{\lambda}|_Z=\lambda$ and $\chi$ lies over $\lambda$, by \cite[Lemma~6.8(d)]{Navarro2018} there is a unique $\widetilde{\chi}\in\Irr(B)$ over $\widetilde{\lambda}$ with $\widetilde{\chi}|_G=\chi$.

We have $L\le NK$, because $(1,g)=(x,1)(x^{-1},g)$ for $g\in L$ and $x\in N$ with $\nu(x)=gZ$. Hence $\varphi=\widetilde{\chi}|_{NK}$ is irreducible, as it restricts to $\chi|_L\in\Irr(L)$. Since $K$ centralises $N$, the map $(x,k)\mapsto xk$ from $N\times K$ onto $NK$ is a homomorphism. The inflation of $\varphi$ to $N\times K$ is irreducible and hence equals $\theta\times\widetilde{\lambda}$ for some $\theta\in\Irr(N)$, because $\widetilde{\chi}$ lies over $\widetilde{\lambda}$. Thus $\widetilde{\chi}|_N=\lambda(1)\theta$, and $D$ fixes $\theta$.

We show that the relation $\succeq$ holds for $\theta$ with respect to $D$. In the proof of \cite[Theorem~4.3]{BKNT}, Boltje, Kleshchev, Navarro and Tiep establish the relation $\boldsymbol{\succeq_{\mathsf{c}}}$ for wreath products in Step~2 by \cite[Theorem~4.2]{BKNT}. For the relation $\succeq$, we use Lemma~\ref{lem:direct-products-of-isomorphic-groups} in the corresponding step. By \cite[Lemma~10.24(a)]{Navarro2018}, the group $D$ permutes the direct factors $F_1,\dots,F_d$ of $N=\widehat{S}^d$. As $\ker\nu=\Zent(N)$, the groups $\nu(F_1),\dots,\nu(F_d)$ are the minimal normal subgroups of $L/Z$. Since $L/Z$ is a chief factor of $G$, the subgroups $\nu(F_i)$ form one orbit under $G$. Hence $D$ permutes $F_1,\dots,F_d$ transitively.

We choose $t_1,\dots,t_d\in D$ with $t_i(F_1)=F_i$ for $1\le i\le d$ and $t_1=1$, and we regard $N$ as $F_1^d$ by means of the isomorphism $(x_1,\dots,x_d)\mapsto t_1(x_1)\cdots t_d(x_d)$. Since $t_1,\dots,t_d$ fix $\theta$, we have $\theta=\rho\times\dots\times\rho$ for a character $\rho\in\Irr(F_1)$. Let $D_0$ be the group of automorphisms that the stabiliser of $F_1$ in $D$ induces on $F_1$. If $a\in D$ maps $F_j$ to $F_i$, then $t_i^{-1}at_j$ stabilises $F_1$. Therefore $D$ is contained in $D_0\wr\mathfrak{S}_d$. The group $D_0$ contains $\operatorname{Inn}(F_1)$ and fixes $\rho$, and $D_0/\operatorname{Inn}(F_1)$ is nilpotent because it is a quotient of a subgroup of $D/\operatorname{Inn}(N)$. Since $F_1\cong\widehat{S}$ satisfies Condition~\ref{cond:quasisimple-groups}, the relation $\succeq$ holds for $\rho$ with respect to $D_0$. By Lemma~\ref{lem:direct-products-of-isomorphic-groups} and Lemma~\ref{lem:surjective-homomorphism}, it holds for $\theta$ with respect to $D$.

Let $R$, $M$ and $\alpha$ be as in part (ii) of Definition~\ref{def:relation-between-character-triples} for $\theta$ and $D$, and let $\xi\in\Irr(N\rtimes R)$ satisfy \eqref{eq:direct-product-of-characters}. Let $H=\pi^{-1}(R)$ and $P=N\rtimes H$. Since $\pi(L)=\operatorname{Inn}(N)$ and $R<D=\operatorname{Inn}(N)R$, we have $H<G$ and $G=LH$. Let $J=P\cap K$. Since $\pi(g)=\operatorname{Int}(x)$ for $(x^{-1},g)\in K$, we have $J=\kappa^{-1}(M)$. We inflate $\xi$ to $P$ by $(x,h)\mapsto(x,\pi(h))$. By \eqref{eq:homomorphism-to-the-semidirect-product}, each $u\in J$ maps to $j(1,\kappa(u))$. Thus for $x\in N$ and $u\in J$, we have
\begin{equation}\label{eq:values-of-the-character-on-the-product}
 \widetilde{\chi}(xu)=\theta(x)\widetilde{\lambda}(u),\qquad \xi(xu)=\theta(x)\overline{\alpha(\kappa(u))}.
\end{equation}

Let $\psi$ be the sum with multiplicities of the irreducible constituents of $\widetilde{\chi}|_P\,\overline{\xi}$ whose kernels contain $N$. Then
\begin{equation}\label{eq:average-over-the-normal-subgroup}
 \psi(y)=\frac{1}{|N|}\sum_{x\in N}\widetilde{\chi}(xy)\overline{\xi(xy)}
 \qquad\text{for $y\in P$,}
\end{equation}
and by \eqref{eq:values-of-the-character-on-the-product} we have $\psi(u)=\widetilde{\lambda}(u)\alpha(\kappa(u))$ for $u\in J$. Since $\widetilde{\lambda}|_J$ extends $\lambda$ and $\kappa$ induces an isomorphism from $J/Z$ onto $M$, the restriction $\psi|_J$ is irreducible by Gallagher's theorem. Hence $\psi$ is irreducible. As $N\le\ker\psi$, we may regard $\psi$ as a character of $P/N\cong H$.

To prove that $\Q(\chi)\subseteq\Q(\psi)$, let $\sigma\in\mathcal{G}$ fix $\psi$. Since $\psi|_Z=\alpha(1)\lambda$, the automorphism $\sigma$ fixes $\lambda$ and hence its unique extension $\widetilde{\lambda}$ to $K$. As $\psi|_J=\widetilde{\lambda}|_J\,(\alpha\circ(\kappa|_J))$, it also fixes $\alpha$ by Gallagher's theorem. So by \eqref{eq:direct-product-of-characters}, it fixes $\xi$ and $\theta$. Therefore $\varphi^\sigma=\varphi$, and by Gallagher's theorem there is a linear character $\eta$ of $B/NK$ with $\widetilde{\chi}^{\,\sigma}=\eta\,\widetilde{\chi}$. We apply $\sigma$ to \eqref{eq:average-over-the-normal-subgroup}. The character $\eta$ is trivial on $N$, and $\sigma$ fixes $\psi$ and $\xi$. Hence we obtain $\psi=\eta|_P\,\psi$. Since $J$ is a normal subgroup of $P$ in the kernel of $\eta$ and $\psi|_J$ is irreducible, we have $\eta|_P=1$ by Gallagher's theorem. The equation $G=LH$ and the inclusion $L\le NK$ imply that $B=NKP$. Hence $\eta=1$, and $\sigma$ fixes $\widetilde{\chi}$ and its restriction $\chi$ to $G$. By Galois theory, we obtain $\Q(\chi)\subseteq\Q(\psi)$.
\end{proof}

\section{Brauer's induction theorem and universal covering groups}

In this section, we verify Condition~\ref{cond:quasisimple-groups} for the universal covering groups of the simple alternating groups, the sporadic groups and the Tits group. We also show that for the remaining simple groups of Lie type it is enough to consider the quasisimple groups $\mathbf{G}^F$, where $\mathbf{G}$ is simple and simply connected and $F$ is a Steinberg endomorphism \cite[Definition~1.4.7]{GeckMalle}. We first consider a finite group $N$ that is not nilpotent. For $\rho\in\Irr(N)$ and $\operatorname{Inn}(N)\le D\le\Aut(N)_\rho$, we use Brauer's induction theorem to prove that the relation $\succeq$ holds for $\rho$ with respect to $D$ when $D/\operatorname{Inn}(N)$ is a $2$-group and the field $\Q(\rho)$ satisfies the condition in Theorem~\ref{thm:brauer-induction}. For this purpose, we adapt the proof of Dade's theorem \cite[Theorem~8.24]{Isaacs1976} and consider a sum of Galois conjugates of $\rho$, as in the proof of \cite[Theorem~A]{Zhang2026Brauer}.

Let $\ell$ be a prime. A finite group is called \emph{$\ell$-elementary} if it is the direct product of a cyclic group of order prime to $\ell$ and an $\ell$-group \cite[Definition~8.3]{Isaacs1976}. We use the following consequence of Brauer's induction theorem in the proofs of Theorem~\ref{thm:brauer-induction} and Lemma~\ref{lem:linear-characters-of-the-quotient}.

\begin{lemma}\label{lem:elementary-subgroups}
Let $D$ be a finite group that acts on a finite group $N$ by automorphisms $x\mapsto d(x)$ for $d\in D$, and let $f\colon N\to D$ be a homomorphism such that $f(d(x))=df(x)d^{-1}$ for all $d\in D$ and $x\in N$. Suppose that $\ell$ is a prime for which $D/f(N)$ is an $\ell$-group, and let $\Theta$ and $\Psi$ be $D$-invariant virtual characters of $N$ such that $\ell$ does not divide $\langle\Theta,\Psi\rangle$. Then there are an $\ell$-elementary subgroup $R$ of $D$ with $D=f(N)R$ and a character $\nu\in\Irr(R)$ such that for $M=f^{-1}(R)$ the integer $\langle\Theta|_M,\Psi|_M\,(\nu\circ(f|_M))\rangle$ is prime to $\ell$.
\end{lemma}

\begin{proof}
By Brauer's induction theorem in the form stated in \cite[Corollary~8.13]{Isaacs1976}, there is an integer $k$ prime to $\ell$ such that $k1_D$ is an integral linear combination of characters $\Ind_R^D\nu$, where $R$ is an $\ell$-elementary subgroup of $D$ and $\nu\in\Irr(R)$. We compose with $f$, multiply by $\Psi$ and obtain $k\Psi$ as an integral linear combination of the virtual characters $\Psi\,((\Ind_R^D\nu)\circ f)$. Since $\langle\Theta,k\Psi\rangle=k\langle\Theta,\Psi\rangle$ is prime to $\ell$, there are $R$ and $\nu$ for which $\ell$ does not divide the scalar product of $\Theta$ and $\Psi\,((\Ind_R^D\nu)\circ f)$.

The equation $f(d(x))=df(x)d^{-1}$ and the $D$-invariance of $\Theta$ and $\Psi$ imply that the $|D:R|$ cosets of $R$ in the formula for the induced character contribute equally to this scalar product. For the coset $R$, only the elements of $M=f^{-1}(R)$ contribute. Hence the scalar product is
\[
 \frac{|D:R|}{|N:M|}\,\langle\Theta|_M,\Psi|_M\,(\nu\circ(f|_M))\rangle.
\]
Since $|N:M|=|f(N)R:R|$, the factor is $|D:f(N)R|$. This index is a power of $\ell$ because $D/f(N)$ is an $\ell$-group, and it is not divisible by $\ell$ because the scalar product is not. Hence $D=f(N)R$, and the assertion follows.
\end{proof}

We write $o(x)$ for the order of an element $x$ of a group and $o(\lambda)$ for the order of a linear character $\lambda$. Let $\rho$ be an irreducible character of a finite group and let $\Gamma=\Gal(\Q(\rho)/\Q)$. For $g\in\Gamma$, let $\rho^g$ be the irreducible character with the values $\rho^g(x)=g(\rho(x))$.

\begin{theorem}\label{thm:brauer-induction}
Let $N$ be a finite group that is not nilpotent, let $\rho\in\Irr(N)$ and let $D$ be a group with $\operatorname{Inn}(N)\le D\le\Aut(N)_\rho$ such that $D/\operatorname{Inn}(N)$ is a $2$-group. For each prime divisor $\ell$ of the conductor $c(\rho)$, let $\Gamma_\ell$ be the Galois group of $\Q(\rho)$ over $\Q(\rho)\cap\Q(\zeta_{c(\rho)/\ell})$. Suppose that $\Gamma_\ell$ has odd order for at most three of the primes $\ell$. Then $D$ has a $2$-elementary subgroup $R$ with $D=\operatorname{Inn}(N)R$ such that $M=\operatorname{Int}^{-1}(R)$ is a proper subgroup of $N$, and there is a linear character $\alpha$ of $M$ such that $(N\rtimes R,N,\rho)\succeq(M\rtimes R,M,\alpha)$.
In particular, the relation $\succeq$ of Definition~\ref{def:relation-between-character-triples} holds for $\rho$ with respect to $D$.
\end{theorem}

\begin{proof}
\proofstep{There is a sum $\Theta$ of Galois conjugates of $\rho$ in which $\rho$ has multiplicity $1$.}
Let $P$ be the Sylow $2$-subgroup of $\Gamma$. The groups $\Gamma_\ell$ are not trivial, because $\Q(\rho)$ is not contained in $\Q(\zeta_{c(\rho)/\ell})$ by the definition of the conductor. For each group $\Gamma_\ell$ of odd order, choose a subgroup of prime order, and let $L_1,\dots,L_t$ be the distinct subgroups so obtained. By hypothesis, $t\le3$. Choose $1\ne x_i\in L_i$ for each $i$. If $t=3$, then we can choose $x_3$ such that $x_1x_2x_3\ne1$, because $|L_3|\ge3$. Let
\[
 \Theta=\sum_{u\in P}\ \sum_{J\subseteq\{1,\dots,t\}}\rho^{u\prod_{i\in J}x_i}.
\]
No two of the $x_i$ have product $1$, since they generate distinct subgroups. Hence every nonempty product $\prod_{i\in J}x_i$ has odd order greater than $1$, as $\Gamma$ is abelian. Since the characters $\rho^g$ for $g\in\Gamma$ are distinct, we have $\langle\Theta,\rho\rangle=1$.

\proofstep{For the sum $\Theta$ of Step~1, there is a $2$-elementary subgroup $R$ of $D$ with $D=\operatorname{Inn}(N)R$ such that for $M=\operatorname{Int}^{-1}(R)$ the restriction $\Theta|_M$ has an $R$-invariant irreducible constituent $\alpha$ of odd multiplicity.}
The characters $\Theta$ and $\rho$ are $D$-invariant, and $\langle\Theta,\rho\rangle=1$. For $d\in D$ and $x\in N$, we have $\operatorname{Int}(d(x))=d\operatorname{Int}(x)d^{-1}$. Hence by Lemma~\ref{lem:elementary-subgroups} for the homomorphism $\operatorname{Int}$ and the prime $2$, there are a $2$-elementary subgroup $R$ of $D$ with $D=\operatorname{Inn}(N)R$ and a character $\nu\in\Irr(R)$ such that for $M=\operatorname{Int}^{-1}(R)$ the scalar product $\langle\Theta|_M,\rho|_M\,(\nu\circ(\operatorname{Int}|_M))\rangle$ is odd.

Both characters in this scalar product are $R$-invariant. Since $\operatorname{Int}(M)$ acts trivially on $\Irr(M)$ and $R/\operatorname{Int}(M)$ is a $2$-group, the length of every $R$-orbit in $\Irr(M)$ is a power of $2$. The contribution of each orbit to the scalar product is a multiple of its length. Hence some $R$-invariant $\alpha\in\Irr(M)$ satisfies
\begin{equation}\label{eq:odd-multiplicity}
 \langle\Theta|_M,\alpha\rangle\equiv1\pmod{2}.
\end{equation}

\proofstep{In Step~2, we can choose $R$ and $\alpha$ such that $M=\operatorname{Int}^{-1}(R)\ne N$ and $\alpha$ is linear.}
Choose a $2$-elementary subgroup $R$ of $D$ of least order such that $D=\operatorname{Inn}(N)R$ and \eqref{eq:odd-multiplicity} holds for some $R$-invariant $\alpha\in\Irr(M)$, where $M=\operatorname{Int}^{-1}(R)$. The quotient $M/\Zent(N)\cong R\cap\operatorname{Inn}(N)$ is nilpotent. Thus $M$ is nilpotent, and $M\ne N$ because $N$ is not nilpotent. Since $R$ is nilpotent, a chief series of $R$ through $R\cap\operatorname{Inn}(N)$ gives an $R$-invariant series from $M$ to $\Zent(N)$ with factors of prime order.

Suppose that $\alpha$ is not linear. Then $\alpha|_{\Zent(N)}$ is reducible. Hence there are consecutive terms $K>L$ of this series such that $\alpha|_K$ is irreducible and $\alpha|_L$ is reducible. As $|K:L|$ is prime, by \cite[Corollary~6.19]{Isaacs1976} the restriction $\alpha|_L$ has at least two distinct irreducible constituents. Let $\beta$ be one of them and let $S=R_\beta$ and $T=M_\beta=\operatorname{Int}^{-1}(S)$. By Clifford's theorem, $M$ permutes the constituents transitively. As $R$ fixes $\alpha$, we have $S<R$ and $R=\operatorname{Int}(M)S$. Thus $S$ is $2$-elementary, and $D=\operatorname{Inn}(N)S$.

By \cite[Theorem~6.11]{Isaacs1976}, there is a unique $\delta\in\Irr(T)$ over $\beta$ with $\Ind_T^M\delta=\alpha$. Since $S$ fixes $\beta$ and $\alpha$, it stabilises $T$ and fixes $\delta$ by uniqueness. But $\langle\Theta|_T,\delta\rangle=\langle\Theta|_M,\alpha\rangle$ by Frobenius reciprocity, contrary to the choice of $R$.

\proofstep{For the linear character $\alpha$ of Step~3, we have $\Q(\rho)\subseteq\Q(\alpha)$.}
Suppose that $c(\rho)$ does not divide $o(\alpha)$. Then the greatest common divisor of these integers divides $c(\rho)/\ell$ for a prime divisor $\ell$ of $c(\rho)$. Since $\Q(\alpha)=\Q(\zeta_{o(\alpha)})$, the field $\Q(\rho)\cap\Q(\alpha)$ is contained in $\Q(\zeta_{c(\rho)/\ell})$ by \eqref{eq:intersection-of-cyclotomic-fields}. By Galois theory, every $\upsilon\in\Gamma_\ell$ is therefore the restriction of an element $\sigma$ of $\mathcal{G}=\Gal(\Qab/\Q)$ that fixes $\alpha$. For $g\in\Gamma$, we have $(\rho^g)^\sigma=\rho^{g\upsilon}$ and hence
\[
 \langle\rho^g|_M,\alpha\rangle=\langle\rho^{g\upsilon}|_M,\alpha\rangle.
\]
If $|\Gamma_\ell|$ is even, then $P$ contains an involution $\upsilon$ of $\Gamma_\ell$. For fixed $J$, the summands of $\Theta$ for $u$ and $u\upsilon$ have the same scalar product with $\alpha$ after restriction to $M$. If $|\Gamma_\ell|$ is odd, then $L_i\le\Gamma_\ell$ for some $i$. For fixed $u$ and each $J$ with $i\notin J$, the summands for $J$ and $J\cup\{i\}$ have the same scalar product with $\alpha$ after restriction to $M$. In both cases, $\langle\Theta|_M,\alpha\rangle$ is even, which contradicts \eqref{eq:odd-multiplicity}. Hence $c(\rho)$ divides $o(\alpha)$, and $\Q(\rho)\subseteq\Q(\zeta_{c(\rho)})\subseteq\Q(\alpha)$.

\proofstep{With $M$ and $\alpha$ as in Step~3, a Galois conjugate of $\alpha$ has odd multiplicity in $\rho|_M$.}
By \eqref{eq:odd-multiplicity}, there is $g\in\Gamma$ such that $\langle\rho^g|_M,\alpha\rangle$ is odd. Let $\sigma\in\mathcal{G}$ be an extension of $g^{-1}$. Then $\langle\rho|_M,\alpha^\sigma\rangle=\langle\rho^g|_M,\alpha\rangle$, and this odd integer is prime to $|D:\operatorname{Inn}(N)|$, which is a power of $2$. The character $\alpha^\sigma$ is linear and $R$-invariant, and $\Q(\alpha^\sigma)=\Q(\alpha)$ because $\Q(\alpha)$ is a cyclotomic field. Hence $\alpha^\sigma$ satisfies the hypotheses of Theorem~\ref{thm:multiplicity-and-fields-of-values}(i) with the trivial character $\eta$, and we obtain $(N\rtimes R,N,\rho)\succeq(M\rtimes R,M,\alpha^\sigma)$.
\end{proof}

\begin{proposition}\label{prop:two-group-quotient}
Let $S$ be an alternating group $\mathfrak{A}_n$ with $n\ge5$, a sporadic group, the Tits group or one of the simple groups of Lie type with an exceptional Schur multiplier \cite[Table~24.3]{MalleTesterman}. For the universal covering group $\widehat{S}$ of $S$, let $\rho\in\Irr(\widehat{S})$ and let $D$ be a group with $\operatorname{Inn}(\widehat{S})\le D\le\Aut(\widehat{S})_\rho$ such that $D/\operatorname{Inn}(\widehat{S})$ is a $2$-group. Then the relation $\succeq$ of Definition~\ref{def:relation-between-character-triples} holds for $\rho$ with respect to $D$.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:brauer-induction}, it is enough to show that the group $\Gamma_\ell$ in this theorem has odd order for at most three prime divisors $\ell$ of $c(\rho)$.

\proofcase{1}{The group $S$ is an alternating group $\mathfrak{A}_n$ with $n\notin\{6,7\}$.}
We show that $\Gamma=\Gal(\Q(\rho)/\Q)$ is a $2$-group. Then no group $\Gamma_\ell$ has odd order, because these groups are not trivial by the definition of the conductor. For these values of $n$, we have $|\Zent(\widehat{S})|=2$ by \cite[Theorem~5.2.3]{GorensteinLyonsSolomon1998}. Thus the exponent $e$ of $\widehat{S}$ is even. Let $\sigma\in\Gal(\Q(\zeta_e)/\Q)$ and write $\sigma(\zeta_e)=\zeta_e^k$ with $k$ prime to $e$. For $x\in\widehat{S}$, let $\overline{x}$ be its image in $\mathfrak{A}_n$. Since $\overline{x}$ and $\overline{x}^k$ have the same cycle type, we can choose $y\in\mathfrak{S}_n$ such that $y\overline{x}y^{-1}=\overline{x}^k$. The permutation $y^2$ is even and conjugates $\overline{x}$ to $\overline{x}^{k^2}$. Choose $t\in\widehat{S}$ with image $y^2$. Then $txt^{-1}=x^{k^2}z$ for some $z\in\Zent(\widehat{S})$. Since $k$ is odd and $z^2=1$, we have $t^2xt^{-2}=x^{k^4}z^{k^2+1}=x^{k^4}$. The eigenvalues of $x$ in a representation with character $\rho$ are $e$th roots of unity. Hence $\sigma^4(\rho(x))=\rho(x^{k^4})=\rho(x)$. Restriction maps $\Gal(\Q(\zeta_e)/\Q)$ onto $\Gamma$. Thus every element of $\Gamma$ has order dividing $4$, and $\Gamma$ is a $2$-group.

\proofcase{2}{The group $S$ is one of the other groups in the proposition.}
Only the primes $2$ and $3$ can divide $|\Zent(\widehat{S})|$. For the sporadic groups and the Tits group, this follows from \cite[Table~1 and p.~74]{ConwayEtAl1985}. For $\mathfrak{A}_6$ and $\mathfrak{A}_7$, we use \cite[Theorem~5.2.3]{GorensteinLyonsSolomon1998}, and for the simple groups of Lie type with an exceptional Schur multiplier we use \cite[Table~24.3]{MalleTesterman}. By the class names in the character table of $S$ \cite[Chapter~7, \S5, and index on p.~252]{ConwayEtAl1985}, every element of $S$ has order at most $119$. The Monster has elements of order $119$ by \cite[p.~223]{ConwayEtAl1985}.

Let $c=c(\rho)$. Suppose that three distinct primes $p$, $q$ and $r$ greater than $3$ divide $c$. By \cite[Theorem~D]{Zhang2026Brauer}, the group $\widehat{S}$ has an element of order $pqr$. Since $pqr$ is prime to $|\Zent(\widehat{S})|$, the image of this element in $S$ also has order $pqr$. This is impossible, because $pqr\ge 5\cdot7\cdot11=385>119$.

If $2$ divides $c$, then $|\Gamma_2|$ divides $[\Q(\zeta_c):\Q(\zeta_{c/2})]$, which is at most $2$. Since $\Gamma_2$ is nontrivial in this case, it has order $2$. We have shown that at most two primes greater than $3$ divide $c$. Thus $\Gamma_\ell$ has odd order for at most three prime divisors $\ell$ of $c$.
\end{proof}

\begin{theorem}\label{thm:universal-covering-groups}
The following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $S$ be an alternating group $\mathfrak{A}_n$ with $n\ge5$, a sporadic group or the Tits group. Then the universal covering group $\widehat{S}$ satisfies Condition~\ref{cond:quasisimple-groups}.
\item Let $\mathbf{G}$ be a simple simply connected algebraic group over an algebraic closure of a finite field and let $F$ be a Steinberg endomorphism of $\mathbf{G}$. Suppose that $G=\mathbf{G}^F$ is quasisimple and let $S=G/\Zent(G)$. If $G$ satisfies Condition~\ref{cond:quasisimple-groups}, then the universal covering group $\widehat{S}$ also satisfies Condition~\ref{cond:quasisimple-groups}.
\end{enumerate}
\end{theorem}

\begin{proof}
By \cite[Corollary~5.1.4(c)]{GorensteinLyonsSolomon1998}, we have $\Out(\widehat{S})\cong\Out(S)$ for every nonabelian finite simple group $S$.

(i) If $S$ is a sporadic group or the Tits group, then $|\Out(S)|$ is $1$ or $2$ by \cite[Table~1 and p.~74]{ConwayEtAl1985}. For $S=\mathfrak{A}_n$, the order of $\Out(S)$ is $2$ if $n\ne6$ and $4$ if $n=6$ by \cite[Theorem~5.2.1]{GorensteinLyonsSolomon1998}. Hence (i) follows from Proposition~\ref{prop:two-group-quotient}.

(ii) By \cite[Corollary~B.9]{Navarro2018}, there is a universal central extension $\kappa\colon\widehat{S}\to G$. Let $V_0$ be its kernel. If $V_0=1$, then $\widehat{S}\cong G$ and there is nothing to prove. Suppose that $V_0\ne1$. By \cite[Remark~24.19 and Table~24.3]{MalleTesterman}, the group $S$ is then one of the groups of Lie type in Proposition~\ref{prop:two-group-quotient}.

Let $\rho\in\Irr(\widehat{S})$ and let $\widehat{D}$ be a group with $\operatorname{Inn}(\widehat{S})\le\widehat{D}\le\Aut(\widehat{S})_\rho$ such that $\widehat{D}/\operatorname{Inn}(\widehat{S})$ is nilpotent. We have to show that the relation $\succeq$ holds for $\rho$ with respect to $\widehat{D}$. By Proposition~\ref{prop:two-group-quotient}, we may assume that $\widehat{D}/\operatorname{Inn}(\widehat{S})$ is not a $2$-group. For the simple groups $S$ of Lie type with an exceptional Schur multiplier, the order of $\Out(S)$ is a power of $2$ by \cite[Table~5 and p.~xv]{ConwayEtAl1985} except for
\[
 \PSL_3(4),\quad{}^2B_2(8),\quad\PSU_6(2),\quad\Omega_8^+(2),\quad{}^2E_6(2),
\]
where it is $12$, $3$, $6$, $6$ and $6$, respectively. Hence $S$ is one of these five groups, and $\widehat{D}$ contains an element $s$ whose image in $\Out(\widehat{S})$ has order $3$.

In these five cases, $\mathbf{G}$ has characteristic~$2$. By \cite[p.~214]{MalleTesterman}, the order of $V_0$ is a power of $2$, and $|\Zent(G)|$ is odd. Hence $V_0$ is the Sylow $2$-subgroup of $\Zent(\widehat{S})$, and it is characteristic in $\widehat{S}$. By \cite[Theorem~6.3.1(b) and Table~6.3.1]{GorensteinLyonsSolomon1998}, it is isomorphic to $(\Z/4\Z)^2$ for $\PSL_3(4)$ and to $(\Z/2\Z)^2$ otherwise, and $\Out(\widehat{S})$ acts faithfully on it. Therefore $s$ induces an automorphism of order $3$ on $\Irr(V_0)\cong V_0$. An automorphism of odd order of an abelian $2$-group is trivial if it fixes all elements of order $2$. Hence $s$ permutes the three elements of order $2$ of $\Irr(V_0)$ transitively. Every nontrivial linear character of $V_0$ has a power of order $2$ and is therefore not fixed by $s$.

Since $V_0$ is central, $\rho|_{V_0}$ is a multiple of a linear character of $V_0$. This character is fixed by $s$ and is therefore trivial. Thus $\rho=\theta\circ\kappa$ for a character $\theta\in\Irr(G)$. Since $\widehat{D}$ stabilises $V_0$, it induces a group $D$ of automorphisms of $G$. The group $D$ contains $\operatorname{Inn}(G)$ and fixes $\theta$, and $D/\operatorname{Inn}(G)$ is nilpotent because it is a quotient of $\widehat{D}/\operatorname{Inn}(\widehat{S})$. Since $G$ satisfies Condition~\ref{cond:quasisimple-groups}, the relation $\succeq$ holds for $\theta$ with respect to $D$. By Lemma~\ref{lem:surjective-homomorphism} applied to $\kappa$, the relation holds for $\rho$ with respect to $\widehat{D}$.
\end{proof}

\section{Lusztig induction and the order of the semisimple element}\label{sec:lusztig-induction-and-the-semisimple-element}

Let $\mathbf{G}$ be a simple simply connected algebraic group with a Steinberg endomorphism $F$ such that $G=\mathbf{G}^F$ is quasisimple. Let $(\mathbf{G}^*,F^*)$ be dual to $(\mathbf{G},F)$ and let $\rho$ be an irreducible character of $G$ in the rational Lusztig series of a semisimple element $s\in\mathbf{G}^{*F^*}$. Let $\operatorname{Inn}(G)\le D\le\Aut(G)_\rho$. In Theorem~\ref{thm:automorphisms-of-the-root-datum}, we associate to $D$ a group of automorphisms of the root datum of $\mathbf{G}^*$ that fix $s$. If this group fixes a nonzero vector in the space spanned by the cocharacters, then we obtain $\rho$ up to sign by Lusztig induction from a proper Levi subgroup of a product of copies of $\mathbf{G}$. We use the variety defining this induction to prove by Theorem~\ref{thm:multiplicity-and-fields-of-values}(ii) that the relation $\succeq$ holds for $\rho$ with respect to $D$. In the remaining cases, we bound the order of $s$ in Theorem~\ref{thm:order-of-the-semisimple-element}.

Let $p$ be a prime. Unless stated otherwise, bold letters and the names of classical groups written without a field denote linear algebraic groups over an algebraic closure $\overline{\mathbb{F}}_p$ of $\mathbb{F}_p$. For example, $\mathrm{SL}_n=\mathrm{SL}_n(\overline{\mathbb{F}}_p)$. We write $\mathbf{H}^\circ$ for the identity component of $\mathbf{H}$. For a torus $\mathbf{T}$, let $X(\mathbf{T})$ and $Y(\mathbf{T})$ be the groups of characters and cocharacters with the pairing $\langle\cdot,\cdot\rangle$. A \emph{Steinberg endomorphism} $F$ of $\mathbf{H}$ is an endomorphism of the algebraic group $\mathbf{H}$ such that some power of $F$ is the Frobenius endomorphism for an $\mathbb{F}_q$-structure of $\mathbf{H}$, where $q$ is a power of $p$ \cite[Definition~1.4.7]{GeckMalle}. For simple groups, this definition agrees with \cite[Definition~1.15.1]{GorensteinLyonsSolomon1998} by \cite[Theorem~21.5]{MalleTesterman}. The restriction of $F$ to a closed subgroup $\mathbf{H}'$ with $F(\mathbf{H}')=\mathbf{H}'$ is a Steinberg endomorphism of $\mathbf{H}'$. If $\mathbf{H}$ is connected, then the map $g\mapsto g^{-1}F(g)$ from $\mathbf{H}$ to $\mathbf{H}$ is surjective by the Lang--Steinberg theorem \cite[Theorem~1.4.8]{GeckMalle}.

By Theorem~\ref{thm:universal-covering-groups}, it remains to verify Condition~\ref{cond:quasisimple-groups} for the quasisimple groups $G=\mathbf{G}^F$, where $\mathbf{G}$ is a simple simply connected algebraic group and $F$ is a Steinberg endomorphism of $\mathbf{G}$. Let $G$ be such a group. We fix \emph{Chevalley generators} $u_\beta(t)$ of $\mathbf{G}$ \cite[\S 1.12]{GorensteinLyonsSolomon1998} and write $F_p$ for the Steinberg endomorphism with $F_p(u_\beta(t))=u_\beta(t^p)$. If $p=2$ and $\mathbf{G}$ has one of the types $\mathsf{B}_2=\mathsf{C}_2$ and $\mathsf{F}_4$, or if $p=3$ and $\mathbf{G}$ has type $\mathsf{G}_2$, then we also fix the Steinberg endomorphism with square $F_p$ defined in \cite[Theorem~1.15.4(b)]{GorensteinLyonsSolomon1998}. For a symmetry $\gamma$ of the Dynkin diagram that preserves the lengths of the roots, there is a unique automorphism of the algebraic group $\mathbf{G}$ that maps $u_{\pm\beta}(t)$ to $u_{\pm\gamma(\beta)}(t)$ for all simple roots $\beta$ \cite[Theorem~1.15.2(a),(b)]{GorensteinLyonsSolomon1998}. We denote it by $\gamma$ as well and call it a \emph{graph automorphism} of $\mathbf{G}$. The identity is allowed. Every graph automorphism commutes with $F_p$ \cite[Theorem~1.15.7(d)]{GorensteinLyonsSolomon1998}. After conjugation of $F$ by an inner automorphism of $\mathbf{G}$, which replaces $G$ by an isomorphic group, we have $F=\gamma F_p^f$ for a graph automorphism $\gamma$ and an integer $f\ge1$, or $F$ is an odd positive power of the fixed endomorphism with square $F_p$ \cite[Theorem~2.2.3]{GorensteinLyonsSolomon1998}.

Let $\pi_{\mathrm{ad}}\colon\mathbf{G}\to\mathbf{G}_{\mathrm{ad}}$ be the adjoint quotient and let $F_{\mathrm{ad}}$ be the Steinberg endomorphism of $\mathbf{G}_{\mathrm{ad}}$ with $\pi_{\mathrm{ad}}F=F_{\mathrm{ad}}\pi_{\mathrm{ad}}$. If $\pi_{\mathrm{ad}}(g)$ is fixed by $F_{\mathrm{ad}}$, then $F(g)\in g\Zent(\mathbf{G})$, and the automorphism $\operatorname{Int}(g)\colon h\mapsto ghg^{-1}$ of $\mathbf{G}$ commutes with $F$. So it induces an automorphism of $G$ that depends only on $\pi_{\mathrm{ad}}(g)$. The automorphisms of $G$ obtained in this way are called \emph{inner-diagonal automorphisms}. Let $\operatorname{Inndiag}(G)$ be the group of these automorphisms and let $\operatorname{Outdiag}(G)=\operatorname{Inndiag}(G)/\operatorname{Inn}(G)$. Let $E$ be the subgroup of $\Aut(G)$ generated by the restrictions of $F_p$, of the fixed endomorphism with square $F_p$ if there is one, and of the graph automorphisms that commute with $F$. Then
\begin{equation}\label{eq:automorphism-group}
 \Aut(G)=\operatorname{Inndiag}(G)\rtimes E
 \qquad\text{and}\qquad
 \operatorname{Outdiag}(G)\cong\Zent(G),
\end{equation}
where the isomorphism commutes with the actions of $\Aut(G)$. In particular, $\Out(G)$ is the semidirect product of $\operatorname{Outdiag}(G)$ and the image of $E$, which is isomorphic to $E$. These results are proved for $G/\Zent(G)$ in \cite[Theorem~2.5.12(a)--(c)]{GorensteinLyonsSolomon1998}, and they hold for $G$ by \cite[Theorem~2.5.14(d)--(f)]{GorensteinLyonsSolomon1998}.

Now let $\mathbf{G}$ be any connected reductive group with a Steinberg endomorphism $F$, let $G=\mathbf{G}^F$ and let $(\mathbf{G}^*,F^*)$ be dual to $(\mathbf{G},F)$ \cite[Definition~1.5.17]{GeckMalle}. For an $F$-stable maximal torus $\mathbf{T}$ of $\mathbf{G}$ and $\theta\in\Irr(\mathbf{T}^F)$, let $R_{\mathbf{T}}^{\mathbf{G}}(\theta)$ be the \emph{Deligne--Lusztig character} \cite[Definition~2.2.6]{GeckMalle}. If $(\mathbf{T},\theta)$ corresponds by duality to a pair $(\mathbf{T}^*,s)$, where $\mathbf{T}^*$ is an $F^*$-stable maximal torus of $\mathbf{G}^*$ and $s\in\mathbf{T}^{*F^*}$, then we also write $R_{\mathbf{T}^*}^{\mathbf{G}}(s)$ for $R_{\mathbf{T}}^{\mathbf{G}}(\theta)$ \cite[Corollary~2.5.14 and Definition~2.5.17]{GeckMalle}. For a semisimple element $s\in\mathbf{G}^{*F^*}$, the \emph{rational Lusztig series} $\mathcal{E}(G,s)$ is the set of all $\rho\in\Irr(G)$ with $\langle\rho,R_{\mathbf{T}^*}^{\mathbf{G}}(s)\rangle\ne0$ for some $F^*$-stable maximal torus $\mathbf{T}^*$ that contains $s$ \cite[Definition~2.6.1]{GeckMalle}. The elements of $\mathcal{E}(G,1)$ are the \emph{unipotent characters} of $G$. If $s$ runs over representatives of the classes of semisimple elements of $\mathbf{G}^{*F^*}$, then $\Irr(G)$ is the disjoint union of the sets $\mathcal{E}(G,s)$ \cite[Theorem~2.6.2]{GeckMalle}.

Let $\mathbf{P}$ be a parabolic subgroup of $\mathbf{G}$ with unipotent radical $\mathbf{U}$ and an $F$-stable Levi subgroup $\mathbf{L}$, and let $L=\mathbf{L}^F$. The group $\mathbf{P}$ itself need not be $F$-stable. The group $G\times L$ acts on the variety
\[
 \mathbf{Y}_{\mathbf{U}}=\{\,g\mathbf{U}\in\mathbf{G}/\mathbf{U} : g^{-1}F(g)\in\mathbf{U}\,F(\mathbf{U})\,\}
\]
by $(x,l)\cdot g\mathbf{U}=xgl^{-1}\mathbf{U}$. Let $\ell\ne p$ be a prime. We fix an isomorphism between $\overline{\Q}_\ell$ and $\C$. Let $\Omega$ be the virtual character of $G\times L$ on the alternating sum of the $\ell$-adic cohomology groups with compact support of $\mathbf{Y}_{\mathbf{U}}$. \emph{Lusztig induction} from $L$ to $G$ with respect to $\mathbf{P}$ is the linear map $R_{\mathbf{L}\subseteq\mathbf{P}}^{\mathbf{G}}$ on virtual characters with
\[
 \langle R_{\mathbf{L}\subseteq\mathbf{P}}^{\mathbf{G}}(\psi),\chi\rangle=\langle\Omega,\chi\times\overline{\psi}\rangle\qquad\text{for $\psi\in\Irr(L)$ and $\chi\in\Irr(G)$}
\]
as in \cite[Definitions~9.1.1 and 9.1.3 and Proposition~9.1.6]{DigneMichel2020}. If $\mathbf{L}=\mathbf{T}$ is a maximal torus, then by \cite[Lemma~9.1.5]{DigneMichel2020} we have $R_{\mathbf{L}\subseteq\mathbf{P}}^{\mathbf{G}}(\theta)=R_{\mathbf{T}}^{\mathbf{G}}(\theta)$ for $\theta\in\Irr(\mathbf{T}^F)$. By \cite[Corollary~2.2.9]{GeckMalle}, this virtual character does not depend on $\mathbf{P}$.

\subsection{Lusztig induction and Lusztig series}
We first give three formulas for Deligne--Lusztig characters.

\begin{lemma}\label{lem:deligne-lusztig-characters}
Let $\mathbf{G}$ be a connected reductive group with a Steinberg endomorphism $F$, let $\mathbf{T}$ be an $F$-stable maximal torus of $\mathbf{G}$ and let $\theta\in\Irr(\mathbf{T}^F)$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For the Deligne--Lusztig characters of $\mathbf{G}^F$, we have $R_{\mathbf{T}}^{\mathbf{G}}(\theta)^\sigma=R_{\mathbf{T}}^{\mathbf{G}}(\theta^\sigma)$ for all $\sigma\in\mathcal{G}=\Gal(\Qab/\Q)$.
\item Let $F'$ be a Steinberg endomorphism of $\mathbf{G}$ and let $\tau$ be a bijective morphism of algebraic groups $\mathbf{G}\to\mathbf{G}$ with $\tau F=F'\tau$. Then $\tau$ maps $\mathbf{G}^F$ onto $\mathbf{G}^{F'}$, the group $\tau(\mathbf{T})$ is an $F'$-stable maximal torus of $\mathbf{G}$, and for the Deligne--Lusztig characters of $\mathbf{G}^{F'}$ and $\mathbf{G}^F$ we have
\[
 R_{\tau(\mathbf{T})}^{\mathbf{G}}(\theta\circ\tau^{-1})=R_{\mathbf{T}}^{\mathbf{G}}(\theta)\circ\tau^{-1}.
\]
\item Let $\tau$ be a bijective morphism of algebraic groups $\mathbf{G}\to\mathbf{G}$ that commutes with $F$. Suppose that $v\in\mathbf{G}$ and $k\in\Z$ satisfy $v\tau(t)v^{-1}=t^k$ for all $t$ in a maximal torus $\mathbf{S}$ of $\mathbf{G}$. Then $R_{\mathbf{T}}^{\mathbf{G}}(\theta)\circ\tau=R_{\mathbf{T}}^{\mathbf{G}}(\theta^k)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (i) follows from \cite[Corollary~3.3.14]{GeckMalle} with $\mathbf{L}=\mathbf{T}$. Since $\tau$ is bijective and $\tau F=F'\tau$, the first two assertions of (ii) hold by \cite[1.3.10(a)]{GeckMalle}. The formula follows from \cite[Remark~2.3.16]{GeckMalle} applied to $\tau$, the torus $\tau(\mathbf{T})$ and the character $\theta\circ\tau^{-1}$.

To prove (iii), let $\mathbf{T}=c\mathbf{S}c^{-1}$ with $c\in\mathbf{G}$ and let $b=cv\tau(c)^{-1}$. Then $b\tau(t)b^{-1}=t^k$ for all $t\in\mathbf{T}$. As $\tau(\mathbf{T})$ is a maximal torus by (ii), we have $b\tau(\mathbf{T})b^{-1}=\mathbf{T}$. Thus the elements $x\in\mathbf{G}$ with $x\tau(t)x^{-1}=t^k$ for all $t\in\mathbf{T}$ form the coset $\Cent_{\mathbf{G}}(\mathbf{T})b=\mathbf{T}b$. Since $F(\mathbf{T})=\mathbf{T}$ and $F\tau=\tau F$, this coset is $F$-stable. So by the Lang--Steinberg theorem \cite[Example~1.4.11(b)]{GeckMalle}, it contains an element of $\mathbf{G}^F$, and we replace $b$ by such an element. Then $a=\operatorname{Int}(b)\tau$ commutes with $F$, and $\theta\circ a=\theta^k$ on $\mathbf{T}^F$. By (ii) for $a$ and $\theta^k$, we have $R_{\mathbf{T}}^{\mathbf{G}}(\theta^k)=R_{\mathbf{T}}^{\mathbf{G}}(\theta)\circ a=R_{\mathbf{T}}^{\mathbf{G}}(\theta)\circ\tau$, since $R_{\mathbf{T}}^{\mathbf{G}}(\theta)$ is a class function.
\end{proof}

We describe the geometric Lusztig series by pairs on which the bijective morphisms of $\mathbf{G}$ act. In the proof of Theorem~\ref{thm:automorphisms-of-the-root-datum}, we use Lusztig induction from a Levi subgroup that contains the stabiliser of one of these pairs. By Lemma~\ref{lem:geometric-lusztig-series}, this map is up to a sign a bijection between two geometric Lusztig series.

Let $(\Q/\Z)_{p'}$ be the subgroup of all elements of $\Q/\Z$ of order prime to $p$ and let $\mu_{p'}$ be the group of all roots of unity in $\C$ of order prime to $p$. As in \cite[2.4.4]{GeckMalle}, we fix isomorphisms $(\Q/\Z)_{p'}\cong\overline{\mathbb{F}}_p^\times$ and $\iota_p\colon\overline{\mathbb{F}}_p^\times\to\mu_{p'}$ whose composite maps the class of $z$ to $\exp(2\pi iz)$. Let $\mathbf{T}$ be an $F$-stable maximal torus of $\mathbf{G}$ and let $\varphi$ be the endomorphism $\lambda\mapsto\lambda\circ F$ of $X(\mathbf{T})$. Every $\theta\in\Irr(\mathbf{T}^F)$ has the form $\theta(t)=\iota_p(\lambda(t))$ for some $\lambda\in X(\mathbf{T})$, which is unique modulo $(\varphi-1)X(\mathbf{T})$ \cite[Proposition~11.1.7(i)]{DigneMichel2020}. We say that $\lambda$ \emph{restricts to} $\theta$. The map $\varphi-1$ is invertible on $\Q\otimes X(\mathbf{T})$, and the index of $(\varphi-1)X(\mathbf{T})$ in $X(\mathbf{T})$ is $|\mathbf{T}^F|$, which is prime to $p$. So the class of $(\varphi-1)^{-1}\lambda$ modulo $X(\mathbf{T})$ has an order prime to $p$, and we define
\begin{equation}\label{eq:element-corresponding-to-a-character}
 \theta^\sharp=(\varphi-1)^{-1}\lambda+X(\mathbf{T})\in X(\mathbf{T})\otimes(\Q/\Z)_{p'}.
\end{equation}
Then $\theta\mapsto\theta^\sharp$ is an isomorphism from $\Irr(\mathbf{T}^F)$ onto the group of all elements of $X(\mathbf{T})\otimes(\Q/\Z)_{p'}$ that are fixed by $\varphi$. If we replace $F$ by $F^a$ with $a\ge1$ and $\theta$ by its composite with the norm map from $\mathbf{T}^{F^a}$ to $\mathbf{T}^F$, then $\lambda$ is replaced by $(1+\varphi+\cdots+\varphi^{a-1})\lambda$, and $\theta^\sharp$ does not change. So $\theta^\sharp$ is the element that Digne and Michel \cite[p.~164]{DigneMichel2020} assign to $\theta$.

We consider pairs $(\mathbf{T},\kappa)$, where $\mathbf{T}$ is a maximal torus of $\mathbf{G}$ and $\kappa\in X(\mathbf{T})\otimes(\Q/\Z)_{p'}$. Let $\tau$ be a bijective morphism of $\mathbf{G}$. Since $\tau$ is bijective, the map $\lambda\mapsto\lambda\circ\tau$ from $X(\tau(\mathbf{T}))$ to $X(\mathbf{T})$ is injective, and its cokernel is a finite $p$-group. So it induces an isomorphism from $X(\tau(\mathbf{T}))\otimes(\Q/\Z)_{p'}$ onto $X(\mathbf{T})\otimes(\Q/\Z)_{p'}$. We define
\begin{equation}\label{eq:action-of-morphisms-on-pairs}
 \tau(\mathbf{T},\kappa)=(\tau(\mathbf{T}),\kappa'),
\end{equation}
where $\kappa'$ is the element that this isomorphism maps to $\kappa$. In particular, $\mathbf{G}$ acts on the pairs by conjugation. We write $\Norm_{\mathbf{G}}(\mathbf{T},\kappa)$ for the stabiliser of $(\mathbf{T},\kappa)$ in $\mathbf{G}$.

Two pairs $(\mathbf{T},\theta)$ and $(\mathbf{T}',\theta')$ are \emph{geometrically conjugate} if and only if $(\mathbf{T},\theta^\sharp)$ and $(\mathbf{T}',\theta'^\sharp)$ are conjugate under $\mathbf{G}$ \cite[Proposition~11.1.8]{DigneMichel2020}. By the exclusion theorem \cite[Theorem~2.3.2]{GeckMalle}, this holds if $R_{\mathbf{T}}^{\mathbf{G}}(\theta)$ and $R_{\mathbf{T}'}^{\mathbf{G}}(\theta')$ have a common irreducible constituent.

Let $\mathbf{T}_0\le\mathbf{G}$ and $\mathbf{T}_0^*\le\mathbf{G}^*$ be the maximally split tori by which the duality is defined. For all maximal tori $\mathbf{T}$ of $\mathbf{G}$ and $\mathbf{T}^*$ of $\mathbf{G}^*$, we obtain from $X(\mathbf{T}_0)\cong Y(\mathbf{T}_0^*)$ by conjugation in $\mathbf{G}$ and $\mathbf{G}^*$ an isomorphism $X(\mathbf{T})\cong Y(\mathbf{T}^*)$, which is unique up to the actions of the Weyl groups. It maps the roots of $\mathbf{G}$ to the coroots of $\mathbf{G}^*$ and is compatible with the actions of the Weyl groups. The induced isomorphism is
\begin{equation}\label{eq:duality-for-maximal-tori}
 X(\mathbf{T})\otimes(\Q/\Z)_{p'}\cong Y(\mathbf{T}^*)\otimes\overline{\mathbb{F}}_p^\times\cong\mathbf{T}^*.
\end{equation}

We need three properties of $\theta^\sharp$ for the proof of Theorem~\ref{thm:automorphisms-of-the-root-datum} and in Section~\ref{sec:special-linear-and-unitary-groups}.

\begin{lemma}\label{lem:characters-of-maximal-tori}
Let $\mathbf{G}$ be a connected reductive group with a Steinberg endomorphism $F$, let $\mathbf{T}$ be an $F$-stable maximal torus of $\mathbf{G}$, let $\theta\in\Irr(\mathbf{T}^F)$ and let $\theta^\sharp\in X(\mathbf{T})\otimes(\Q/\Z)_{p'}$ be the element in \eqref{eq:element-corresponding-to-a-character}. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppose that $\mathbf{T}$ is the direct product of tori $\mathbf{T}_1,\dots,\mathbf{T}_a$ with $F(\mathbf{T}_i)=\mathbf{T}_{i+1}$ for $1\le i<a$ and $F(\mathbf{T}_a)=\mathbf{T}_1$. Then the projection onto $\mathbf{T}_1$ restricts to an isomorphism from $\mathbf{T}^F$ onto $\mathbf{T}_1^{F^a}$. If $\theta_1\in\Irr(\mathbf{T}_1^{F^a})$ corresponds to $\theta$ under this isomorphism, then the component of $\theta^\sharp$ in $X(\mathbf{T}_1)\otimes(\Q/\Z)_{p'}$ is the element $\theta_1^\sharp$ defined with respect to $F^a$.
\item Let $F'$ be a Steinberg endomorphism of $\mathbf{G}$ and let $\tau$ be a bijective morphism of algebraic groups $\mathbf{G}\to\mathbf{G}$ with $\tau F=F'\tau$. Then for the action of $\tau$ on pairs in \eqref{eq:action-of-morphisms-on-pairs}, we have
\[
 \tau(\mathbf{T},\theta^\sharp)=(\tau(\mathbf{T}),(\theta\circ\tau^{-1})^\sharp),
\]
where $(\theta\circ\tau^{-1})^\sharp$ is defined with respect to $F'$. In particular, $F(\mathbf{T},\theta^\sharp)=(\mathbf{T},\theta^\sharp)$.
\item Let $(\mathbf{G}^*,F^*)$ be dual to $(\mathbf{G},F)$ and suppose that $(\mathbf{T},\theta)$ corresponds by duality to a pair with second component $s\in\mathbf{G}^{*F^*}$. Then for every maximal torus $\mathbf{T}^*$ of $\mathbf{G}^*$ that contains $s$, there is an isomorphism $X(\mathbf{T})\cong Y(\mathbf{T}^*)$ given by the duality such that the induced isomorphism in \eqref{eq:duality-for-maximal-tori} maps $\theta^\sharp$ to $s$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) An element of $\mathbf{T}$ is fixed by $F$ if and only if it has the form $tF(t)\cdots F^{a-1}(t)$ with $t\in\mathbf{T}_1^{F^a}$. So the norm map from $\mathbf{T}^{F^a}$ to $\mathbf{T}^F$ restricts to an isomorphism from $\mathbf{T}_1^{F^a}$ onto $\mathbf{T}^F$, and its inverse is the projection onto $\mathbf{T}_1$. Hence $\theta_1$ is the restriction to $\mathbf{T}_1^{F^a}$ of the composite of $\theta$ with the norm map. Since $\theta^\sharp$ can be computed with $F^a$ and this composite, and since $F^a$ stabilises each of the tori $\mathbf{T}_i$, the component of $\theta^\sharp$ in $X(\mathbf{T}_1)\otimes(\Q/\Z)_{p'}$ is $\theta_1^\sharp$ for $F^a$.

(ii) By Lemma~\ref{lem:deligne-lusztig-characters}(ii), the torus $\tau(\mathbf{T})$ is $F'$-stable, and $\theta\circ\tau^{-1}$ is a character of $\tau(\mathbf{T})^{F'}$. If $\lambda\in X(\tau(\mathbf{T}))$ restricts to $\theta\circ\tau^{-1}$, then $\lambda\circ\tau$ restricts to $\theta$. Moreover, we have $(\beta\circ F')\circ\tau=(\beta\circ\tau)\circ F$ for all $\beta\in X(\tau(\mathbf{T}))$. Hence by \eqref{eq:element-corresponding-to-a-character}, the isomorphism used in the definition \eqref{eq:action-of-morphisms-on-pairs} maps $(\theta\circ\tau^{-1})^\sharp$ to $\theta^\sharp$. This proves the first assertion. The second one is the case $\tau=F'=F$, since $F$ acts trivially on $\mathbf{T}^F$.

(iii) Let $\mathbf{T}=g\mathbf{T}_0g^{-1}$ with $g\in\mathbf{G}$, and let $w$ be the element of the Weyl group of $\mathbf{G}$ with respect to $\mathbf{T}_0$ represented by $\dot{w}=g^{-1}F(g)$. By (ii), conjugation by $g^{-1}$ takes $\theta^\sharp$ to $\theta_0^\sharp$ for $\theta_0=\theta\circ\operatorname{Int}(g)$ and $F'=\operatorname{Int}(\dot{w})F$. Write $\theta_0^\sharp$ as the class of $(w.\beta)/r$, where $\beta\in X(\mathbf{T}_0)$, $w.\beta=\beta\circ\operatorname{Int}(\dot{w}^{-1})$ and $r\ge1$ is prime to $p$. Since $(w.\beta)\circ F'=\beta\circ F$, by \eqref{eq:element-corresponding-to-a-character} the character $(\beta\circ F-w.\beta)/r$ restricts to $\theta_0$. Thus the class of $\beta/r$ corresponds to a conjugate of $s$ in $\mathbf{T}_0^*$ by \cite[2.4.5, Lemma~2.5.7 and Corollary~2.5.14]{GeckMalle}. This class and $\theta_0^\sharp$ lie in the same Weyl group orbit. So each isomorphism in \eqref{eq:duality-for-maximal-tori} maps $\theta^\sharp$ to a conjugate of $s$ in $\mathbf{T}^*$. Since these conjugates form a single Weyl group orbit by \cite[Corollary~1.3.6(iv)]{DigneMichel2020}, we can choose the isomorphism such that it maps $\theta^\sharp$ to $s$.
\end{proof}

The \emph{geometric Lusztig series} given by the $\mathbf{G}$-orbit of $(\mathbf{T},\theta^\sharp)$ is the set of all irreducible constituents of the virtual characters $R_{\mathbf{T}'}^{\mathbf{G}}(\theta')$ for which $(\mathbf{T}',\theta'^\sharp)$ lies in this orbit \cite[Definition~11.3.1]{DigneMichel2020}. The geometric Lusztig series given by distinct orbits are disjoint. If $(\mathbf{T},\theta)$ corresponds by duality to a pair with second component $s$, then by Lemma~\ref{lem:characters-of-maximal-tori}(iii) and \cite[Remark~2.6.3(a)]{GeckMalle} the geometric Lusztig series given by the orbit of $(\mathbf{T},\theta^\sharp)$ is the union of the rational Lusztig series $\mathcal{E}(G,s')$ for all $s'\in\mathbf{G}^{*F^*}$ that are conjugate to $s$ in $\mathbf{G}^*$.

\begin{lemma}\label{lem:geometric-lusztig-series}
Let $\mathbf{G}$ be a connected reductive group with a Steinberg endomorphism $F$ and let $\mathbf{L}$ be an $F$-stable Levi subgroup of a parabolic subgroup $\mathbf{P}$ of $\mathbf{G}$. For an $F$-stable maximal torus $\mathbf{T}$ of $\mathbf{G}$ and $\theta\in\Irr(\mathbf{T}^F)$, let $\theta^\sharp$ be as in \eqref{eq:element-corresponding-to-a-character}. Suppose that $\mathbf{L}$ contains the stabiliser $\Norm_{\mathbf{G}}(\mathbf{T},\theta^\sharp)$ of the pair $(\mathbf{T},\theta^\sharp)$ in $\mathbf{G}$. Then $\mathbf{T}\le\mathbf{L}$. Moreover, for Lusztig induction from $L=\mathbf{L}^F$ to $G=\mathbf{G}^F$ with respect to $\mathbf{P}$ there is a sign $\varepsilon$ such that $\varepsilon R_{\mathbf{L}\subseteq\mathbf{P}}^{\mathbf{G}}$ is a bijection from the geometric Lusztig series of $L$ given by the $\mathbf{L}$-orbit of $(\mathbf{T},\theta^\sharp)$ onto the geometric Lusztig series of $G$ given by the $\mathbf{G}$-orbit of $(\mathbf{T},\theta^\sharp)$.
\end{lemma}

\begin{proof}
Since $\mathbf{T}\le \Norm_{\mathbf{G}}(\mathbf{T},\theta^\sharp)$, we have $\mathbf{T}\le\mathbf{L}$. Let $\mathbf{L}^*$ be an $F^*$-stable Levi subgroup of $\mathbf{G}^*$ dual to $\mathbf{L}$, and let $(\mathbf{T}^*,s)$ be a pair in $\mathbf{L}^*$ that corresponds to $(\mathbf{T},\theta)$ for $\mathbf{L}$ and therefore also for $\mathbf{G}$ by the discussion after \cite[Proposition~11.4.1]{DigneMichel2020}. By \cite[Theorem~11.4.3(ii)]{DigneMichel2020}, it is sufficient to show that $\Cent_{\mathbf{G}^*}(s)\le\mathbf{L}^*$.

By Lemma~\ref{lem:characters-of-maximal-tori}(iii) for $\mathbf{L}$, there is an isomorphism $X(\mathbf{T})\cong Y(\mathbf{T}^*)$ given by the duality between $\mathbf{L}$ and $\mathbf{L}^*$ such that the induced isomorphism maps $\theta^\sharp$ to $s$. The isomorphism $X(\mathbf{T})\cong Y(\mathbf{T}^*)$ carries the Weyl groups of $\mathbf{G}$ and $\mathbf{L}$ with respect to $\mathbf{T}$ to the Weyl groups of $\mathbf{G}^*$ and $\mathbf{L}^*$ with respect to $\mathbf{T}^*$. Under this correspondence, the stabiliser of $\theta^\sharp$ in the Weyl group of $\mathbf{G}$ maps to the stabiliser $W(s)$ of $s$ in the Weyl group of $\mathbf{G}^*$. So by hypothesis, $W(s)$ is contained in the Weyl group of $\mathbf{L}^*$. Let $\beta$ be a root of $\mathbf{G}^*$ with $\beta(s)=1$. The reflection in $\beta$ fixes $s$ and therefore belongs to the Weyl group of $\mathbf{L}^*$. By \cite[Lemma~3.3.7]{DigneMichel2020}, it follows that $\beta$ is a root of $\mathbf{L}^*$. Since $\Cent_{\mathbf{G}^*}(s)$ is generated by $\mathbf{T}^*$, the root subgroups of the roots $\beta$ with $\beta(s)=1$ and representatives of the elements of $W(s)$ \cite[Theorem~14.2]{MalleTesterman}, it is contained in $\mathbf{L}^*$.
\end{proof}

\subsection{Groups of automorphisms}
In this subsection, we extend the automorphisms of $G$ to automorphisms of the abstract group $\mathbf{G}$. We need these extensions for the proof of Theorem~\ref{thm:automorphisms-of-the-root-datum} and in later sections. Let $\mathbf{G}$ be simple and simply connected and let $G$ be quasisimple. We write $\Aut_0(\mathbf{G})$ for the group of automorphisms of the algebraic group $\mathbf{G}$ and $\Aut_1(\mathbf{G})$ for the group of all automorphisms $x$ of the abstract group $\mathbf{G}$ such that $x$ or $x^{-1}$ is a morphism of algebraic groups. Let $F_0$ be the fixed Steinberg endomorphism with square $F_p$ if there is one, and let $F_0=F_p$ otherwise. Each element of $\Aut_1(\mathbf{G})$ has a unique expression $xF_0^i$ with $x\in\Aut_0(\mathbf{G})$ and $i\in\Z$, and it is a Steinberg endomorphism if and only if $i>0$ \cite[Theorem~1.15.7(a),(b)]{GorensteinLyonsSolomon1998}. Since $\Aut_0(\mathbf{G})$ is normal in $\Aut_1(\mathbf{G})$, we obtain a surjective homomorphism $\deg\colon\Aut_1(\mathbf{G})\to\Z$ with $\deg(xF_0^i)=i$ and kernel $\Aut_0(\mathbf{G})$. Let
\begin{equation}\label{eq:group-of-lifts}
 \mathfrak{X}=\{x\in\Aut_1(\mathbf{G}) : xF=Fx\}.
\end{equation}
An element $x\in\mathfrak{X}$ is called a \emph{lift} of its restriction $x|_G\in\Aut(G)$. For $B\le\Aut(G)$, let $\Cent_G(B)$ be the group of all elements of $G$ that are fixed by $B$.

\begin{lemma}\label{lem:lifts-of-automorphisms}
Let $\mathbf{G}$ be a simple simply connected algebraic group over $\overline{\mathbb{F}}_p$ with a Steinberg endomorphism $F$ such that $G=\mathbf{G}^F$ is quasisimple, and let $\mathfrak{X}$ be the group of lifts in \eqref{eq:group-of-lifts} with the homomorphism $\deg\colon\mathfrak{X}\to\Z$. For parts (iii) to (v), let $B$ be a subgroup of $\Aut(G)$, let $\mathfrak{X}_B=\{x\in\mathfrak{X}:x|_G\in B\}$ be the group of all lifts of elements of $B$, let $B_0$ be the kernel of $\deg$ on $\mathfrak{X}_B$ and let $F_B$ be an element of least positive degree in $\mathfrak{X}_B$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item We have $\Cent_{\mathbf{G}}(G)=\Zent(\mathbf{G})$ and $\Zent(G)=\Zent(\mathbf{G})\cap G$.
\item The restriction $\mathfrak{X}\to\Aut(G)$ is surjective, and its kernel is $\langle F\rangle$. Every element of $\Aut(G)$ has a lift that is a Steinberg endomorphism of $\mathbf{G}$.
\item We have $\mathfrak{X}_B=B_0\rtimes\langle F_B\rangle$, and restriction to $G$ is an isomorphism from $B_0$ onto a normal subgroup of $B$ that contains $B\cap\operatorname{Inn}(G)$.
\item With $B_0$ regarded as a subgroup of $B$ by (iii), the quotient $B/B_0$ is cyclic of order $n_0=\deg F/\deg F_B$ and is generated by the image of $F_B|_G$. Moreover, we have $F_B^{\,n_0}F^{-1}\in B_0$ and $\Cent_G(B)=(\mathbf{G}^{B_0})^{F_B}$.
\item The restrictions of $F$ and $F_B$ to $\mathbf{J}=(\mathbf{G}^{B_0})^\circ$ are Steinberg endomorphisms of $\mathbf{J}$.
\end{enumerate}
\end{lemma}

\begin{proof}
The group $G$ is generated by its $p$-elements \cite[Theorem~24.15]{MalleTesterman}. So (i) follows from \cite[Proposition~2.5.9(a)]{GorensteinLyonsSolomon1998}.

To prove (ii), we use the adjoint quotient. It induces isomorphisms from $\Aut_1(\mathbf{G})$ onto $\Aut_1(\mathbf{G}_{\mathrm{ad}})$ \cite[Theorem~1.15.6(c)]{GorensteinLyonsSolomon1998} and from $\Aut(G)$ onto $\Aut(G/\Zent(G))$ \cite[Theorem~2.5.14(d)]{GorensteinLyonsSolomon1998}. The image of $G$ in $\mathbf{G}_{\mathrm{ad}}$ is isomorphic to $G/\Zent(G)$ and is generated by the $p$-elements of $\mathbf{G}_{\mathrm{ad}}^{F_{\mathrm{ad}}}$ \cite[proof of Theorem~2.2.6]{GorensteinLyonsSolomon1998}. So the first assertion follows from the corresponding statement for $\mathbf{G}_{\mathrm{ad}}$ in \cite[Theorem~2.5.4]{GorensteinLyonsSolomon1998}. If $x$ is a lift of an element of $\Aut(G)$, then $xF^i$ is a lift of the same element for every $i\ge0$, and its degree is positive for large $i$. This proves (ii).

To prove (iii), we note that $F\in\mathfrak{X}_B$ and $\deg F>0$. So $B_0\cap\langle F\rangle=1$, and by (ii) restriction to $G$ is injective on the normal subgroup $B_0$ of $\mathfrak{X}_B$. If the inner automorphism of $G$ given by $n\in G$ belongs to $B$, then conjugation by $n$ on $\mathbf{G}$ is a lift of degree~$0$ and belongs to $B_0$. The degree of every element of $\mathfrak{X}_B$ is a multiple of $\deg F_B$. This proves (iii).

By (ii), the inverse image in $\mathfrak{X}_B$ of the subgroup $B_0$ of $B$ is $B_0\langle F\rangle$, the group of all elements of $\mathfrak{X}_B$ whose degree is divisible by $\deg F$. Hence $B/B_0$ is cyclic of order $n_0$ and is generated by the image of $F_B|_G$. The element $F_B^{\,n_0}F^{-1}$ has degree~$0$. An element of $\mathbf{G}$ that is fixed by $\mathfrak{X}_B$ is fixed by $F$ and lies in $G$. So $\Cent_G(B)$ is the group of all elements of $\mathbf{G}$ that are fixed by $\mathfrak{X}_B=B_0\langle F_B\rangle$. This proves (iv).

Since $F$ and $F_B$ have positive degree, they are Steinberg endomorphisms of $\mathbf{G}$. Both maps normalise $B_0$ and therefore map $\mathbf{G}^{B_0}$ onto itself. As bijective morphisms, they permute its finite set of connected components and hence map $\mathbf{J}$ onto itself. This proves (v).
\end{proof}

\begin{corollary}\label{cor:degrees-of-lifts}
Let $\mathbf{G}$, $F$, $G$, $B$, $\mathfrak{X}_B$ and $B_0$ be as in Lemma~\ref{lem:lifts-of-automorphisms}. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The degree of a lift modulo $\deg F$ defines a homomorphism from $\Aut(G)$ to $\Z/(\deg F)\Z$. It is trivial on $\operatorname{Inndiag}(G)$, and its kernel on $B$ is $B_0$.
\item Let $\Lambda$ be a group of graph automorphisms of $\mathbf{G}$, and let $F_0$ be the Steinberg endomorphism defined before \eqref{eq:group-of-lifts}. Then $F_0$ commutes with every element of $\Lambda$. Suppose now that every element of $\Lambda$ commutes with $F$ and that the group $\langle F_0\rangle\times\Lambda$ contains $F$ and induces on $G$ a group that contains $B$. Then $\mathfrak{X}_B\le\langle F_0\rangle\times\Lambda$ and $B_0=\{\delta\in\Lambda : \delta|_G\in B\}$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) By Lemma~\ref{lem:lifts-of-automorphisms}(ii), two lifts of the same automorphism differ by a power of $F$. Hence the degree modulo $\deg F$ defines a homomorphism, and an element of $B$ lies in its kernel if and only if it has a lift of degree~$0$. These elements form $B_0$. Every inner-diagonal automorphism has a lift of degree~$0$ by the definition before \eqref{eq:automorphism-group}.

(ii) Every graph automorphism commutes with $F_p$, and the identity is the only graph automorphism if $F_0\ne F_p$. Thus $F_0$ commutes with every element of $\Lambda$. Under the further assumptions, $\langle F_0\rangle\times\Lambda$ consists of lifts. It contains all lifts of elements of $B$, because two lifts of the same automorphism differ by a power of $F$. Its elements of degree~$0$ form $\Lambda$.
\end{proof}

We apply the following lemma to an abelian subgroup of $\Out(G)\times\mathcal{G}$ in Proposition~\ref{prop:galois-conjugates} and to nilpotent subgroups of $\Out(G)$ in Sections~\ref{sec:groups-of-types-b-c-and-d} and~\ref{sec:groups-of-types-e-six-and-e-seven}. The group $A$ in the lemma need not be finite, because $\mathcal{G}$ is infinite.

\begin{lemma}\label{lem:nilpotent-subgroup}
Let $V_1$ be a finite normal subgroup of a group $A$, let $C$ be a subgroup of $A$ and let $B_1$ be a nilpotent subgroup of $V_1C$. Suppose that $b\in B_1$ and $\Cent_{V_1}(b)=1$. Then a conjugate of $B_1$ under $V_1$ is contained in $C$.
\end{lemma}

\begin{proof}
Since $\Cent_{V_1}(b)=1$, the $|V_1|$ conjugates $v^{-1}bv$ with $v\in V_1$ form the coset $V_1b$. As $b\in V_1C$, the intersection $V_1b\cap C$ has $|V_1\cap C|$ elements. The element $b$ fixes $vC$ by left multiplication if and only if $v^{-1}bv\in C$. Each left coset of $C$ in $V_1C$ has $|V_1\cap C|$ representatives in $V_1$. Thus $b$ fixes exactly one such coset $vC$.

Let $x\in B_1$. If $x^{-1}bxb^{-1}$ fixes $vC$, then so does $x^{-1}bx$. Hence $b$ fixes $xvC$, and by uniqueness we have $xvC=vC$. The map $x\mapsto x^{-1}bxb^{-1}$ sends each term of the lower central series of $B_1$ into the next. As $B_1$ is nilpotent, induction from the last term $1$ shows that every element of $B_1$ fixes $vC$. Thus $v^{-1}B_1v\le C$.
\end{proof}

\subsection{Lusztig induction from proper Levi subgroups}
Let $\mathbf{G}$ be simple and simply connected, let $G$ be quasisimple and let $\operatorname{Inn}(G)\le D\le\Aut(G)$. Let $D_0$ and $F_D$ be as in Lemma~\ref{lem:lifts-of-automorphisms} for $B=D$. The elements of $D_0$ are automorphisms of the algebraic group $\mathbf{G}$. Each of them is the product of an inner automorphism of $\mathbf{G}$ and a graph automorphism, and it induces on the Dynkin diagram of $\mathbf{G}$ the symmetry that defines this graph automorphism \cite[Theorem~1.15.2(b)]{GorensteinLyonsSolomon1998}.

Let $\mathbf{T}^*$ be a maximal torus of $\mathbf{G}^*$. The automorphisms of the root datum of $(\mathbf{G}^*,\mathbf{T}^*)$ act on $\mathbf{T}^*\cong Y(\mathbf{T}^*)\otimes\overline{\mathbb{F}}_p^\times$. Each of them is the product of an element of the Weyl group and an automorphism that stabilises a given base of the root system, and so it induces a symmetry of the Dynkin diagram of $\mathbf{G}^*$. By duality, we regard the symmetries of the Dynkin diagram of $\mathbf{G}$ also as symmetries of this diagram.

An element of $D$ need not be the restriction of an automorphism of the algebraic group $\mathbf{G}$ that commutes with $F$. In the proof of the next theorem, we therefore replace $\mathbf{G}$ by a product of copies of $\mathbf{G}$.

\begin{theorem}\label{thm:automorphisms-of-the-root-datum}
Let $\mathbf{G}$ be a simple simply connected algebraic group over $\overline{\mathbb{F}}_p$ with a Steinberg endomorphism $F$ such that $G=\mathbf{G}^F$ is quasisimple, let $(\mathbf{G}^*,F^*)$ be dual to $(\mathbf{G},F)$, let $s\in\mathbf{G}^{*F^*}$ be semisimple, let $\rho$ belong to the rational Lusztig series $\mathcal{E}(G,s)$ and let $\operatorname{Inn}(G)\le D\le\Aut(G)_\rho$. For the group $D_0$ of Lemma~\ref{lem:lifts-of-automorphisms} with $B=D$, let $\Delta_D$ be the group of symmetries of the Dynkin diagram of $\mathbf{G}$ induced by $D_0$. Let $\mathbf{T}^*$ be a maximal torus of $\mathbf{G}^*$ that contains $s$, let $Y(\mathbf{T}^*)$ be its group of cocharacters and let $\Gamma$ be the group of all automorphisms of the root datum of $(\mathbf{G}^*,\mathbf{T}^*)$ that fix $s$ and induce an element of $\Delta_D$ on the Dynkin diagram of $\mathbf{G}^*$. If $\Gamma$ fixes a nonzero vector of $\Q\otimes Y(\mathbf{T}^*)$, then the relation $\succeq$ of Definition~\ref{def:relation-between-character-triples} holds for $\rho$ with respect to $D$.
\end{theorem}

\begin{proof}
\proofstep{We construct a product $\mathbf{H}$ of copies of $\mathbf{G}$ with a Steinberg endomorphism $\Phi$ such that $D$ acts on $\mathbf{H}$ by automorphisms of the algebraic group $\mathbf{H}$ that commute with $\Phi$. There is an isomorphism from $G$ onto $\mathbf{H}^\Phi$ that commutes with the actions of $D$.}
Let $a=F_D|_G$, let $r=|D:D_0|$ and let $\mathbf{H}$ be the group of all maps $h\colon D\to\mathbf{G}$ with $h(bd)=b(h(d))$ for all $b\in D_0$ and $d\in D$. By Lemma~\ref{lem:lifts-of-automorphisms}(iii),(iv), the elements $1,a,\dots,a^{r-1}$ represent the cosets of $D_0$ in $D$. So $h\mapsto(h(1),h(a),\dots,h(a^{r-1}))$ is an isomorphism from $\mathbf{H}$ onto $\mathbf{G}^r$, by which we regard $\mathbf{H}$ as an algebraic group. The group $D$ acts on $\mathbf{H}$ by $x(h)(d)=h(dx)$ for $x,d\in D$. If $a^i x=ba^j$ with $b\in D_0$ and $0\le i,j<r$, then $x(h)(a^i)=b(h(a^j))$. Hence $D$ acts by automorphisms of the algebraic group $\mathbf{H}$ and permutes the factors transitively. The stabiliser of the first factor is $D_0$, which acts on it as on $\mathbf{G}$ because $h(b)=b(h(1))$ for $b\in D_0$.

For $h\in\mathbf{H}$ and $d\in D$, let $\Phi(h)(d)=F_D(h(a^{-1}d))$. Since $F_D$ normalises $D_0$ and induces conjugation by $a$ on it, we have $\Phi(h)(bd)=b(\Phi(h)(d))$ for $b\in D_0$. Thus $\Phi(h)\in\mathbf{H}$. The map $\Phi$ is a morphism because $F_D$ and the elements of $D_0$ are morphisms. It commutes with $D$ and permutes the factors in one cycle. By Lemma~\ref{lem:lifts-of-automorphisms}(iv), the element $a^r$ has the lift $F_D^{\,r}F^{-1}$ in $D_0$. Hence $\Phi^r(h)(d)=F_D^{\,r}(h(a^{-r}d))=F(h(d))$, and $\Phi$ is a Steinberg endomorphism.

If $\Phi(h)=h$, then $\Phi^r(h)=h$ and hence $n=h(1)$ lies in $G$. Moreover, we have $h(a^i)=F_D^{\,i}(n)=a^i(n)$ for $0\le i<r$. Thus $h(d)=d(n)$ for all $d\in D$. Conversely, for each $n\in G$ the map $\hat{n}$ with $\hat{n}(d)=d(n)$ is fixed by $\Phi$. So $n\mapsto\hat{n}$ is an isomorphism from $G$ onto $\mathbf{H}^\Phi$, and $x(\hat{n})=\widehat{x(n)}$ for $x\in D$. For $d\in D$ and $n\in G$, we have $d\operatorname{Int}(n)=\operatorname{Int}(d(n))d$ with $\operatorname{Int}(d(n))\in D_0$. Hence the element $\operatorname{Int}(n)$ of $D$ acts on $\mathbf{H}$ as conjugation by $\hat{n}$. We regard the characters of $G$ also as characters of $\mathbf{H}^\Phi$.

\proofstep{We choose a $\Phi$-stable maximal torus $\hat{\mathbf{T}}$ of $\mathbf{H}$ and a character $\hat{\theta}\in\Irr(\hat{\mathbf{T}}^\Phi)$ such that $\rho$ is a constituent of the Deligne--Lusztig character $R_{\hat{\mathbf{T}}}^{\mathbf{H}}(\hat{\theta})$. Let $\hat{\theta}^\sharp$ be defined by \eqref{eq:element-corresponding-to-a-character} with $\Phi$ in place of $F$. For this choice, the stabiliser of $(\hat{\mathbf{T}},\hat{\theta}^\sharp)$ in $\operatorname{Inn}(\mathbf{H})D$ acts trivially on a nontrivial subtorus of $\hat{\mathbf{T}}$.}
By the definition of $\mathcal{E}(G,s)$, the character $\rho$ is a constituent of $R_{\mathbf{T}}^{\mathbf{G}}(\theta)$ for a pair $(\mathbf{T},\theta)$ that corresponds by duality to a pair with second component $s$. Since $s\in\mathbf{T}^*$, by Lemma~\ref{lem:characters-of-maximal-tori}(iii) there is an isomorphism $X(\mathbf{T})\cong Y(\mathbf{T}^*)$ given by the duality such that the induced isomorphism maps $\theta^\sharp$ to $s$. We regard $\mathbf{T}$ as a subgroup of the first factor of $\mathbf{H}$. Then $\hat{\mathbf{T}}=\prod_{i=0}^{r-1}\Phi^i(\mathbf{T})$ is a $\Phi$-stable maximal torus of $\mathbf{H}$. Let $\hat{\theta}(h)=\theta(h(1))$ for $h\in\hat{\mathbf{T}}^\Phi$. By \cite[Proposition~8.3]{Taylor2019}, the Deligne--Lusztig character $R_{\hat{\mathbf{T}}}^{\mathbf{H}}(\hat{\theta})$ corresponds to $R_{\mathbf{T}}^{\mathbf{G}}(\theta)$ under projection onto the first factor and thus has $\rho$ as a constituent.

The decomposition $X(\hat{\mathbf{T}})=\bigoplus_{i=0}^{r-1}X(\Phi^i(\mathbf{T}))$ induces a direct sum decomposition of $X(\hat{\mathbf{T}})\otimes(\Q/\Z)_{p'}$. Since $\Phi^r$ acts as $F$ on the first factor, the first component of $\hat{\theta}^\sharp$ is $\theta^\sharp$ by Lemma~\ref{lem:characters-of-maximal-tori}(i).

Let $J$ be the stabiliser of $(\hat{\mathbf{T}},\hat{\theta}^\sharp)$ in the group $\operatorname{Inn}(\mathbf{H})D$ of automorphisms of $\mathbf{H}$. Let $d\in D$. Since $d$ commutes with $\Phi$ and fixes $\rho$, by Lemma~\ref{lem:deligne-lusztig-characters}(ii) the characters $R_{\hat{\mathbf{T}}}^{\mathbf{H}}(\hat{\theta})$ and $R_{d(\hat{\mathbf{T}})}^{\mathbf{H}}(\hat{\theta}\circ d^{-1})$ have the common constituent $\rho$. Moreover, we have $d(\hat{\mathbf{T}},\hat{\theta}^\sharp)=(d(\hat{\mathbf{T}}),(\hat{\theta}\circ d^{-1})^\sharp)$ by Lemma~\ref{lem:characters-of-maximal-tori}(ii). By the exclusion theorem, there is therefore an element $g_d\in\mathbf{H}$ with
\begin{equation}\label{eq:action-on-the-pair}
 d(\hat{\mathbf{T}},\hat{\theta}^\sharp)=g_d(\hat{\mathbf{T}},\hat{\theta}^\sharp),\qquad\text{that is,}\qquad\operatorname{Int}(g_d)^{-1}d\in J.
\end{equation}
Inner automorphisms of $\mathbf{H}$ map every factor to itself, and $D$ is transitive on the factors. So by \eqref{eq:action-on-the-pair}, the group $J$ is transitive on the factors. The stabiliser $J_1$ of the first factor in $J$ acts on this factor by elements of $\operatorname{Inn}(\mathbf{G})D_0$ that fix $(\mathbf{T},\theta^\sharp)$, and these elements induce symmetries in $\Delta_D$. Therefore $J_1$ acts on $X(\mathbf{T})\cong Y(\mathbf{T}^*)$ by elements of $\Gamma$.

By hypothesis, $\Gamma$ fixes a nonzero vector of $\Q\otimes Y(\mathbf{T}^*)$. So $J_1$ fixes a nonzero vector of $\Q\otimes X(\mathbf{T})$. Since $J_1$ acts on this space through the finite group $\Gamma$, it also fixes a nonzero vector of the dual space $\Q\otimes Y(\mathbf{T})$ and hence an element $\eta\ne0$ of $Y(\mathbf{T})$. As $J$ is transitive on the factors, the $J$-orbit of $\eta$ contains exactly one element of $Y(\Phi^i(\mathbf{T}))$ for $0\le i<r$. The sum of these elements is a nonzero element of $Y(\hat{\mathbf{T}})$ that is fixed by $J$. Therefore the torus $\mathbf{S}=(\hat{\mathbf{T}}^J)^\circ$ is not trivial.

\proofstep{We construct a subgroup $R$ of $D$ that stabilises a parabolic subgroup of $\mathbf{H}$ and satisfies $D=\operatorname{Inn}(G)R$ and $\operatorname{Int}^{-1}(R)\ne G$.}
The endomorphism $\Phi$ fixes the pair $(\hat{\mathbf{T}},\hat{\theta}^\sharp)$ by Lemma~\ref{lem:characters-of-maximal-tori}(ii) and normalises $\operatorname{Inn}(\mathbf{H})D$. So it normalises $J$, and $\mathbf{S}$ and $\mathbf{L}=\Cent_{\mathbf{H}}(\mathbf{S})$ are $\Phi$-stable. Since $J$ acts trivially on $\mathbf{S}$, we have $\Norm_{\mathbf{H}}(\hat{\mathbf{T}},\hat{\theta}^\sharp)\le\mathbf{L}$. Choose $\gamma_0\in Y(\mathbf{S})$ with $\langle\beta,\gamma_0\rangle\ne0$ for all roots $\beta$ of $\mathbf{H}$ with respect to $\hat{\mathbf{T}}$ that are nontrivial on $\mathbf{S}$. The centraliser of a subtorus of $\hat{\mathbf{T}}$ is generated by $\hat{\mathbf{T}}$ and the root subgroups of the roots that are trivial on this subtorus \cite[Proposition~13.13(i),(iv)]{CabanesEnguehard}. So $\mathbf{L}$ is the centraliser of the image of $\gamma_0$. Let $\mathbf{P}$ be the group of all $g\in\mathbf{H}$ for which the limit of $\gamma_0(t)g\gamma_0(t)^{-1}$ for $t\to0$ exists, and let $\mathbf{U}$ be the group of all $g$ for which this limit is $1$. Then $\mathbf{P}$ is a parabolic subgroup of $\mathbf{H}$ with unipotent radical $\mathbf{U}$ and Levi subgroup $\mathbf{L}$ \cite[Proposition~8.4.5 and Theorem~13.4.2(i)]{Springer1998}.

Let $R=\Cent_D(\mathbf{S})$. The elements of $R$ fix $\gamma_0$ and therefore stabilise $\mathbf{P}$, $\mathbf{U}$ and $\mathbf{L}$. Let $M=\operatorname{Int}^{-1}(R)$. By Step~1, the map $n\mapsto\hat{n}$ is an isomorphism from $M$ onto $\mathbf{L}^\Phi$. If $M=G$, then for $h\in\mathbf{S}$ and $d\in D$ the element $h(d)$ centralises $d(G)=G$ and lies in $\Zent(\mathbf{G})$ by Lemma~\ref{lem:lifts-of-automorphisms}(i). This is impossible, because $\Zent(\mathbf{G})$ is finite and $\mathbf{S}$ is connected and nontrivial. So $M\ne G$.

Let $d\in D$. By \eqref{eq:action-on-the-pair}, the automorphisms $d$ and $\operatorname{Int}(g_d)$ agree on $\mathbf{S}$, and $g_d\mathbf{L}$ is the set of all $g\in\mathbf{H}$ such that $d$ and $\operatorname{Int}(g)$ agree on $\mathbf{S}$. This set is $\Phi$-stable, because $\Phi$ commutes with $d$ and stabilises $\mathbf{S}$. Since $\mathbf{L}$ is connected, by the Lang--Steinberg theorem the set contains $\hat{n}$ for some $n\in G$. Then $\operatorname{Int}(n)^{-1}d\in R$. This proves $D=\operatorname{Inn}(G)R$. If $d\in R$, then $g_d\in\mathbf{L}$, and by \eqref{eq:action-on-the-pair} the automorphism $d$ stabilises the $\mathbf{L}$-orbit of $(\hat{\mathbf{T}},\hat{\theta}^\sharp)$.

\proofstep{For the group $R$ of Step~3, let $M=\operatorname{Int}^{-1}(R)$. We verify the hypotheses of Theorem~\ref{thm:multiplicity-and-fields-of-values}(ii) for $\rho$, $D$, $R$ and a character $\alpha\in\Irr(M)$.}
We regard the characters of $M$ also as characters of $\mathbf{L}^\Phi$. The group $G\rtimes R$ acts on $\mathbf{Y}_{\mathbf{U}}$ by $(n,d)\cdot g\mathbf{U}=\hat{n}\,d(g)\mathbf{U}$, since $d$ commutes with $\Phi$ and stabilises $\mathbf{U}$. Let $\Omega'$ be the virtual character of $G\rtimes R$ on the alternating sum of the $\ell$-adic cohomology groups with compact support of $\mathbf{Y}_{\mathbf{U}}$. Its values are integers by \cite[Corollary~8.1.6]{DigneMichel2020}. For $n\in G$ and $m\in M$, the element $j(n,m)=(nm^{-1},\operatorname{Int}(m))$ maps $g\mathbf{U}$ to $\hat{n}g\hat{m}^{-1}\mathbf{U}$, because $\operatorname{Int}(m)$ acts as conjugation by $\hat{m}$. So $\Omega'\circ j$ is the virtual character $\Omega$ of $G\times M$ that defines $R_{\mathbf{L}\subseteq\mathbf{P}}^{\mathbf{H}}$.

Let $\chi\in\Irr(G)$ and $\psi\in\Irr(M)$. By \eqref{eq:conjugation-in-the-semidirect-product}, the multiplicity
\[
 \langle\Omega'\circ j,\chi\times\overline{\psi}\rangle
 =\langle R_{\mathbf{L}\subseteq\mathbf{P}}^{\mathbf{H}}(\psi),\chi\rangle
\]
does not change if an element of $R$ is applied to both characters. The same holds for the elements of $\mathcal{G}$, since $\Omega'$ has integer values.

By Steps~2 and~3 and Lemma~\ref{lem:geometric-lusztig-series}, there is exactly one character $\alpha$ in the geometric Lusztig series of $M$ given by the $\mathbf{L}$-orbit of $(\hat{\mathbf{T}},\hat{\theta}^\sharp)$ for which $\langle R_{\mathbf{L}\subseteq\mathbf{P}}^{\mathbf{H}}(\alpha),\rho\rangle\ne0$. The group $R$ stabilises the $\mathbf{L}$-orbit of $(\hat{\mathbf{T}},\hat{\theta}^\sharp)$ by Step~3. Hence by Lemmas~\ref{lem:deligne-lusztig-characters}(ii) and \ref{lem:characters-of-maximal-tori}(ii) applied to the maximal tori of $\mathbf{L}$, it stabilises this series. As $R$ fixes $\rho$, it fixes $\alpha$ by uniqueness.

By Lemma~\ref{lem:geometric-lusztig-series}, we have $R_{\mathbf{L}\subseteq\mathbf{P}}^{\mathbf{H}}(\alpha)=\pm\rho$. If $\sigma\in\mathcal{G}$ fixes $\alpha$, then $\rho$ and $\rho^\sigma$ have the same multiplicity in this virtual character, and hence $\rho^\sigma=\rho$. Thus $\Q(\rho)\subseteq\Q(\alpha)$. By Step~3, we have $D=\operatorname{Inn}(G)R$ and $M\ne G$. Since $\langle\Omega'\circ j,\rho\times\overline{\alpha}\rangle=\pm1$, the relation $\succeq$ holds for $\rho$ with respect to $D$ by Theorem~\ref{thm:multiplicity-and-fields-of-values}(ii).
\end{proof}

\subsection{The order of the semisimple element}
By Theorem~\ref{thm:automorphisms-of-the-root-datum}, it remains to consider the case where the group $\Gamma$ in this theorem fixes no nonzero vector of $\Q\otimes Y(\mathbf{T}^*)$. In this case, we determine the order of $s$ from the extended Dynkin diagram.

For a base $\Delta$ of an irreducible root system, let $\beta_0$ be the negative of the highest root and let $\tilde{\Delta}=\Delta\cup\{\beta_0\}$ be the set of nodes of the extended Dynkin diagram. The \emph{coefficients} $n_\beta$ of the nodes $\beta\in\tilde{\Delta}$ are the positive integers with $n_{\beta_0}=1$ and $\sum_{\beta\in\tilde{\Delta}}n_\beta\beta=0$.

\begin{lemma}\label{lem:extended-dynkin-diagram}
Let $\mathbf{G}^*$ be a simple algebraic group of adjoint type, let $s$ be an element of a maximal torus $\mathbf{T}^*$ of $\mathbf{G}^*$ and let $\Gamma$ be a group of automorphisms of the root datum of $(\mathbf{G}^*,\mathbf{T}^*)$ that fix $s$. Suppose that $\Gamma$ contains the stabiliser $W(s)$ of $s$ in the Weyl group $W$ of $(\mathbf{G}^*,\mathbf{T}^*)$. Then there exist a base $\Delta$ of the root system of $(\mathbf{G}^*,\mathbf{T}^*)$ and a subgroup $P$ of $\Gamma$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The root system of $\Cent_{\mathbf{G}^*}(s)^\circ$ has a base $I$ contained in the set $\tilde{\Delta}$ of nodes of the extended Dynkin diagram for $\Delta$. Moreover, $P$ stabilises $\tilde{\Delta}$ and $I$, and for the Weyl group $W^\circ(s)$ of $\Cent_{\mathbf{G}^*}(s)^\circ$ we have $\Gamma=W^\circ(s)\rtimes P$.
\item Let $J=\tilde{\Delta}\setminus I$ and let $Y(\mathbf{T}^*)$ be the group of cocharacters of $\mathbf{T}^*$. If $\Gamma$ fixes no nonzero vector of $\Q\otimes Y(\mathbf{T}^*)$, then $P$ is transitive on $J$, the nodes of $J$ have a common coefficient $m_0$, and $s$ has order $m_0|J|$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $Y=Y(\mathbf{T}^*)$ and $V=\Q\otimes Y$. By the fixed isomorphism $\overline{\mathbb{F}}_p^\times\cong(\Q/\Z)_{p'}$, we regard $\mathbf{T}^*\cong Y\otimes\overline{\mathbb{F}}_p^\times$ as the group of elements of $V/Y$ whose order is prime to $p$. For a base $\Delta$ of the root system of $(\mathbf{G}^*,\mathbf{T}^*)$ and $v\in\mathbb{R}\otimes Y$, let $f_\beta(v)=\langle\beta,v\rangle$ if $\beta\in\Delta$, and let $f_{\beta_0}(v)=1+\langle\beta_0,v\rangle$. The \emph{closed fundamental alcove} for $\Delta$ is the set of all $v$ with $f_\beta(v)\ge0$ for all $\beta\in\tilde{\Delta}$ \cite[\S3.B]{Bonnafe2005}. By \cite[Proposition~B.12]{MalleTesterman}, we can map any representative of $s$ in $V$ into this alcove by applying an element $w$ of $W$ and then adding a sum of coroots. We replace $\Delta$ by $w^{-1}(\Delta)$. Then the closed fundamental alcove for $\Delta$ contains a representative $x\in V$ of $s$.

If $s=1$, then we take $x=0$, $I=\Delta$ and $J=\{\beta_0\}$. Let $P$ be the stabiliser of $\Delta$ in $\Gamma$. Since $W^\circ(s)=W$ acts simply transitively on the bases, we have $\Gamma=W\rtimes P$. The group $P$ fixes $\beta_0$, and $n_{\beta_0}=1$, as required.

Suppose that $s\ne1$. The numbers $f_\beta(x)$ with $\beta\in\tilde{\Delta}$ are nonnegative and satisfy $\sum_{\beta\in\tilde{\Delta}}n_\beta f_\beta(x)=1$. If one of them were $1$, then all simple roots would take integral values at $x$. This would give $s=1$, since $\Delta$ is a basis of $X(\mathbf{T}^*)$. Thus $0\le f_\beta(x)<1$. In this interval, $f_\beta(x)$ is determined by $\beta(s)$, since $\beta(s)$ corresponds to the class of $f_\beta(x)$ modulo $\Z$.

By \cite[Theorem~14.2]{MalleTesterman}, the roots of $\Cent_{\mathbf{G}^*}(s)^\circ$ are the roots $\alpha$ with $\alpha(s)=1$, or equivalently $\langle\alpha,x\rangle\in\Z$. Hence $I=\{\beta\in\tilde{\Delta}:f_\beta(x)=0\}$ is a base of this root system by \cite[Proposition~3.14(a)]{Bonnafe2005}. Let $J=\tilde{\Delta}\setminus I$ and let $P$ be the stabiliser of $\tilde{\Delta}$ in $\Gamma$. Since each $u\in P$ fixes $s$, we have $f_{u(\beta)}(x)=f_\beta(x)$ for every $\beta\in\tilde{\Delta}$. Thus $P$ stabilises $I$. The relation $\sum_{\beta\in\tilde{\Delta}}n_\beta\beta=0$ is unique up to a factor, and $u$ permutes the nodes. Hence we also have $n_{u(\beta)}=n_\beta$.

We can write any $u\in\Gamma$ as $u=\delta w$ with $w\in W$ and $\delta$ stabilising $\Delta$, because $W$ acts transitively on the bases. Since $\delta$ fixes the highest root, it maps the alcove onto itself. Thus $x$ and $\delta^{-1}x$ lie in the alcove, and $\delta^{-1}x-wx=\delta^{-1}(x-ux)\in Y$ because $u$ fixes $s$. By \cite[Proposition~3.12]{Bonnafe2005}, we have $w=zv$ with $z\in W$ stabilising $\tilde{\Delta}$ and $v\in W^\circ(s)$. Since $W^\circ(s)\le W(s)\le\Gamma$, we have $\delta z=uv^{-1}\in P$. The group $\Gamma$ normalises $W^\circ(s)$ because it permutes the roots trivial on $s$. Only the identity in $W^\circ(s)$ stabilises the base $I$. Thus $\Gamma=W^\circ(s)\rtimes P$, which proves (i).

Since $\Delta$ is a base, the pairings $b_\beta=\langle\beta,y\rangle$ for $\beta\in\tilde{\Delta}$ determine $y\in V$ and satisfy just one relation $\sum_{\beta\in\tilde{\Delta}}n_\beta b_\beta=0$. The reflections in the roots of $I$ generate $W^\circ(s)$. So by (i), the fixed vectors of $\Gamma$ correspond to the tuples that satisfy this relation, vanish on $I$ and are constant on each orbit of $P$ on $J$. Since $J$ is nonempty and the coefficients are positive, the dimension of the fixed space is the number of these orbits minus $1$.

Under the hypothesis of (ii), the group $P$ is therefore transitive on $J$. The coefficients on $J$ have a common value $m_0$, and the values $f_\beta(x)$ on $J$ are all $1/(m_0|J|)$ since $\sum_{\beta\in\tilde{\Delta}}n_\beta f_\beta(x)=1$. Thus $\beta(s)$ has order $m_0|J|$ for $\beta\in J$. This is the order of $s$, since $\beta(s)=1$ for $\beta\in I$ and $\tilde{\Delta}$ generates $X(\mathbf{T}^*)$.
\end{proof}

\begin{theorem}\label{thm:order-of-the-semisimple-element}
Let $\mathbf{G}$ be a simple simply connected algebraic group over $\overline{\mathbb{F}}_p$ with a Steinberg endomorphism $F$ such that $G=\mathbf{G}^F$ is quasisimple, let $(\mathbf{G}^*,F^*)$ be dual to $(\mathbf{G},F)$, let $s\in\mathbf{G}^{*F^*}$ be semisimple, let $\rho$ belong to the rational Lusztig series $\mathcal{E}(G,s)$ and let $\operatorname{Inn}(G)\le D\le\Aut(G)_\rho$. Then the relation $\succeq$ of Definition~\ref{def:relation-between-character-triples} holds for $\rho$ with respect to $D$, or $s$ satisfies the condition in the row of Table~\ref{tab:conditions-on-the-semisimple-element} that contains the type of $\mathbf{G}$.
\end{theorem}

\begin{table}[ht]
\caption{Conditions on $s$ in Theorem~\ref{thm:order-of-the-semisimple-element}, where $o(s)$ is the order of $s$, $\Cent(s)$ is the centraliser of $s$ in $\mathbf{G}^*$ and $A(s)=\Cent(s)/\Cent(s)^\circ$. The group $\Delta_D$ is defined in Theorem~\ref{thm:automorphisms-of-the-root-datum}, and the set $\tilde{\Delta}$ and the coefficients $n_\beta$ are defined before Lemma~\ref{lem:extended-dynkin-diagram}.}\label{tab:conditions-on-the-semisimple-element}

\begin{center}
\begin{tabular}{lp{0.6\linewidth}}
\toprule
Type of $\mathbf{G}$ & Condition on $s$\\
\midrule
$\mathsf{A}_n$ ($n\ge1$) & $o(s)$ divides $2|A(s)|$\\
$\mathsf{B}_n$ and $\mathsf{C}_n$ ($n\ge2$), $\mathsf{D}_n$ ($n\ge4$) & $o(s)$ divides $4$, or $\mathbf{G}$ has type $\mathsf{D}_4$, $o(s)=3$, $\Cent(s)$ is connected of type $\mathsf{A}_2$, and $3$ divides $|\Delta_D|$\\
$\mathsf{E}_6$, $\mathsf{E}_7$ & $o(s)$ divides $12$\\
$\mathsf{G}_2$, $\mathsf{F}_4$, $\mathsf{E}_8$ & $\Cent(s)$ is connected, and for a maximal torus $\mathbf{T}^*$ of $\mathbf{G}^*$ that contains $s$ and a suitable base $\Delta$ of the root system of $(\mathbf{G}^*,\mathbf{T}^*)$, there is a root $\beta\in\tilde{\Delta}$ with $n_\beta=o(s)$ such that $\tilde{\Delta}\setminus\{\beta\}$ is a base of the root system of $\Cent(s)$\\
\bottomrule
\end{tabular}
\end{center}

\end{table}

\begin{proof}
Suppose that the relation $\succeq$ does not hold for $\rho$ with respect to $D$. Let $\mathbf{T}^*$ be a maximal torus of $\mathbf{G}^*$ that contains $s$, and let $\Gamma$ be the group in Theorem~\ref{thm:automorphisms-of-the-root-datum}. By this theorem, $\Gamma$ fixes no nonzero vector of $\Q\otimes Y(\mathbf{T}^*)$. Since $\mathbf{G}^*$ is adjoint and $\Gamma$ contains $W(s)$ by definition, we can apply Lemma~\ref{lem:extended-dynkin-diagram}, and we use its notation. By part (ii), the set $J$ is an orbit of $P$, its nodes have coefficient $m_0$, and $o(s)=m_0|J|$. The extended Dynkin diagrams and their coefficients are given in \cite[Table~1]{Bonnafe2005}.

The homomorphism $\Gamma\to\Delta_D$ given by the action on the Dynkin diagram has kernel $W(s)$, because the roots span $\Q\otimes X(\mathbf{T}^*)$. Since $\Gamma=W^\circ(s)\rtimes P$, the kernel on $P$ is
\[
 P\cap W(s)\cong W(s)/W^\circ(s)\cong A(s),
\]
where the last isomorphism follows from \cite[Proposition~1.3(c),(d)]{Bonnafe2005}. In type $\mathsf{A}_n$, all coefficients are $1$, and $|\Delta_D|\le2$. So $o(s)=|J|$ divides $|P|$, which divides $2|A(s)|$.

In types $\mathsf{B}_n$, $\mathsf{C}_n$ and $\mathsf{D}_n$, the nodes of coefficient $2$ form a path. Hence each orbit of $P$ on these nodes has length at most $2$. The other nodes have coefficient $1$, and there are two of them in types $\mathsf{B}_n$ and $\mathsf{C}_n$ and four in type $\mathsf{D}_n$. Thus $o(s)$ divides $4$ unless $J$ consists of three of the four end nodes in type $\mathsf{D}_n$.

Suppose that $J$ consists of three of the four end nodes in type $\mathsf{D}_n$. Then $P$ fixes the fourth end node. By \cite[Table~1]{Bonnafe2005}, the stabiliser of $\tilde{\Delta}$ in $W$ has order~$4$. Any element of this stabiliser that fixes $\beta_0$ stabilises the base $\Delta$ and is therefore the identity. Thus the orbit of $\beta_0$ consists of all four end nodes, and each has trivial stabiliser in this group. Hence $P\cap W(s)=1$, and $\Cent(s)$ is connected. As $P$ embeds in $\Delta_D$, the number $3=|J|$ divides $|\Delta_D|$. Hence $\mathbf{G}$ has type $\mathsf{D}_4$. Since $I$ consists of two adjacent nodes, $\Cent(s)$ has type $\mathsf{A}_2$.

In types $\mathsf{E}_6$ and $\mathsf{E}_7$, all coefficients are at most $4$. Each of the coefficients $1$ and $2$ occurs at most three times, the coefficient $3$ at most twice and the coefficient $4$ at most once. Thus $m_0|J|$ is $1$, $2$, $3$, $4$ or $6$.

In types $\mathsf{G}_2$, $\mathsf{F}_4$ and $\mathsf{E}_8$, the extended Dynkin diagram has no nontrivial symmetry. Since $\tilde{\Delta}$ spans $\Q\otimes X(\mathbf{T}^*)$, it follows that $P=1$. Hence $A(s)=1$ and $J=\{\beta\}$ with $n_\beta=o(s)$. By Lemma~\ref{lem:extended-dynkin-diagram}(i), the set $\tilde{\Delta}\setminus\{\beta\}$ is a base of the root system of $\Cent(s)$.
\end{proof}

\section{Special linear and unitary groups}\label{sec:special-linear-and-unitary-groups}

In this section, we verify Condition~\ref{cond:quasisimple-groups} for the quasisimple groups $\mathrm{SL}_n(q)$ and $\mathrm{SU}_n(q)$. Let $q=p^f$ be a power of a prime $p$, let $n\ge2$ and let $\varepsilon\in\{1,-1\}$. If $n=2$, then we take $\varepsilon=1$. This is no restriction, because $\mathrm{SU}_2(q)\cong\mathrm{SL}_2(q)$. Let $\mathrm{GL}_n^\varepsilon(q)$ be $\mathrm{GL}_n(q)$ if $\varepsilon=1$ and $\mathrm{GU}_n(q)$ if $\varepsilon=-1$. Let $\mathrm{SL}_n^\varepsilon(q)$ be $\mathrm{SL}_n(q)$ if $\varepsilon=1$ and $\mathrm{SU}_n(q)$ if $\varepsilon=-1$. We suppose that $G=\mathrm{SL}_n^\varepsilon(q)$ is quasisimple.

\begin{theorem}\label{thm:special-linear-and-unitary-groups}
Let $q$ be a prime power, let $n\ge2$ and let $G$ be $\mathrm{SL}_n(q)$ or $\mathrm{SU}_n(q)$. Suppose that $G$ is quasisimple, and let $\rho\in\Irr(G)$. Then the relation $\succeq$ of Definition~\ref{def:relation-between-character-triples} holds for $\rho$ with respect to $\Aut(G)_\rho$.
\end{theorem}

By Theorem~\ref{thm:special-linear-and-unitary-groups} and Lemma~\ref{lem:surjective-homomorphism}, the group $G$ satisfies Condition~\ref{cond:quasisimple-groups}. For the proof of the theorem, we choose an irreducible character $\widetilde{\rho}$ of $\mathrm{GL}_n^\varepsilon(q)$ over $\rho$ and describe it by a map $\lambda$ from $\overline{\mathbb{F}}_p^\times$ to the set of partitions. We then look for a subgroup $Y$ of $\mathrm{GL}_n^\varepsilon(q)$ and a character $\psi\in\Irr(Y)$ that has multiplicity $1$ in the restriction of $\widetilde{\rho}$ to $Y$ and satisfies the conditions of Proposition~\ref{prop:multiplicity-criterion}. If some nonempty value of $\lambda$ is not of the form $(a,a-1,\dots,1)$, then $Y$ is a parabolic subgroup, and we obtain $\psi$ by pairing rows or columns of equal length in the diagrams of the partitions. Otherwise, we apply Theorem~\ref{thm:order-of-the-semisimple-element} to a semisimple element $s_1$ such that $\rho\in\mathcal{E}(G,s_1)$. Then the relation holds, or the order of $s_1$ divides $2|A(s_1)|$ with $A(s_1)$ as in Table~\ref{tab:conditions-on-the-semisimple-element}. In the second case, we construct $\psi$ from one of the generalised Gelfand--Graev characters introduced by Kawanaka in \cite[\S1.3]{Kawanaka1985}.

\subsection{Automorphisms and irreducible characters}\label{sec:automorphisms-irreducible-characters}
Let $\widetilde{\mathbf{G}}=\mathrm{GL}_n(\overline{\mathbb{F}}_p)$ and $\mathbf{G}=\mathrm{SL}_n(\overline{\mathbb{F}}_p)$. Let $F_p$ be the endomorphism of $\widetilde{\mathbf{G}}$ that raises every entry of a matrix to its $p$th power, and let $w_0$ be the permutation matrix that reverses the order of the standard basis vectors. For $n\ge3$, let $\gamma$ be the automorphism $y\mapsto w_0(y^{\top})^{-1}w_0$ of $\widetilde{\mathbf{G}}$, where $y^{\top}$ is the transpose of $y$. The automorphism $\gamma$ has order $2$, commutes with $F_p$ and induces the nontrivial symmetry of the Dynkin diagram. Let $\Xi=\langle F_p,\gamma\rangle$ if $n\ge3$ and $\Xi=\langle F_p\rangle$ if $n=2$. We write the elements of this abelian group in the form $\tau=\gamma^jF_p^m$ with $j\in\{0,1\}$ and $m\in\Z$, where $j=0$ if $n=2$. Let
\[
 F=F_p^f\ \text{ if }\varepsilon=1\qquad\text{and}\qquad F=\gamma F_p^f\ \text{ if }\varepsilon=-1 .
\]
Then $\widetilde{G}=\widetilde{\mathbf{G}}^F$ is isomorphic to $\mathrm{GL}_n^\varepsilon(q)$, and we take $G=\mathbf{G}^F$. Let $E=\Xi/\langle F\rangle$. This group is finite because $F^2=F_p^{2f}$. Since $\Xi$ is abelian, $E$ acts on $\widetilde{G}$ and on $G$. The group $\widetilde{G}\rtimes E$ acts on $G$, where $\widetilde{G}$ acts by conjugation.

\begin{lemma}\label{lem:automorphisms-of-linear-and-unitary-groups}
Let $\widetilde{G}=\widetilde{\mathbf{G}}^F$, $G=\mathbf{G}^F$ and $E=\Xi/\langle F\rangle$ be the groups at the beginning of this subsection, and suppose that $G$ is quasisimple. Then the action of $\widetilde{G}\rtimes E$ on $G$ defined there induces the whole group $\Aut(G)$. Moreover, its kernel is the group of all scalar matrices in $\widetilde{G}$.
\end{lemma}

\begin{proof}
In type $\mathsf{A}_{n-1}$, the endomorphism $F_0$ of Section~\ref{sec:lusztig-induction-and-the-semisimple-element} is $F_p$. The Dynkin diagram has no nontrivial symmetry if $n=2$, and $\gamma$ induces its only nontrivial symmetry if $n\ge3$. By \cite[Theorems~1.15.2(b) and~1.15.7(a)]{GorensteinLyonsSolomon1998}, we therefore have $\Aut_1(\mathbf{G})=\operatorname{Inn}(\mathbf{G})\rtimes\Xi$. Every element of $\widetilde{\mathbf{G}}$ is a scalar multiple of an element of $\mathbf{G}$, and only scalar matrices centralise $\mathbf{G}$. So $\operatorname{Inn}(\mathbf{G})$ is the group of all $\operatorname{Int}(y)$ with $y\in\widetilde{\mathbf{G}}$, and $\operatorname{Int}(y)$ determines $y$ up to a scalar factor.

Let $\mathbf{I}=\Cent_{\operatorname{Inn}(\mathbf{G})}(F)$. Since $F$ belongs to the abelian group $\Xi$, its centraliser in $\Aut_1(\mathbf{G})$ is $\mathbf{I}\rtimes\Xi$. As $E=\Xi/\langle F\rangle$, by Lemma~\ref{lem:lifts-of-automorphisms}(ii) restriction to $G$ induces an isomorphism $\mathbf{I}\rtimes E\cong\Aut(G)$. If $\operatorname{Int}(y)$ lies in $\mathbf{I}$, then the coset of $y$ modulo the group of scalar matrices is $F$-stable. This group is connected. So by the Lang--Steinberg theorem \cite[Example~1.4.11(b)]{GeckMalle}, the coset contains an element of $\widetilde{G}$. Hence $y\mapsto\operatorname{Int}(y)$ maps $\widetilde{G}$ onto $\mathbf{I}$, and the kernel is the group of all scalar matrices in $\widetilde{G}$.
\end{proof}

Let $C$ be the group of all $z\in\overline{\mathbb{F}}_p^\times$ with $z^{\varepsilon q}=z$. It is cyclic of order $q-\varepsilon$. We also write $z$ for the scalar matrix $zI$. In this notation, $C$ is the group of scalar matrices in $\widetilde{G}$.

In Proposition~\ref{prop:labels-of-irreducible-characters}, we describe the irreducible characters of $\widetilde{G}$ and of the groups of block diagonal matrices used in Case~1 of the proof of Theorem~\ref{thm:special-linear-and-unitary-groups}. Let $\widetilde{\mathbf{L}}$ be the group of all block diagonal matrices in $\widetilde{\mathbf{G}}$ with consecutive blocks of sizes $n_1,\dots,n_k$, where $n_i=n_{k+1-i}$ for all $i$. The case $k=1$ is allowed. The permutation $w_0$ maps the $i$th block to the $(k+1-i)$th block, and we write $w_0i=k+1-i$. Let $b=1$ if $\varepsilon=1$ and $b=w_0$ if $\varepsilon=-1$. Then $\Xi$ stabilises $\widetilde{\mathbf{L}}$, and $F$ maps the $i$th block to the block with number $bi$.

We consider the pairs $(x,i)$ with $x\in\overline{\mathbb{F}}_p^\times$ and $1\le i\le k$. For $\tau=\gamma^jF_p^m\in\Xi$, $z\in C$ and $\sigma\in\mathcal{G}=\Gal(\Qab/\Q)$, let
\[
 \tau.(x,i)=\bigl(x^{(-1)^j/p^m},\,w_0^{\,j}i\bigr),\qquad z.(x,i)=(zx,i),\qquad (x,i)^\sigma=(x^\sigma,i),
\]
where $x^\sigma$ is the element with $\iota_p(x^\sigma)=\sigma(\iota_p(x))$ for the isomorphism $\iota_p$ of Section~\ref{sec:lusztig-induction-and-the-semisimple-element}. We also write $\tau.x=x^{(-1)^j/p^m}$. We use Macdonald's terminology \cite[Chapter~I, \S1]{MacdonaldSymmetric} for partitions. A \emph{label} of $\widetilde{\mathbf{L}}$ is a map $\lambda_{\mathbf{L}}$ from the set of these pairs to the set of partitions such that $\sum_x|\lambda_{\mathbf{L}}(x,i)|=n_i$ for all $i$ and $\lambda_{\mathbf{L}}$ is constant on the orbits of $F$. The empty partition is allowed as a value. The action of $F$ on the pairs commutes with the other actions. So we obtain labels $\tau.\lambda_{\mathbf{L}}$, $z\lambda_{\mathbf{L}}$ and $\lambda_{\mathbf{L}}^\sigma$ by
\[
 (\tau.\lambda_{\mathbf{L}})(\tau.(x,i))=\lambda_{\mathbf{L}}(x,i),\qquad(z\lambda_{\mathbf{L}})(zx,i)=\lambda_{\mathbf{L}}(x,i),\qquad\lambda_{\mathbf{L}}^\sigma(x^\sigma,i)=\lambda_{\mathbf{L}}(x,i).
\]
If $k=1$, then we omit $i$. A label of $\widetilde{\mathbf{G}}$ is therefore a map $\lambda$ from $\overline{\mathbb{F}}_p^\times$ to the set of partitions with $\sum_x|\lambda(x)|=n$ and $\lambda(x^{\varepsilon q})=\lambda(x)$ for all $x$.

We follow Digne and Michel \cite[\S\S7--9]{DigneMichel1987} in describing the irreducible characters by symmetric functions. For each $F$-orbit $D$ on the pairs $(x,i)$, let $V_D$ be a separate countably infinite set of variables. We write $\lambda_{\mathbf{L}}(D)$ for the common value of the label on $D$. We use the \emph{power sums} $p_\mu$ and the \emph{Schur functions} $s_\mu$ of \cite[Chapter~I, \S\S2--3]{MacdonaldSymmetric}, with $p_\varnothing=s_\varnothing=1$. Only finitely many pairs $(x,i)$ have $\lambda_{\mathbf{L}}(x,i)\ne\varnothing$.

Let $\mathbf{T}$ be an $F$-stable maximal torus of $\widetilde{\mathbf{L}}$ and let $\theta\in\Irr(\mathbf{T}^F)$. In a basis of eigenvectors in each block, $F$ acts on $\mathbf{T}$ by $u\mapsto v(u^{\varepsilon q})$ for a permutation $v$ of the positions that sends block $i$ to block $bi$. We let permutations act on diagonal matrices by conjugation. Let $\mathbf{T}_0$ be the group of diagonal matrices in $\widetilde{\mathbf{L}}$ and let $g\in\widetilde{\mathbf{L}}$ be the matrix of the change of basis. Then $\mathbf{T}=g\mathbf{T}_0g^{-1}$, and $g^{-1}F(g)$ normalises $\mathbf{T}_0$. If $w$ is the permutation of this matrix, then $v=wb$. We take $\widetilde{\mathbf{L}}$ as its own dual group. By the isomorphism $(\Q/\Z)_{p'}\cong\overline{\mathbb{F}}_p^\times$ of Section~\ref{sec:lusztig-induction-and-the-semisimple-element}, we regard $\theta^\sharp$ in \eqref{eq:element-corresponding-to-a-character} as a diagonal matrix $s$ in these coordinates. We say that $s$ \emph{belongs to} a label $\lambda_{\mathbf{L}}$ if it has $|\lambda_{\mathbf{L}}(x,i)|$ entries $x$ in block $i$ for every pair $(x,i)$. We assign to each position in block $i$ the pair $(x,i)$, where $x$ is the entry of $s$ at this position. The endomorphism $\varphi$ of $X(\mathbf{T})$ induced by $F$ is $\varepsilon qv^{-1}$. Hence $v(s)=s^{\varepsilon q}$ by \eqref{eq:element-corresponding-to-a-character}. Thus $v$ maps every position with pair $(x,i)$ to a position with pair $F.(x,i)$. For each orbit $D$, let $\mu(D)$ be the partition with one part $j$ for each cycle of $v$ of length $j|D|$ on the positions with pairs in $D$. Then $s$ belongs to the label $\mu$.

The \emph{characteristic map} is the linear map $\operatorname{ch}$ on the class functions of $\widetilde{\mathbf{L}}^F$ with
\begin{equation}\label{eq:power-sums-on-torus-characters}
 \operatorname{ch}(R_{\mathbf{T}}^{\widetilde{\mathbf{L}}}(\theta))=\prod_D p_{\mu(D)}(V_D).
\end{equation}
For one block, this map is an isomorphism over the complex numbers onto the span of these products for all labels $\mu$ by \cite[Propositions~7.8 and~7.9 and Theorem~8.5]{DigneMichel1987}. There the orbits are those of the map $x\mapsto x^{\varepsilon q}$, which is the inverse of the action of $F$. By the Lang--Steinberg theorem, there is an element $h\in\widetilde{\mathbf{L}}$ with $h^{-1}F(h)=b$. Then $F$ raises every element of $h\mathbf{T}_0h^{-1}$ to the power $\varepsilon q$, and this is the torus in \cite[Notation~7.4]{DigneMichel1987}. The type of $\mathbf{T}$ with respect to this torus is given by $v$, since for $a=gh^{-1}$ we have $h^{-1}a^{-1}F(a)h=g^{-1}F(g)b$. For an eigenvalue $x$ in the orbit $D$, the parts of $\mu(D)$ are the lengths of the cycles of $v^{|D|}$ on the positions where $s$ has entry $x$. Using $v^{-1}$ on the dual torus gives the same lengths. The isomorphism for characters of tori in \cite[p.~235]{DigneMichel1987} agrees with \eqref{eq:element-corresponding-to-a-character}, since for a positive even multiple $r$ of the order of $v$ we have $\varphi^r=q^r$ and the norm on the dual torus gives $(1+\varphi+\cdots+\varphi^{r-1})/(q^r-1)=(\varphi-1)^{-1}$ on $X(\mathbf{T})\otimes\Q$.

For several blocks, the varieties in Section~\ref{sec:lusztig-induction-and-the-semisimple-element} are products over the orbits of $F$ on the set of blocks. By \cite[Proposition~8.1.9]{DigneMichel2020}, the Deligne--Lusztig characters are products as well. Suppose that $F$ interchanges two blocks. We restrict $\mathbf{T}$, $\theta$ and $v$ to these blocks. Projection onto the first block maps the group of fixed points of $F$ on the two blocks isomorphically onto the group of fixed points of $F^2$ on the first block, a general linear group over $\mathbb{F}_{q^2}$. Let $\theta_0$ correspond to $\theta$ under the restriction of this projection to $\mathbf{T}^F$. By \cite[Proposition~8.3]{Taylor2019}, the Deligne--Lusztig character for $\theta$ corresponds to that for $\theta_0$.

The first component of $\theta^\sharp$ is $\theta_0^\sharp$ for $F^2$ by Lemma~\ref{lem:characters-of-maximal-tori}(i). The cycles of $v^2$ on the positions in the first block have half the lengths of the cycles of $v$, and the orbits of $F^2$ on the pairs in this block have half the lengths of the orbits of $F$. Hence the partitions in \eqref{eq:power-sums-on-torus-characters} are the same as for this general linear group.

For $z\in C$, let $\theta_z$ be the linear character of $C$ with $\theta_z^\sharp=z$ for the endomorphism $x\mapsto x^{\varepsilon q}$ of the multiplicative group. By \eqref{eq:element-corresponding-to-a-character}, the map $z\mapsto\theta_z$ is an isomorphism from $C$ onto $\Irr(C)$, and $\theta_z^\sigma=\theta_{z^\sigma}$ for $\sigma\in\mathcal{G}$. By the Lang--Steinberg theorem, $\det$ maps $\widetilde{G}$ onto $C$. So the characters $\widehat{z}=\theta_z\circ\det$ with $z\in C$ are the distinct linear characters of $\widetilde{G}$ that are trivial on $G$. We also write $\widehat{z}$ for the restriction of this character to a subgroup of $\widetilde{G}$.

Let $s$ be a diagonal matrix whose class in $\widetilde{\mathbf{L}}$ is $F$-stable. As in Section~\ref{sec:lusztig-induction-and-the-semisimple-element}, the $\widetilde{\mathbf{L}}$-orbit of $(\mathbf{T}_0,s)$ gives the geometric Lusztig series of $s$.

\begin{proposition}\label{prop:labels-of-irreducible-characters}
Let $\lambda_{\mathbf{L}}$ be a label of the group $\widetilde{\mathbf{L}}$ of block diagonal matrices as defined after Lemma~\ref{lem:automorphisms-of-linear-and-unitary-groups} and let $s$ be a diagonal matrix that belongs to $\lambda_{\mathbf{L}}$ in the sense defined before \eqref{eq:power-sums-on-torus-characters}. For each $F$-orbit $D$ on the pairs $(x,i)$ in the domain of $\lambda_{\mathbf{L}}$, let $\lambda_{\mathbf{L}}(D)$ be the common value of $\lambda_{\mathbf{L}}$ on $D$ and let $V_D$ be a separate countably infinite set of variables. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For the characteristic map $\operatorname{ch}$ of \eqref{eq:power-sums-on-torus-characters} and the Schur functions in the variables $V_D$, there is exactly one character $\widetilde{\rho}_{\lambda_{\mathbf{L}}}\in\Irr(\widetilde{\mathbf{L}}^F)$ with
\begin{equation}\label{eq:character-with-a-given-label}
 \operatorname{ch}(\widetilde{\rho}_{\lambda_{\mathbf{L}}})=\pm\prod_D s_{\lambda_{\mathbf{L}}(D)}(V_D).
\end{equation}
Moreover, the character $\widetilde{\rho}_{\lambda_{\mathbf{L}}}$ belongs to the geometric Lusztig series of $s$, and the map $\lambda_{\mathbf{L}}\mapsto\widetilde{\rho}_{\lambda_{\mathbf{L}}}$ is a bijection from the set of labels of $\widetilde{\mathbf{L}}$ onto $\Irr(\widetilde{\mathbf{L}}^F)$.
\item Let $\tau$ be an element of the group $\Xi$ defined at the beginning of this subsection, let $\sigma\in\mathcal{G}=\Gal(\Qab/\Q)$ and let $z\in C$, where $C$ is the group of scalar matrices in $\widetilde{G}$. With the actions on labels defined after Lemma~\ref{lem:automorphisms-of-linear-and-unitary-groups}, we have
\[
 \widetilde{\rho}_{\tau.\lambda_{\mathbf{L}}}=\widetilde{\rho}_{\lambda_{\mathbf{L}}}\circ\tau^{-1},\qquad\widetilde{\rho}_{\lambda_{\mathbf{L}}^\sigma}=(\widetilde{\rho}_{\lambda_{\mathbf{L}}})^\sigma,\qquad\widetilde{\rho}_{z\lambda_{\mathbf{L}}}=\widehat{z}\,\widetilde{\rho}_{\lambda_{\mathbf{L}}},
\]
where $\widehat{z}$ is the restriction of the linear character $\theta_z\circ\det$ defined before this proposition.
\item We have $\det s\in C$ and $\widetilde{\rho}_{\lambda_{\mathbf{L}}}(zy)=\theta_{\det s}(z)\,\widetilde{\rho}_{\lambda_{\mathbf{L}}}(y)$ for all $z\in C$ and $y\in\widetilde{\mathbf{L}}^F$.
\end{enumerate}
\end{proposition}

\begin{proof}
The group $\widetilde{\mathbf{L}}^F$ is a direct product of general linear and unitary groups, and $\operatorname{ch}$ is the product of the characteristic maps of the factors. So by \cite[Proposition~9.2(ii) and the paragraph after Corollary~9.9]{DigneMichel1987} and \cite[Chapter~I, (7.5)--(7.8)]{MacdonaldSymmetric}, the products in \eqref{eq:character-with-a-given-label} are up to signs the images of all the irreducible characters without repetition. We use the convention that the partitions with one row correspond to the trivial characters of the symmetric groups. In the expansion of each Schur function in power sums, only partitions of the same size occur. Hence all the corresponding pairs $(\mathbf{T},\theta^\sharp)$ give the same eigenvalues in each block and are conjugate under $\widetilde{\mathbf{L}}$. The character therefore belongs to the geometric Lusztig series of $s$, which proves (i).

For (ii), it suffices to determine how the three operations permute the sets of variables $V_D$ in \eqref{eq:power-sums-on-torus-characters}, because the coefficients of the Schur functions in power sums are rational and the character degrees determine the signs. Let $\tau=\gamma^jF_p^m\in\Xi$. Since $F$ fixes the labels and $\widetilde{\mathbf{L}}^F$ pointwise, we can take $m\ge0$. By Lemma~\ref{lem:deligne-lusztig-characters}(ii), composition with $\tau^{-1}$ replaces $(\mathbf{T},\theta)$ by $(\tau(\mathbf{T}),\theta\circ\tau^{-1})$. Using $\tau(g)$ in place of $g$ conjugates $v$ by $w_0^j$ and takes $s$ to $w_0^js^{(-1)^j/p^m}w_0^{-j}$ by Lemma~\ref{lem:characters-of-maximal-tori}(ii). Thus $D$ is replaced by $\tau.D$, and the lengths of the cycles do not change. By Lemma~\ref{lem:deligne-lusztig-characters}(i), the action of $\sigma\in\mathcal{G}$ replaces $\theta$ by $\theta^\sigma$. As $\sigma$ acts by a power map on the roots of unity of a given order, this replaces each $x$ by $x^\sigma$.

Let $z\in C$. Since $\widehat{z}$ is trivial on unipotent elements, by \cite[Lemma~2.3.13]{GeckMalle} multiplication by $\widehat{z}$ replaces $\theta$ by $\widehat{z}\,\theta$. The determinant on the torus is dual to the inclusion of the scalar matrices. Thus $s$ is replaced by $zs$. The last two operations leave $v$ unchanged. This proves (ii).

For every term in the expansion of \eqref{eq:character-with-a-given-label} in power sums, we have $\det s\in C$ since $v(s)=s^{\varepsilon q}$. By the duality between the inclusion of the scalar matrices and the determinant, the restriction of $\theta$ to these matrices is $\theta_{\det s}$. By \cite[Proposition~2.2.20]{GeckMalle}, every constituent of $R_{\mathbf{T}}^{\widetilde{\mathbf{L}}}(\theta)$ lies over this restriction. This proves (iii) by (i).
\end{proof}

\subsection{A multiplicity criterion}
In Proposition~\ref{prop:multiplicity-criterion}, we give a criterion for the relation $\succeq$ in terms of multiplicities. We first prove two lemmas on Schur functions that we use to verify part~(a) of this criterion. We write $\nu'$ for the conjugate of a partition $\nu$ and $\nu'_i$ for its $i$th part. Let $\trianglelefteq$ be the \emph{dominance order} \cite[Chapter~I, \S1, p.~7]{MacdonaldSymmetric}. For a countably infinite set of variables $V$, let $V^d$ denote the set of their $d$th powers.

We use the expansion of \eqref{eq:character-with-a-given-label} in power sums twice. In the proof of Proposition~\ref{prop:multiplicity-one}, we take $\widetilde{\mathbf{L}}=\widetilde{\mathbf{G}}$ and replace every torus character by $1$. For Theorem~\ref{thm:special-linear-and-unitary-groups}, we use Lusztig induction from $\widetilde{\mathbf{L}}$ to $\widetilde{\mathbf{G}}$.

\begin{lemma}\label{lem:coefficients-after-changing-torus-characters}
Let $\lambda_{\mathbf{L}}$ and $\xi$ be labels of $\widetilde{\mathbf{L}}$ and $\widetilde{\mathbf{G}}$, respectively, as in Section~\ref{sec:automorphisms-irreducible-characters}. Let $\chi$ be the class function on $\widetilde{G}$ obtained from the expansion of \eqref{eq:character-with-a-given-label} in power sums by one of the following substitutions in the Deligne--Lusztig characters of \eqref{eq:power-sums-on-torus-characters}. In the first case, $\widetilde{\mathbf{L}}=\widetilde{\mathbf{G}}$, and we replace every torus character $\theta$ by $1$. In the second case, $\widetilde{\mathbf{L}}$ is arbitrary, and we replace each $R_{\mathbf{T}}^{\widetilde{\mathbf{L}}}(\theta)$ by $R_{\mathbf{T}}^{\widetilde{\mathbf{G}}}(\theta)$. For $F$-orbits $D$ of pairs $(x,i)$ and $Q$ in $\overline{\mathbb{F}}_p^\times$, let $D\to Q$ mean that $D$ maps onto $Q$ under $(x,i)\mapsto1$ in the first case and $(x,i)\mapsto x$ in the second. For $D\to Q$, set $d_D=|D|/|Q|$. Then the coefficient of $\widetilde{\rho}_\xi$ in $\chi$ is up to a sign the product over $Q$ of the coefficients of $s_{\xi(Q)}(V_Q)$ in
\begin{equation}\label{eq:product-of-schur-functions}
 \prod_{D\to Q}s_{\lambda_{\mathbf{L}}(D)}(V_Q^{d_D}).
\end{equation}
\end{lemma}

\begin{proof}
In the same basis of eigenvectors, the permutation $v$ of each torus is unchanged. In the first case, all eigenvalues become $1$, and in the second we omit the block index. Since both maps commute with $F$, the new diagonal matrix still satisfies $v(s)=s^{\varepsilon q}$. For $D\to Q$, exactly $d_D$ pairs in $D$ map to each $x\in Q$. By \eqref{eq:power-sums-on-torus-characters}, a cycle of length $j|D|$ now gives $p_{jd_D}(V_Q)=p_j(V_Q^{d_D})$ in place of $p_j(V_D)$. Thus $s_{\lambda_{\mathbf{L}}(D)}(V_D)$ becomes $s_{\lambda_{\mathbf{L}}(D)}(V_Q^{d_D})$. Distinct orbits have separate sets of variables, and the signs in \eqref{eq:character-with-a-given-label} depend on the labels alone. Empty partitions contribute the factor $1$.
\end{proof}

\begin{lemma}\label{lem:coefficients-of-schur-functions}
Let $V$ be a countably infinite set of variables, let $\mu_1,\dots,\mu_r$ be partitions and let $d_1,\dots,d_r$ be positive integers. For each $i$, let $V^{d_i}$ be the set of the $d_i$th powers of the variables and let $(\mu_i)'$ be the conjugate of $\mu_i$. With $\nu$ ranging over the partitions of $\sum_i d_i|\mu_i|$, let $c_\nu$ be the coefficients in the expansion in Schur functions
\[
 \prod_i s_{\mu_i}(V^{d_i})=\sum_\nu c_\nu s_\nu(V).
\]
Set $\alpha=\sum_i d_i\mu_i$ and $\beta=\sum_i d_i(\mu_i)'$ with addition of corresponding parts. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item We have $c_\nu=0$ unless $\nu\trianglelefteq\alpha$ and $\nu'\trianglelefteq\beta$ in the dominance order.
\item We have $c_\alpha=1$ and $c_{\beta'}=\pm1$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \cite[Chapter~I, (6.5)]{MacdonaldSymmetric}, the exponents of each monomial of $s_{\mu_i}$ in decreasing order form a partition dominated by $\mu_i$, and the coefficient of the monomial is $1$ if this partition is $\mu_i$. Hence for every $j$, the sum of the largest $j$ exponents of a monomial in the product is at most the sum of the first $j$ parts of $\alpha$. For the monomial with exponents $\alpha$ in order, the sum of the first $j$ exponents attains this bound for every $j$. This forces the exponents in each factor to be $d_i\mu_i$ in order, and the coefficient of the monomial is therefore $1$. The Schur function $s_\nu$ is the sum of the monomial symmetric function of $\nu$ and a linear combination of monomial symmetric functions of partitions that are strictly dominated by $\nu$. Hence we have $c_\alpha=1$, and $c_\nu=0$ unless $\nu\trianglelefteq\alpha$.

The involution that sends $s_\mu$ to $s_{\mu'}$ sends $p_j$ to $(-1)^{j-1}p_j$ by \cite[Chapter~I, (2.13) and (3.8)]{MacdonaldSymmetric}. Since $p_j(V^d)=p_{dj}(V)$ and $s_\mu$ is homogeneous of degree $|\mu|$, it sends $s_\mu(V^d)$ to $(-1)^{(d-1)|\mu|}s_{\mu'}(V^d)$. The remaining assertions therefore follow from the first part of the proof for the partitions $(\mu_i)'$.
\end{proof}

\begin{lemma}\label{lem:sum-of-scalar-products}
Let $G$, $\widetilde{G}$ and $C$ be as in Section~\ref{sec:automorphisms-irreducible-characters}. Let $Y\le\widetilde{G}$, let $M=Y\cap G$, let $\psi\in\Irr(Y)$ and let $\alpha_0$ be a constituent of $\psi|_M$. For $z\in C$, let $\widehat{z}$ denote the restriction to $Y$ of the linear character in Proposition~\ref{prop:labels-of-irreducible-characters}(ii). Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The character $\psi|_M$ is the sum of the $|Y:Y_{\alpha_0}|$ distinct $Y$-conjugates of $\alpha_0$.
\item For any character $\chi$ of $Y$, we have
\begin{equation}\label{eq:sum-of-scalar-products}
 \sum_{z\in C}\langle\chi,\widehat{z}\,\psi\rangle
 =|\widetilde{G}:GY|\langle\chi|_M,\psi|_M\rangle
 =|\widetilde{G}:GY_{\alpha_0}|\langle\chi|_M,\alpha_0\rangle.
\end{equation}
In particular, an irreducible character of $Y$ lies over $\alpha_0$ if and only if it is $\widehat{z}\,\psi$ for some $z\in C$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $Y/M$ is cyclic, (i) follows by \cite[Theorem~6.11 and Corollaries~6.17 and~11.22]{Isaacs1976}. Before restriction to $Y$, the characters $\widehat{z}$ with $z\in C$ are the distinct linear characters of $\widetilde{G}/G$ by Section~\ref{sec:automorphisms-irreducible-characters}. So their sum takes the value $|\widetilde{G}:G|$ on $G$ and vanishes on all other elements of $\widetilde{G}$. This gives the first equality in \eqref{eq:sum-of-scalar-products}. The second follows from (i) since the $Y$-conjugates of $\alpha_0$ have the same multiplicity in $\chi|_M$. For $\chi\in\Irr(Y)$, the sum is nonzero if and only if $\chi=\widehat{z}\,\psi$ for some $z\in C$.
\end{proof}

Let $\rho\in\Irr(G)$, let $\widetilde{\rho}_\lambda$ be an irreducible character of $\widetilde{G}$ over $\rho$ and let $\mathcal{O}$ be the $\widetilde{G}$-orbit of $\rho$. The orbit $\mathcal{O}$ consists of the constituents of $\widetilde{\rho}_\lambda|_G$. By Proposition~\ref{prop:labels-of-irreducible-characters}(ii) and Lemma~\ref{lem:sum-of-scalar-products}(ii) with $Y=\widetilde{G}$, the stabiliser $E_{\mathcal{O}}$ of $\mathcal{O}$ in $E$ is therefore the image of the group of all $\tau\in\Xi$ with $\tau.\lambda\in C\lambda$, where $C\lambda$ is the $C$-orbit of $\lambda$.

\begin{proposition}\label{prop:multiplicity-criterion}
Let $G$, $\widetilde{G}$, $C$ and $E$ be as in Section~\ref{sec:automorphisms-irreducible-characters}. Let $\rho\in\Irr(G)$, let $\lambda$ be the label of a character $\widetilde{\rho}_\lambda\in\Irr(\widetilde{G})$ over $\rho$ as in Proposition~\ref{prop:labels-of-irreducible-characters} and let $\mathcal{O}$ be the $\widetilde{G}$-orbit of $\rho$. Let $E_{\mathcal{O}}$ be the stabiliser of $\mathcal{O}$ in $E$. Let $X$ be a subgroup of $\widetilde{G}\rtimes E$ whose image in $E$ is $E_{\mathcal{O}}$. Suppose that $Y=X\cap\widetilde{G}$ contains the scalar matrices of $\widetilde{G}$ and that $M=Y\cap G$ is a proper subgroup of $G$. Let $\psi\in\Irr(Y)$, let $\alpha_0$ be a constituent of $\psi|_M$, and let $\eta$ be a linear character of $X$ that is trivial on the scalar matrices. Suppose that the following conditions hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item We have $\langle\widetilde{\rho}_\lambda|_Y,\widehat{z}\,\psi\rangle=\langle\psi,\widehat{z}\,\psi\rangle=\langle\widetilde{\rho}_\lambda,\widehat{z}\,\widetilde{\rho}_\lambda\rangle$ for all $z\in C$, where $\widehat{z}$ is the linear character in Proposition~\ref{prop:labels-of-irreducible-characters}(ii).
\item Every element of $X$ maps $\psi$ to one of the characters $\widehat{z}\,\psi$ with $z\in C$.
\item Every $\sigma\in\mathcal{G}=\Gal(\Qab/\Q)$ that fixes $\alpha_0\,\eta|_M$ fixes $\eta$ and maps $\lambda$ into the $C$-orbit $C\lambda$ of $\lambda$.
\end{enumerate}
Then the relation $\succeq$ of Definition~\ref{def:relation-between-character-triples} holds for $\rho$ with respect to $\Aut(G)_\rho$.
\end{proposition}

\begin{proof}
We sum the three scalar products in (a) over $z\in C$. By \eqref{eq:sum-of-scalar-products} for $\psi\in\Irr(Y)$ and for $\widetilde{\rho}_\lambda\in\Irr(\widetilde{G})$, we obtain
\[
 |\widetilde{G}:GY_{\alpha_0}|\langle\widetilde{\rho}_\lambda|_M,\alpha_0\rangle
 =|\widetilde{G}:GY_{\alpha_0}|=|\widetilde{G}:\widetilde{G}_\rho|.
\]
Thus exactly one element of $\mathcal{O}$ lies over $\alpha_0$, with multiplicity $1$. The relation $\succeq$ of Definition~\ref{def:relation-between-character-triples} is compatible with isomorphisms, and the elements of $\mathcal{O}$ are conjugate under $\widetilde{G}$. So we may take $\rho$ to be this element.

Let $H=X_{\alpha_0}$. By (b), the group $X$ permutes the constituents of $\psi|_M$, and $Y$ is transitive on them. So $X=YH$. Since $X$ stabilises $\mathcal{O}$, the group $H$ fixes $\rho$, the only element of $\mathcal{O}$ over $\alpha_0$. Thus $GH\le(\widetilde{G}\rtimes E)_\rho$, and both groups have image $E_{\mathcal{O}}$ in $E$. As $GH\cap\widetilde{G}=G(H\cap\widetilde{G})=GY_{\alpha_0}$ has the same index in $\widetilde{G}$ as $\widetilde{G}_\rho$, we have $GH=(\widetilde{G}\rtimes E)_\rho$.

Let $R$ be the image of $H$ in $\Aut(G)$. By Lemma~\ref{lem:automorphisms-of-linear-and-unitary-groups}, we have $\Aut(G)_\rho=\operatorname{Inn}(G)R$. The scalar matrices in $\widetilde{G}$ centralise $M$ and lie in $Y$. Hence they lie in $H$. By Lemma~\ref{lem:automorphisms-of-linear-and-unitary-groups}, they form the kernel of the action on $G$. So $\operatorname{Int}^{-1}(R)=G\cap H=M\ne G$, and $\eta|_H$ is the inflation of a linear character of $R$. The character $\alpha=\alpha_0\,\eta|_M$ of $M$ is $R$-invariant. If $\sigma\in\mathcal{G}$ fixes $\alpha$, then by (c) it fixes $\eta$ and $\alpha_0$ and maps $\lambda$ into $C\lambda$. In this case, $\sigma$ stabilises $\mathcal{O}$ by Proposition~\ref{prop:labels-of-irreducible-characters}(ii) and fixes $\rho$. Hence the values of $\rho$ and $\eta$ lie in $\Q(\alpha)$. Since $\langle\rho|_M\,\eta|_M,\alpha\rangle=\langle\rho|_M,\alpha_0\rangle=1$, the proposition follows from Theorem~\ref{thm:multiplicity-and-fields-of-values}(i).
\end{proof}

\subsection{Generalised Gelfand--Graev characters}
In the second case of the proof of Theorem~\ref{thm:special-linear-and-unitary-groups}, we use a character of a $p$-subgroup of $\widetilde{G}$ that is defined by a nilpotent matrix $J$. Let $\lambda$ be a label of $\widetilde{\mathbf{G}}$, and let $\kappa$ be the partition of $n$ with the parts $\kappa_i=\sum_x\lambda(x)'_i$. We write $b_{i,m}$ with $1\le m\le\kappa_i$ for the standard basis vectors of $\overline{\mathbb{F}}_p^{\,n}$, ordered by $i$ and then by $m$, and we call the vectors $b_{i,m}$ with a given $i$ the \emph{$i$th block}. Let $J$ be the matrix with $Jb_{i,m}=b_{i,m+1}$ for $m<\kappa_i$ and $Jb_{i,\kappa_i}=0$. We give the vector $b_{i,m}$ the weight $2m-1-\kappa_i$. Let $\mathfrak{g}(r)$ be the space of all matrices in $\mathfrak{g}=\mathfrak{gl}_n(\overline{\mathbb{F}}_p)$ that raise the weights by $r$. Then $J\in\mathfrak{g}(2)$.

Suppose first that $n\ge3$. Then $\gamma$ acts on $\mathfrak{g}$ by $Z\mapsto-w_0Z^{\top}w_0$, and in general it does not fix $J$. Let $P$ be the matrix with $Pb_{i,m}=(-1)^{\kappa_i-m}b_{i,\kappa_i+1-m}$, and let $\gamma_1=Pw_0\gamma\in\widetilde{\mathbf{G}}\rtimes\Xi$. It acts on $\widetilde{\mathbf{G}}$ by $y\mapsto P(y^{\top})^{-1}P^{-1}$ and on $\mathfrak{g}$ by $Z\mapsto-PZ^{\top}P^{-1}$. We have $P^{\top}P=I$ and $-PJ^{\top}P^{-1}=J$. So $\gamma_1$ fixes $J$, stabilises every space $\mathfrak{g}(r)$ and commutes with $F_p$. The matrix $P^2=\gamma_1^2$ is the scalar $(-1)^{\kappa_i-1}$ on the $i$th block. If $n=2$, then we omit $\gamma_1$ and set $P=I$.

Let $F'=F_p^f$ if $\varepsilon=1$ and $F'=\gamma_1F_p^f$ if $\varepsilon=-1$. By the Lang--Steinberg theorem \cite[Corollary~21.8]{MalleTesterman}, there is an element $g\in\widetilde{\mathbf{G}}$ with $F'=gFg^{-1}$. In Proposition~\ref{prop:multiplicity-one} and in the second case of the proof of Theorem~\ref{thm:special-linear-and-unitary-groups}, we replace $F$ by $F'$. We conjugate the groups $\widetilde{G}$ and $G$, the maximal tori and all characters by $g$ and keep the same notation. By Lemma~\ref{lem:deligne-lusztig-characters}(ii), formula \eqref{eq:character-with-a-given-label} still holds with the same labels. The group $\widetilde{G}\rtimes E=\Cent_{\widetilde{\mathbf{G}}\rtimes\Xi}(F)/\langle F\rangle$ is replaced by $\Cent_{\widetilde{\mathbf{G}}\rtimes\Xi}(F')/\langle F'\rangle$, with the same projection onto $E$.

The abelian group $\langle F_p,\gamma_1\rangle$ contains $F'$ and acts on the new group $\widetilde{G}$. Let $h_1$ be an element of $\langle F_p,\gamma_1\rangle$ and let $\tau$ be its image in $\Xi$. The element $g^{-1}h_1g$ commutes with $F$. So it has the form $u\tau$ with $u\in\widetilde{\mathbf{G}}^F$, and by Proposition~\ref{prop:labels-of-irreducible-characters}(ii) we have
\begin{equation}\label{eq:action-after-conjugation}
 \widetilde{\rho}_\lambda(h_1^{-1}yh_1)=\widetilde{\rho}_{\tau.\lambda}(y)\qquad\text{for all }y\in\widetilde{G} .
\end{equation}

Let $T_\kappa$ be the group of all matrices in $\widetilde{G}$ that are scalar on each block. We write $(z_j)$ for the matrix that is the scalar $z_j$ on the $j$th block. Then $T_\kappa$ consists of all $(z_j)$ with $z_j\in C$, and it contains $P^2$. For $y=(z_j)\in T_\kappa$, we write $\tau.y=(\tau.z_j)$. Then $h_1^{-1}yh_1=\tau.y$.

\begin{proposition}\label{prop:multiplicity-one}
Let $\lambda$ be a label of $\widetilde{\mathbf{G}}$ as in Section~\ref{sec:automorphisms-irreducible-characters}, let $\lambda(x)'$ be the conjugate of $\lambda(x)$ for each $x$ and let $\kappa$ be the partition of $n$ with parts $\kappa_i=\sum_x\lambda(x)'_i$. For this $\kappa$, let the matrix $J$, the spaces $\mathfrak{g}(r)$, the automorphism $\gamma_1$ for $n\ge3$, the endomorphism $F'$ and the group $T_\kappa$ be as defined at the beginning of this subsection, and let $\widetilde{\rho}_\lambda$ be the character of $\widetilde{G}=\widetilde{\mathbf{G}}^{F'}$ with the label $\lambda$. For $i=1,2$, let $U_i$ be the group of all $I+Z\in\widetilde{G}$ such that $Z$ lies in the sum of the spaces $\mathfrak{g}(r)$ with $r\le-i$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The map $y\mapsto\zeta_p^{\operatorname{Tr}_{\mathbb{F}_q/\mathbb{F}_p}(\operatorname{tr}(J(y-I)))}$ is a linear character $\varphi_\kappa$ of $U_2$, and there is exactly one character $\omega_\kappa\in\Irr(U_1)$ that lies over $\varphi_\kappa$.
\item The endomorphism $F_p$ and the elements of $T_\kappa$ normalise $U_1$ and $U_2$ and fix $\varphi_\kappa$ and $\omega_\kappa$. Moreover, if $n\ge3$, then $\gamma_1$ normalises both groups and fixes both characters.
\item We have $\langle\widetilde{\rho}_\lambda|_{U_1},\omega_\kappa\rangle=1$.
\end{enumerate}
\end{proposition}

\begin{proof}
The trace of the product of an element of $\mathfrak{g}(r)$ and an element of $\mathfrak{g}(r')$ is $0$ unless $r+r'=0$. So for $I+Z\in U_2$, the number $\operatorname{tr}(JZ)$ depends only on the component of $Z$ in $\mathfrak{g}(-2)$. For a product of two elements of $U_2$, these components are added. For $n\ge3$, the element $\gamma_1$ acts on them by $Z\mapsto-PZ^{\top}P^{-1}$, and this map preserves the trace form $\operatorname{tr}(ZZ')$ and fixes $J$. Therefore $\gamma_1$ does not change $\operatorname{tr}(JZ)$. The elements of $T_\kappa$ do not change it either, because they commute with $J$. The endomorphism $F_p$ raises it to its $p$th power. As $F'$ fixes $I+Z$, the number $\operatorname{tr}(JZ)$ lies in $\mathbb{F}_q$. Its trace in $\mathbb{F}_p$ is the same as the trace of its $p$th power. Hence $\varphi_\kappa$ is a linear character of $U_2$ fixed by $F_p$ and all elements of $T_\kappa$. For $n\ge3$, it is also fixed by $\gamma_1$. These automorphisms stabilise the spaces $\mathfrak{g}(r)$ and normalise $U_1$ and $U_2$. So (ii) follows from the uniqueness in (i).

For the proof of (i) and (iii), we use a generalised Gelfand--Graev character in the form of Brunat, Dudas and Taylor \cite[\S6]{BrunatDudasTaylor2020}. Their results apply to $\widetilde{\mathbf{G}}$, because every prime is good for $\mathrm{GL}_n$ and the derived subgroup of $\widetilde{\mathbf{G}}$ is simply connected. Following Kawanaka \cite[\S1.2(i)]{Kawanaka1985}, let $\varpi(I+Z)=Z(I+cZ)^{-1}$ for nilpotent matrices $Z\in\mathfrak{g}$, where $c=0$ if $\varepsilon=1$ and $c$ is an element of $\mathbb{F}_{q^2}$ with $c+c^q=1$ if $\varepsilon=-1$. The map $\varpi$ is an isomorphism from the variety of unipotent matrices onto the variety of nilpotent matrices, and it commutes with conjugation by $\widetilde{\mathbf{G}}$. It also commutes with $F'$. If $\varepsilon=1$, then $F'$ raises each entry to its $q$th power and $\varpi(I+Z)=Z$. For $\varepsilon=-1$, let $Z_0=P(Z^{(q)})^{\top}P^{-1}$, where $Z^{(q)}$ is obtained from $Z$ by raising the entries to the $q$th power. Then $F'(Z)=-Z_0$ and $F'(I+Z)=(I+Z_0)^{-1}$, and
\[
 \varpi(F'(I+Z))=-Z_0\bigl(I+(1-c)Z_0\bigr)^{-1}=-Z_0(I+c^qZ_0)^{-1}=F'(\varpi(I+Z)).
\]
Both $\varpi(I+Z)$ and $\varpi^{-1}(Z)-I$ are sums of $Z$ and terms of degree at least $2$ in $Z$. Suppose that $Z$ and $Z'$ raise the weights of a cocharacter of $\widetilde{\mathbf{G}}$ by at least $i\ge1$. The term $ZZ'$ in $(I+Z)(I+Z')$ raises weights by at least $2i$. The commutator of $I+Z$ and $I+Z'$ differs from $I+ZZ'-Z'Z$ by terms of degree at least $3$ in $Z$ and $Z'$. Each such term raises weights by at least $3i$. The trace form is nondegenerate and invariant under conjugation, and $\operatorname{tr}(F'(Z)F'(Z'))=\operatorname{tr}(ZZ')^q$ for all $Z,Z'\in\mathfrak{g}$. Thus $\varpi$ and the trace form satisfy the conditions of \cite[Definition~6.1 and Remark~6.2]{BrunatDudasTaylor2020}. For $y\in U_2$, the matrix $\varpi(y)-(y-I)$ lowers weights by at least $4$. Since $J$ raises weights by $2$, we have $\operatorname{tr}(J(y-I))=\operatorname{tr}(J\varpi(y))$.

Let $\delta$ be the cocharacter of $\widetilde{\mathbf{G}}$ for which $\delta(k)$ multiplies $b_{i,m}$ by $k^{2m-1-\kappa_i}$. We have $F'(\delta(k))=\delta(k^q)$ for every $k\in\overline{\mathbb{F}}_p^\times$. So $\delta$ is fixed by $F'$ in the sense of \cite[\S3.1]{BrunatDudasTaylor2020}. The group of all block diagonal matrices with blocks of sizes $\kappa_i$ is a Levi subgroup of $\widetilde{\mathbf{G}}$. Its Lie algebra contains $J$ as a regular nilpotent element, and its derived subgroup contains the image of $\delta$. So $\delta$ is a Dynkin cocharacter for $J$ by \cite[Lemma~3.6]{BrunatDudasTaylor2020}, and $\varphi_\kappa$ is the linear character of $U_2$ that is defined in \cite[\S6.2]{BrunatDudasTaylor2020} for the unipotent element $\varpi^{-1}(J)$. By \cite[(6.4)]{BrunatDudasTaylor2020}, the character $\Ind_{U_2}^{U_1}\varphi_\kappa$ is a multiple of an irreducible character $\omega_\kappa$. Thus by Frobenius reciprocity, $\omega_\kappa$ is the only irreducible character of $U_1$ over $\varphi_\kappa$. This proves (i) and (ii).

Let $\Gamma_\kappa=\Ind_{U_1}^{\widetilde{G}}\omega_\kappa$. By \cite[Definition~6.6 and the text after it]{BrunatDudasTaylor2020}, this is a generalised Gelfand--Graev character in the sense of Kawanaka \cite[\S1.3]{Kawanaka1985} for a nilpotent matrix that is fixed by $F'$ and has Jordan blocks of sizes $\kappa_i$. By the Lang--Steinberg theorem, all these nilpotent matrices are conjugate under $\widetilde{G}$, because their centralisers in $\widetilde{\mathbf{G}}$ are connected. So $\Gamma_\kappa$ is the character that belongs to the partition $\kappa$ in \cite[\S3.2]{Kawanaka1985}.

For a partition $\mu$ of $n$, let $\chi_\mu$ be the unipotent character of $\widetilde{G}$ whose label has the value $\mu$ at $1$. By a theorem of Kawanaka \cite[Theorem~(3.2.11) and (3.2.14), Corollary~(3.2.18)(iii) and Remark~(3.2.24)(i)]{Kawanaka1985} in the form of \cite[Theorem~3.7 and the sentence after (12)]{Denoncin2017}, we have for every partition $\nu$ of $n$
\begin{equation}\label{eq:dominance-order}
 \langle\Gamma_\kappa,\chi_{\nu'}\rangle=0\ \text{ unless }\ \kappa\trianglelefteq\nu,\qquad\text{and}\qquad\langle\Gamma_\kappa,\chi_{\kappa'}\rangle=1 .
\end{equation}
In the notation of \cite[(10) and (12)]{Denoncin2017}, we take $t=s=u=1$. The partition $\nu$ there gives the character of the symmetric group with the partition $\nu'$ in our convention. For a torus of type $w$ in \cite[(10)]{Denoncin2017}, we have $v=wb$ as before \eqref{eq:power-sums-on-torus-characters}, where $b=1$ if $\varepsilon=1$ and $b=w_0$ otherwise. Before conjugation to $F'$, the endomorphism $F$ acts on the symmetric group by conjugation by $b$. So in a representation of the symmetric group with the character labelled by $\nu'$, we may let $F$ act by the matrix representing $b$. Thus in the summand for $w$, the coefficient is up to a common sign the character value at $v$ divided by $n!$. By \eqref{eq:power-sums-on-torus-characters}, the corresponding Deligne--Lusztig character maps to the power sum for the cycle type of $v$. As $v$ runs through the symmetric group, the Frobenius formula \cite[Chapter~I, (7.5)--(7.8)]{MacdonaldSymmetric} and \eqref{eq:character-with-a-given-label} therefore give $\chi_{\nu'}$ as the unipotent character with partition $\nu$ in \cite{Denoncin2017}.

Since $U_1$ consists of unipotent matrices, $\Gamma_\kappa$ vanishes outside the unipotent elements. In computing $\langle\Gamma_\kappa,\widetilde{\rho}_\lambda\rangle$, we may therefore replace $\theta$ by $1$ in every $R_{\mathbf{T}}^{\widetilde{\mathbf{G}}}(\theta)$ by \cite[Theorem~2.2.16]{GeckMalle}. All eigenvalues become $1$. Hence $d_D=|D|$ in Lemma~\ref{lem:coefficients-after-changing-torus-characters}. By Lemma~\ref{lem:coefficients-of-schur-functions}, the resulting linear combination of the $\chi_{\nu'}$ has nonzero coefficients only for $\nu\trianglelefteq\sum_D|D|\lambda(D)'=\kappa$, and the coefficient at equality is $\pm1$. Thus the scalar product is $\pm1$ by \eqref{eq:dominance-order}. Since $\Gamma_\kappa$ and $\widetilde{\rho}_\lambda$ are characters, their scalar product is $1$. Now (iii) follows by Frobenius reciprocity.
\end{proof}

For $z\in C$, $\tau\in\Xi$ and $\sigma\in\mathcal{G}$, the labels $z\lambda$, $\tau.\lambda$ and $\lambda^\sigma$ have the same partition $\kappa$ as $\lambda$. So Proposition~\ref{prop:multiplicity-one} holds for them with the same character $\omega_\kappa$.

\subsection{Proof of Theorem~\texorpdfstring{\ref{thm:special-linear-and-unitary-groups}}{5.1}}
For a positive integer $a$, the \emph{staircase partition} is $\delta_a=(a,a-1,\dots,1)$. Note that Macdonald denotes this partition by $\delta_{a+1}$ in \cite[Chapter~I, \S1, Example~8(b)]{MacdonaldSymmetric}. We include the empty partition $\delta_0=\varnothing$ among the staircase partitions. In the second case of the proof of Theorem~\ref{thm:special-linear-and-unitary-groups}, all values of the label $\lambda$ are staircase partitions. By Theorem~\ref{thm:order-of-the-semisimple-element}, we may assume in this case that at most two different nonempty partitions occur as values.

\begin{proof}[Proof of Theorem~\ref{thm:special-linear-and-unitary-groups}]
We choose a character $\widetilde{\rho}_\lambda\in\Irr(\widetilde{G})$ over $\rho\in\Irr(G)$ with the label $\lambda$ as in Proposition~\ref{prop:labels-of-irreducible-characters}, and we define $\mathcal{O}$ and $E_{\mathcal{O}}$ as before Proposition~\ref{prop:multiplicity-criterion}. We consider two cases. In each of them, we construct $X$, $Y$, $\psi$ and $\eta$ and verify the hypotheses of Proposition~\ref{prop:multiplicity-criterion}.

\proofcase{1}{Some value of the label $\lambda$ of a character $\widetilde{\rho}_\lambda\in\Irr(\widetilde{G})$ over $\rho$ is not a staircase partition.}
We divide each $\lambda(x)$ into three partitions by pairing rows or columns of equal length. We use rows if some $\lambda(x)$ has two rows of equal length, and columns otherwise. If the row lengths of a partition are distinct and the partition is not a staircase partition, then two consecutive row lengths differ by at least $2$, or the last row has length at least $2$. In both cases, two columns have equal length.

If we use rows, then in each $\lambda(x)$ we form as many pairs of rows of equal length as possible. This leaves at most one unpaired row of each length. Each outer partition consists of one row from each pair, and the middle partition consists of the unpaired rows. For columns, we proceed in the same way. Let $n_1$ be the sum over $x$ of the common size of the two outer partitions of $\lambda(x)$. Then $0<2n_1\le n$. Let $\mathbf{P}$ be the group of upper block triangular matrices in $\widetilde{\mathbf{G}}$ with diagonal blocks of sizes $n_1$, $n-2n_1$, $n_1$, where the middle block is omitted if $n=2n_1$. Let $\widetilde{\mathbf{L}}$ be the group of block diagonal matrices in $\mathbf{P}$. Since the two outer blocks have the same size, $\Xi$ stabilises $\mathbf{P}$ and $\widetilde{\mathbf{L}}$. Let $Y=\mathbf{P}^F$ and $X=Y\rtimes E_{\mathcal{O}}$. The image of $X$ in $E$ is $E_{\mathcal{O}}$, and $X\cap\widetilde{G}=Y$ contains the scalar matrices. The group $M=Y\cap G$ is a proper parabolic subgroup of $G$.

For each $x$, let $\lambda_{\mathbf{L}}(x,1)$ and $\lambda_{\mathbf{L}}(x,k)$ be the two outer partitions of $\lambda(x)$, where $k$ is the number of blocks. If $k=3$, then $\lambda_{\mathbf{L}}(x,2)$ is the middle partition. The outer partitions are equal, and $\lambda$ is constant on the orbits of $F$. Thus $\lambda_{\mathbf{L}}$ is a label of $\widetilde{\mathbf{L}}$. We recover $\lambda(x)$ by arranging the rows or the columns of these partitions in decreasing order of length. For a fixed choice of rows or columns, the construction and its inverse commute with permutations of the arguments $x$, and interchanging the outer blocks does not change $\lambda_{\mathbf{L}}$.

Let $\psi$ be the inflation of $\widetilde{\rho}_{\lambda_{\mathbf{L}}}$ to $Y$ and let $\eta=1$. For $z\in C$, the character $\widehat{z}$ is trivial on the unipotent elements since they have determinant $1$. Thus by Proposition~\ref{prop:labels-of-irreducible-characters}(ii) for $\lambda_{\mathbf{L}}$ and by the construction of $\lambda_{\mathbf{L}}$ from $\lambda$, we have for $\tau\in\Xi$ and $\sigma\in\mathcal{G}$
\[
 \psi^\sigma\circ\tau^{-1}=\widehat{z}\,\psi\iff\tau.(\lambda^\sigma)=z\lambda .
\]
For $\tau=\sigma=1$, this gives the second equality in (a) of Proposition~\ref{prop:multiplicity-criterion}. Taking $\sigma=1$ proves (b), since each element of $E_{\mathcal{O}}$ has a representative $\tau$ with $\tau.\lambda\in C\lambda$. If $\sigma$ fixes a constituent $\alpha_0$ of $\psi|_M$, then $\psi^\sigma=\widehat{z}\,\psi$ for some $z\in C$ by Lemma~\ref{lem:sum-of-scalar-products}(ii) with $\chi=\psi^\sigma$. Taking $\tau=1$ gives $\lambda^\sigma=z\lambda$, which proves (c).

For the first equality in (a), take $z\in C$. By Frobenius reciprocity, we need the multiplicity of $\widetilde{\rho}_{z^{-1}\lambda}$ in $\Ind_Y^{\widetilde{G}}\psi$. This induction is Lusztig induction of $\widetilde{\rho}_{\lambda_{\mathbf{L}}}$ and takes $R_{\mathbf{T}}^{\widetilde{\mathbf{L}}}(\theta)$ to $R_{\mathbf{T}}^{\widetilde{\mathbf{G}}}(\theta)$ by \cite[Proposition~3.3.3 and Theorem~3.3.6]{GeckMalle}. So by the second case of Lemma~\ref{lem:coefficients-after-changing-torus-characters} with $\xi=z^{-1}\lambda$, the multiplicity is up to a sign the product over the $F$-orbits $Q$ of the coefficients of $s_{\xi(Q)}(V_Q)$ in \eqref{eq:product-of-schur-functions}.

Let $Q$ be the $F$-orbit of $x\in\overline{\mathbb{F}}_p^\times$. Each orbit $D$ mapping onto $Q$ contains $d_D$ pairs with first entry $x$ as in \eqref{eq:product-of-schur-functions}. Combining columns adds the partitions, and combining rows adds their conjugates. Hence in Lemma~\ref{lem:coefficients-of-schur-functions} for $Q$, we have $\alpha=\lambda(x)$ if we paired columns and $\beta=\lambda(x)'$ if we paired rows. Since $(z^{-1}\lambda)(x)=\lambda(zx)$, a nonzero multiplicity requires $\lambda(zx)\trianglelefteq\lambda(x)$ for every $x$ if we paired columns and $\lambda(zx)'\trianglelefteq\lambda(x)'$ for every $x$ if we paired rows. As $z$ has finite order, all these inequalities are equalities. Conversely, if $z\lambda=\lambda$, then the coefficient for each orbit is $\pm1$ by Lemma~\ref{lem:coefficients-of-schur-functions}(ii). Since the multiplicity is nonnegative, it is $1$. This proves (a) and completes Case~1 by Proposition~\ref{prop:multiplicity-criterion}.

\proofcase{2}{All values of the label $\lambda$ are staircase partitions.}
The group of all $z\in\overline{\mathbb{F}}_p^\times$ with $\lambda(zx)=\lambda(x)$ for all $x$ acts by multiplication on the finite nonempty set of all $x$ with $\lambda(x)\ne\varnothing$. Since only $z=1$ fixes a point, this group has finite order $e$ and consists of all $e$th roots of unity. We denote it by $\mu_e$. Let $s$ be a diagonal matrix that belongs to $\lambda$. Since a staircase partition is determined by its size, $\mu_e$ is also the group of all $z$ such that $zs$ is conjugate to $s$. The character $\widetilde{\rho}_\lambda$ belongs to the geometric Lusztig series of $s$, and the projection $\widetilde{\mathbf{G}}\to\mathbf{G}^*=\mathrm{PGL}_n(\overline{\mathbb{F}}_p)$ is dual to the inclusion of $\mathbf{G}$ in $\widetilde{\mathbf{G}}$. By \cite[Remark~2.6.3 and Proposition~2.6.16]{GeckMalle}, we therefore have $\rho\in\mathcal{E}(G,s_1)$ for an element $s_1$ of $\mathbf{G}^*$ that is conjugate to the image $\overline{s}$ of $s$. The map $y\mapsto ysy^{-1}s^{-1}$ is a homomorphism from the inverse image of $\Cent_{\mathbf{G}^*}(\overline{s})$ in $\widetilde{\mathbf{G}}$ onto $\mu_e$, and its kernel $\Cent_{\widetilde{\mathbf{G}}}(s)$ is connected. For $A(s_1)=\Cent_{\mathbf{G}^*}(s_1)/\Cent_{\mathbf{G}^*}(s_1)^\circ$, we therefore have $|A(s_1)|=|A(\overline{s})|=e$. By Theorem~\ref{thm:order-of-the-semisimple-element} for the group $\Aut(G)_\rho$, we may assume that $s_1^{2e}=1$, that is, the elements $x^{2e}$ with $\lambda(x)\ne\varnothing$ are all equal.

Choose $x_0$ such that $|\lambda(x_0)|$ is as large as possible and write $\lambda(x_0)=\delta_a$. For all $x$ with $\lambda(x)\ne\varnothing$, we have $x^e=\pm x_0^e$. Thus the set of these $x$ is the coset $x_0\mu_e$ or the union of two cosets of $\mu_e$. In characteristic~$2$, only one coset occurs. If there are two cosets, then $\lambda$ has different values on them, because otherwise $\lambda(zx)=\lambda(x)$ for all $x$ and all $2e$ elements $z$ with $z^{2e}=1$, contrary to the definition of $e$. Thus $\lambda$ takes the value $\delta_a$ precisely on $x_0\mu_e$.

We now use the notation of Proposition~\ref{prop:multiplicity-one} and replace $F$ by $F'$ as described before it. This is possible because the relation $\succeq$ is compatible with isomorphisms. Since $\lambda$ is constant on each coset of $\mu_e$, every part $\kappa_j=\sum_x\lambda(x)'_j$ is divisible by $e$. Only $\delta_a$ has $a$ columns, and its last column has length $1$. Hence $\kappa_a=|x_0\mu_e|=e$.

For $n=2$, we omit $\gamma_1$ and take $P=I$. Let $E_1$ be the inverse image of $E_{\mathcal{O}}$ in $\langle F_p,\gamma_1\rangle$, and let $B=E_1/\langle F'\rangle$, $Y=U_1T_\kappa$ and $X=YB$. By Proposition~\ref{prop:multiplicity-one}(ii), these are groups, and the image of $X$ in $E$ is $E_{\mathcal{O}}$. The kernel of the homomorphism $\langle F_p,\gamma_1\rangle\to\Xi$ is $\langle P^2\rangle$, and $P^2\in T_\kappa$. So $B\cap\widetilde{G}=\langle P^2\rangle$ and $X\cap\widetilde{G}=Y$. The group $Y$ contains the scalar matrices. Since $Y$ is solvable and $G$ is not, $M=Y\cap G$ is a proper subgroup of $G$.

The character $\omega_\kappa$ of $U_1$ is $Y$-invariant and has multiplicity $1$ in $\widetilde{\rho}_\lambda|_{U_1}$ by Proposition~\ref{prop:multiplicity-one}. Hence exactly one constituent $\psi$ of $\widetilde{\rho}_\lambda|_Y$ lies over $\omega_\kappa$. It has multiplicity $1$ and extends $\omega_\kappa$. All characters $\widehat{z}\,\psi$ lie over $\omega_\kappa$ because the elements of $U_1$ have determinant $1$ and hence lie in $M$. This proves the first equality in (a) of Proposition~\ref{prop:multiplicity-criterion}. Since $\widehat{z}=\theta_z\circ\det$, by Gallagher's theorem we have $\widehat{z}\,\psi=\psi$ if and only if $\theta_z$ is trivial on $\det T_\kappa$. The determinant of $(z_j)\in T_\kappa$ is $\prod_j z_j^{\kappa_j}$. As $e$ divides every $\kappa_j$ and $\kappa_a=e$, we have $\det T_\kappa=\{c^e:c\in C\}$. Thus $\widehat{z}\,\psi=\psi$ if and only if $z^e=1$. This is equivalent to $z\lambda=\lambda$ and proves (a).

For $1\le j\le a$, let $t_j=\prod_x x^{\lambda(x)'_j}$. We have $t_j\in C$ since $\lambda(x^{\varepsilon q})=\lambda(x)$. Also, the equality $\sum_j\lambda(x)'_j=|\lambda(x)|$ implies $\prod_j t_j=\det s$. The last column of $\delta_a$ gives $t_a=\prod_{x\in x_0\mu_e}x=(-1)^{e-1}x_0^e$. In the proof of (c), we use the determinant of $\psi\,\eta|_Y$ to obtain the values $\theta_{t_a}(c)$ for $c\in C$ with $c^e=1$. We define a linear character $\Theta_\lambda$ of $T_\kappa$ by
\[
 \Theta_\lambda((z_j))=\prod_{j=1}^a\theta_{t_j}(z_j).
\]

Let $h_1\in E_1$ have image $\tau$ in $\Xi$, and write $\tau.\lambda=z\lambda$ with $z\in C$. By Proposition~\ref{prop:labels-of-irreducible-characters}(ii) and \eqref{eq:action-after-conjugation}, we have $\widetilde{\rho}_\lambda(h_1^{-1}yh_1)=\widehat{z}(y)\,\widetilde{\rho}_\lambda(y)$ for $y\in\widetilde{G}$. As $h_1$ fixes $\omega_\kappa$, we obtain by uniqueness $\psi(h_1^{-1}yh_1)=\widehat{z}(y)\,\psi(y)$ for $y\in Y$. This proves (b). We also have $\Theta_\lambda(h_1^{-1}yh_1)=\widehat{z}(y)\,\Theta_\lambda(y)$ for $y=(z_j)\in T_\kappa$. Indeed, we have $h_1^{-1}yh_1=(\tau.z_j)$ and $\tau.t_j=z^{\kappa_j}t_j$. Since $\tau$ acts on $C$ as a power map, we have $\theta_{t_j}(\tau.z_j)=\theta_{\tau.t_j}(z_j)=\theta_z(z_j^{\kappa_j})\,\theta_{t_j}(z_j)$. Now let $\sigma\in\mathcal{G}$ fix $\omega_\kappa$ and suppose that $\lambda^\sigma=z\lambda$ for some $z\in C$. By uniqueness again, $\psi^\sigma=\widehat{z}\,\psi$, and $t_j^\sigma=z^{\kappa_j}t_j$ implies $\Theta_\lambda^\sigma=\widehat{z}\,\Theta_\lambda$.

Let $r=\psi(1)=\omega_\kappa(1)$. This is a power of $p$ because $U_1$ is a $p$-group. Since $|T_\kappa|$ is prime to $p$, there is exactly one linear character $\eta$ of $T_\kappa$ with
\[
 \eta^r=\bigl(\Theta_\lambda^r/(\det\psi)|_{T_\kappa}\bigr)^{e+1}.
\]
Under every $h_1\in E_1$ and every such $\sigma$, both $\Theta_\lambda^r$ and $(\det\psi)|_{T_\kappa}$ are multiplied by $\widehat{z}^{\,r}|_{T_\kappa}$ for the corresponding $z$. Hence $B$ and every such $\sigma$ fix $\eta$. By Proposition~\ref{prop:labels-of-irreducible-characters}(iii), the scalar matrices act in a representation with character $\psi$ by $\theta_{\det s}$. This is also the restriction of $\Theta_\lambda$ to the scalar matrices. Thus $\eta^r$ is trivial on these matrices. We also have $\eta^r(P^2)=1$. Indeed, if $e$ is even, then all $\kappa_j$ are even and $P^2$ is a scalar matrix. If $e$ is odd, then $e+1$ is even and $P^4=I$. Since $r$ is prime to $|T_\kappa|$, it follows that $\eta$ is trivial on the scalar matrices and on $B\cap Y=\langle P^2\rangle$. We can therefore extend $\eta$ to a linear character of $X$ that is trivial on $U_1$ and on $B$.

Now $\alpha_0=\psi|_M$ is irreducible because $\psi|_{U_1}=\omega_\kappa$. Let $\sigma\in\mathcal{G}$ fix $\alpha=\alpha_0\,\eta|_M$. Then $\sigma$ fixes $\omega_\kappa$ and $\det\alpha$. Let $y\in T_\kappa$ with $y^e=1$. Since $e$ divides every $\kappa_j$, we have $y\in M$. The defining equation for $\eta$ gives
\[
 (\det\alpha)(y)=(\det\psi)(y)\eta(y)^r=\Theta_\lambda(y)^r .
\]
As $r$ is prime to $|T_\kappa|$, the automorphism $\sigma$ fixes $\Theta_\lambda(y)$. If $y$ is the scalar $c$ on the last block and $1$ on the other blocks, then $\Theta_\lambda(y)=\theta_{t_a}(c)$. Hence $\sigma$ fixes $\theta_{t_a}(c)$ for every $c\in C$ with $c^e=1$. So $\theta_{t_a^\sigma t_a^{-1}}$ is trivial on the subgroup of these elements $c$. Since $C$ is cyclic, we obtain $t_a^\sigma=z^et_a$ for some $z\in C$.

As $t_a=(-1)^{e-1}x_0^e$ and $\sigma$ fixes $-1$, we have $(x_0^\sigma)^e=(zx_0)^e$. For every $x$ with $\lambda(x)\ne\varnothing$, the equality $x^e=\pm x_0^e$ then gives $(x^\sigma)^e=(zx)^e$. Thus the bijection $x\mapsto z^{-1}x^\sigma$ stabilises each coset of $\mu_e$ on which the value of $\lambda$ is nonempty and permutes the elements $x$ with $\lambda(x)=\varnothing$. Hence $\lambda^\sigma=z\lambda$. Since $\sigma$ also fixes $\omega_\kappa$, we have $\psi^\sigma=\widehat{z}\,\psi$ and $\Theta_\lambda^\sigma=\widehat{z}\,\Theta_\lambda$. By uniqueness, $\eta^\sigma=\eta$. This proves (c), and Theorem~\ref{thm:special-linear-and-unitary-groups} follows from Proposition~\ref{prop:multiplicity-criterion}.
\end{proof}

\section{Fields of values of extensions}\label{sec:fields-of-values-of-extensions}

In Section~\ref{sec:extensions-and-the-lang-steinberg-theorem}, we need extensions of an irreducible character $\rho$ of a group of Lie type together with bounds for their fields of values. In Lemma~\ref{lem:linear-characters-of-the-quotient}, we study the Galois conjugates of an extension of an irreducible character of a normal subgroup to an arbitrary finite group. In Theorem~\ref{thm:fields-of-values-of-extensions}, we deduce a bound for the field of values of the extension when the quotient is cyclic. Both proofs use virtual characters that vanish on the elements of order divisible by a given prime. In Lemmas~\ref{lem:good-primes} to \ref{lem:components-of-type-a}, we construct these virtual characters for groups of Lie type, and in Proposition~\ref{prop:galois-conjugates} we study the Galois conjugates of $\rho$ itself.

We use the notation $\Qab$, $\mathcal{G}$ and $\mathcal{G}_K$ of Section~\ref{sec:reduction-to-simple-groups}. For a positive integer $n$ and a prime $\ell$, let $\mu_n$ be the group of $n$th roots of unity in $\C$, and let $n_\ell$ and $n_{\ell'}$ be the $\ell$-part and the $\ell'$-part of $n$. Every element $x$ of a finite group is the product of two commuting powers of $x$, one of $\ell$-power order and one of order prime to $\ell$. We call them the \emph{$\ell$-part} and the \emph{$\ell'$-part} of $x$. An element of a finite group is \emph{$\ell$-singular} if $\ell$ divides its order, and \emph{$\ell$-regular} otherwise.

Let $N$ be a normal subgroup of a finite group $A$ and let $\psi\in\Irr(A)$ be an extension of $\rho\in\Irr(N)$. If $\sigma\in\mathcal{G}$ fixes $\rho$, then by Gallagher's theorem there is a unique linear character $a_\sigma$ of $A/N$ with $\psi^\sigma=\psi a_\sigma$.

\begin{lemma}\label{lem:linear-characters-of-the-quotient}
Let $N$ be a normal subgroup of a finite group $A$, let $\psi\in\Irr(A)$ be an extension of $\rho\in\Irr(N)$, let $\ell$ be a prime and let $I_\ell$ be the group of all $\sigma\in\Gal(\Qab/\Q)$ that fix every root of unity of order prime to $\ell$. For each $\sigma\in I_\ell$ that fixes $\rho$, let $a_\sigma$ be the linear character of $A/N$ with $\psi^\sigma=\psi a_\sigma$. Suppose that $\Psi$ is an $A$-invariant virtual character of $N$ that vanishes on all $\ell$-singular elements of $N$. Let $r$ be a prime that does not divide $\langle\rho,\Psi\rangle$, and let $b\in A$ be such that $bN$ has $r$-power order in $A/N$. Then there is a root of unity $\eta$ of $r$-power order such that $a_\sigma(b)=\sigma(\eta)/\eta$ for every $\sigma\in I_\ell$ that fixes $\rho$. In particular, if $r\ne\ell$, then $a_\sigma(b)=1$ for every such $\sigma$.
\end{lemma}

\begin{proof}
Let $H=N\langle b\rangle$ act on $N$ by conjugation. Since $H/N$ is an $r$-group and $\rho$ and $\Psi$ are $H$-invariant, we can apply Lemma~\ref{lem:elementary-subgroups} to the inclusion of $N$ in $H$ with $r$ in place of $\ell$. Thus there are an $r$-elementary subgroup $R$ of $H$ with $H=NR$ and a character $\nu\in\Irr(R)$ such that for $M=N\cap R$ the integer $\langle\rho|_M,\Psi|_M\,\nu|_M\rangle$ is prime to $r$. As the Sylow $r$-subgroup of $R$ maps onto $H/N$, we can choose an $r$-element $y\in R$ with $yN=bN$.

Since $M$ is a subgroup of the nilpotent group $R$, it is the direct product of its Hall $\ell'$-subgroup $U$ and its Sylow $\ell$-subgroup. For $\theta\in\Irr(U)$, let $\widehat{\theta}$ be its inflation to $M$. Since $\Psi$ vanishes on $M\setminus U$, we have
\[
 \langle\rho|_M,\Psi|_M\,\nu|_M\rangle
 =\sum_{\theta\in\Irr(U)}\langle\rho|_U,\theta\rangle
    \langle\widehat{\theta},\Psi|_M\,\nu|_M\rangle.
\]
The summands are integers and are constant on the orbits of $y$ on $\Irr(U)$, because $y$ normalises $M$ and $U$ and fixes $\rho$, $\Psi$ and $\nu$. As $y$ is an $r$-element, each orbit of length greater than $1$ contributes a multiple of $r$. Hence $y$ fixes some $\theta\in\Irr(U)$ for which $u=\langle\rho|_U,\theta\rangle$ is prime to $r$.

We choose an $I_\ell$-invariant extension $\chi$ of $\theta$ to $T=U\langle y\rangle$. Since $R$ is nilpotent, the Hall $\ell'$-subgroup $V$ of $T$ is a direct factor of $T$ and contains $U$. As $T$ fixes $\theta$ and $V/U\le T/U$ is cyclic, $\theta$ extends to $V$ by \cite[Corollary~11.22]{Isaacs1976}. We take $\chi$ to be the inflation of this extension to $T$ by the projection onto $V$, which fixes $U$ pointwise. Since $|V|$ is prime to $\ell$, the character $\chi$ is $I_\ell$-invariant.

By \cite[Corollary~6.17]{Isaacs1976}, the irreducible characters of $T$ over $\theta$ are the distinct characters $\chi\lambda$ with $\lambda\in\Irr(T/U)$. Each restricts to $\theta$ since $T/U$ is cyclic. Thus the constituents of $\psi|_T$ over $\theta$, counted with multiplicity, are $\chi\lambda_1,\dots,\chi\lambda_u$ for some $\lambda_i\in\Irr(T/U)$. Choose an integer $u'$ with $uu'\equiv1$ modulo $o(y)$ and let $\eta=(\lambda_1(y)\cdots\lambda_u(y))^{u'}$. This is a root of unity of $r$-power order.

Let $\sigma\in I_\ell$ fix $\rho$. Since $\chi^\sigma=\chi$ and $a_\sigma$ is trivial on $U$, the equation $\psi^\sigma=\psi a_\sigma$ implies that the lists $(\lambda_i^\sigma)_{i=1}^u$ and $(\lambda_i\,a_\sigma|_T)_{i=1}^u$ agree up to a permutation. Thus $\sigma(\eta)/\eta=a_\sigma(y)^{uu'}=a_\sigma(b)$. If $r\ne\ell$, then $I_\ell$ fixes $\eta$ and hence $a_\sigma(b)=1$.
\end{proof}

In Theorem~\ref{thm:fields-of-values-of-extensions}, we fix an element $g\in A$ and express $a_\sigma(g)$ in terms of one root of unity for all $\sigma$ that fix a suitable cyclotomic field containing $\Q(\rho)$. We use this root of unity in Section~\ref{sec:extensions-and-the-lang-steinberg-theorem} to define a linear character of a subgroup of $A$. For the proof of Theorem~\ref{thm:fields-of-values-of-extensions}, we apply Lemma~\ref{lem:linear-characters-of-the-quotient} to the virtual characters in the following condition.

\begin{condition}\label{cond:invariant-virtual-characters}
Let $N$ be a normal subgroup of a finite group $A$, let $\rho\in\Irr(N)$ and let $n$ and $d$ be positive integers. For every pair $(r,\ell)$ of primes such that $r$ divides $\gcd(n,d)$ and $\ell$ does not divide $d$, there is an $A$-invariant virtual character $\Psi$ of $N$ that vanishes on the $\ell$-singular elements of $N$ and for which $\langle\rho,\Psi\rangle$ is prime to $r$. If $\gcd(n,d)$ is even and $4$ does not divide $d$, then there is also such a virtual character for the pair $(2,2)$.
\end{condition}

\begin{theorem}\label{thm:fields-of-values-of-extensions}
Let $N$ be a normal subgroup of a finite group $A$, let $g\in A$ and let $\psi\in\Irr(A)$ be an extension of $\rho\in\Irr(N)$. Suppose that $d$ and $n$ are positive integers, that $d$ is even and that $\Q(\rho)\subseteq K=\Q(\zeta_d)$. For $\sigma\in\mathcal{G}_K=\Gal(\Qab/K)$, let $a_\sigma$ be the linear character of $A/N$ with $\psi^\sigma=\psi a_\sigma$. Suppose that Condition~\ref{cond:invariant-virtual-characters} holds for $A$, $\rho$, $n$ and $d$ and that $a_\sigma(g)^n=1$ for every $\sigma\in\mathcal{G}_K$. Then there is a root of unity $\zeta$ with $\zeta^{nd}=1$ such that every prime divisor of $o(\zeta)$ divides $n$ and
\[
 a_\sigma(g)=\sigma(\zeta)/\zeta\qquad\text{for all }\sigma\in\mathcal{G}_K .
\]
In particular, if $gN$ generates $A/N$, then $\Q(\psi)\subseteq\Q(\zeta_{nd})$.
\end{theorem}

\begin{proof}
Let $c_\sigma=a_\sigma(g)$ for $\sigma\in\mathcal{G}_K$. For $\sigma,\sigma'\in\mathcal{G}_K$, we have $\psi^{\sigma\sigma'}=(\psi a_{\sigma'})^\sigma=\psi a_\sigma a_{\sigma'}^\sigma$. Since $a_{\sigma\sigma'}$ is unique, we obtain
\begin{equation}\label{eq:product-of-galois-automorphisms}
 c_{\sigma\sigma'}=c_\sigma\,\sigma(c_{\sigma'})\qquad\text{for }\sigma,\sigma'\in\mathcal{G}_K.
\end{equation}
Let $m=\operatorname{lcm}(nd,|A|)$. Since $\psi$ has values in $\Q(\zeta_{|A|})$, the number $c_\sigma$ depends only on the action of $\sigma$ on $\mu_m$. For a prime $\ell$ dividing $m$, let $I_\ell(d)=I_\ell\cap\mathcal{G}_K$ with the group $I_\ell$ of Lemma~\ref{lem:linear-characters-of-the-quotient}. By the Chinese remainder theorem, the action of $\mathcal{G}_K$ on $\mu_m$ is the direct product of the actions of $I_\ell(d)$ on $\mu_{m_\ell}$. The group $I_\ell(d)$ acts on $\mu_{m_\ell}$ by all units modulo $m_\ell$ congruent to $1$ modulo $d_\ell$.

For each prime $r$ dividing $n$, let $c_{\sigma,r}$ be the $r$-part of $c_\sigma$. We find $\eta_r\in\mu_{n_r d_r}$ such that $c_{\sigma,r}=\sigma(\eta_r)/\eta_r$ for all $\sigma\in\mathcal{G}_K$.

If $r$ does not divide $d$, then $r$ is odd and $d_r=1$. So there is an element $\tau\in I_r(d)$ that acts on $\mu_{m_r}$ by squaring. Since $\mathcal{G}_K$ is abelian, by \eqref{eq:product-of-galois-automorphisms} we have
\[
 c_{\tau,r}\,c_{\sigma,r}^2=c_{\tau\sigma,r}=c_{\sigma\tau,r}=c_{\sigma,r}\,\sigma(c_{\tau,r})\qquad\text{for all }\sigma\in\mathcal{G}_K.
\]
Hence we can take $\eta_r=c_{\tau,r}$.

Suppose now that $r$ divides $d$. Both sides of the equality $c_{\sigma,r}=\sigma(\eta_r)/\eta_r$ satisfy \eqref{eq:product-of-galois-automorphisms}. Thus it suffices to verify it on each $I_\ell(d)$. For $\ell\ne r$, the group $I_\ell(d)$ fixes $\mu_{n_r d_r}$ pointwise. So we have $\sigma(\eta_r)/\eta_r=1$ for all $\sigma\in I_\ell(d)$ and $\eta_r\in\mu_{n_rd_r}$, and $\sigma\mapsto c_{\sigma,r}$ is a homomorphism on $I_\ell(d)$ by \eqref{eq:product-of-galois-automorphisms}. We show that this homomorphism is trivial. If $\ell$ divides $d$, then $I_\ell(d)$ induces on $\mu_m$ a group of order $m_\ell/d_\ell$. Since this is a power of $\ell$ and $\ell\ne r$, the homomorphism is trivial. If $\ell$ does not divide $d$, then we apply Lemma~\ref{lem:linear-characters-of-the-quotient} to the $r$-part $b$ of $g$ and a virtual character $\Psi$ for the pair $(r,\ell)$ as in Condition~\ref{cond:invariant-virtual-characters}. Since $r\ne\ell$, we obtain $c_{\sigma,r}=a_\sigma(b)=1$.

It remains to consider $I_r(d)$. Suppose first that $d_r\ne2$. Then the group that $I_r(d)$ induces on $\mu_m$ is cyclic by the structure of the group of units modulo a prime power. For $r=2$, we use that the units congruent to $1$ modulo $4$ form a cyclic group. Let $\tau\in I_r(d)$ induce a generator. The map $\eta\mapsto\tau(\eta)/\eta$ on $\mu_{n_r d_r}$ has kernel $\mu_{n_r d_r}\cap K$. This is $\mu_{d_r}$ because $d$ is even. Hence the image is $\mu_{n_r}$. Thus we can choose $\eta_r$ with $\tau(\eta_r)/\eta_r=c_{\tau,r}$. By \eqref{eq:product-of-galois-automorphisms}, the equality then holds on $I_r(d)$.

If $d_r=2$, then $r=2$ and $n$ is even. Let $b$ be the $2$-part of $g$. For $\sigma\in I_2(d)$, we have $c_{\sigma,2}=a_\sigma(b)$. By Condition~\ref{cond:invariant-virtual-characters} and Lemma~\ref{lem:linear-characters-of-the-quotient} with $r=\ell=2$, there is a root of unity $\eta_2$ of $2$-power order with $c_{\sigma,2}=\sigma(\eta_2)/\eta_2$ on $I_2(d)$. For an element $\sigma\in I_2(d)$ that inverts the roots of unity of $2$-power order, we obtain $\eta_2^{-2}=c_{\sigma,2}\in\mu_{n_2}$. Hence $\eta_2\in\mu_{2n_2}$.

Let $\zeta$ be the product of the $\eta_r$ over the prime divisors $r$ of $n$. Then $\zeta\in\mu_{nd}$, every prime divisor of $o(\zeta)$ divides $n$, and $\sigma(\zeta)/\zeta=\prod_{r\mid n}c_{\sigma,r}=c_\sigma$. If $gN$ generates $A/N$ and $\sigma\in\mathcal{G}$ fixes $\zeta_{nd}$, then $\sigma$ lies in $\mathcal{G}_K$ and fixes $\zeta$. Hence $a_\sigma(g)=1$ and therefore $a_\sigma=1$, which gives $\psi^\sigma=\psi$.
\end{proof}

\subsection{Virtual characters of groups of Lie type}
In the rest of this section, $\mathbf{G}$ is simple and simply connected over $\overline{\mathbb{F}}_p$, $F$ is a Steinberg endomorphism of $\mathbf{G}$, and $G=\mathbf{G}^F$ is quasisimple. We use the notation of Section~\ref{sec:lusztig-induction-and-the-semisimple-element} for the dual pair $(\mathbf{G}^*,F^*)$ and for rational Lusztig series. By Lemma~\ref{lem:lifts-of-automorphisms}(ii), every automorphism $a$ of $G$ has a lift $\tau$ that is a bijective morphism of $\mathbf{G}$, and in this section we consider only such lifts. By Lemma~\ref{lem:deligne-lusztig-characters}(ii), we have
\begin{equation}\label{eq:action-on-deligne-lusztig-characters}
 R_{\mathbf{T}}^{\mathbf{G}}(\vartheta)\circ a^{-1}=R_{\tau(\mathbf{T})}^{\mathbf{G}}(\vartheta\circ \tau^{-1})
\end{equation}
for every $F$-stable maximal torus $\mathbf{T}$ of $\mathbf{G}$ and every $\vartheta\in\Irr(\mathbf{T}^F)$.

In Lemmas~\ref{lem:good-primes} and \ref{lem:components-of-type-a}, we construct virtual characters of $G$ as in Condition~\ref{cond:invariant-virtual-characters}. They are invariant under $\Aut(G)_\rho$ and hence under every finite group $A$ in which $G$ is normal and $\rho$ is invariant. The bad primes for each type of $\mathbf{G}$ are listed in \cite[Table~14.1]{MalleTesterman}. All other primes are good.

\begin{lemma}\label{lem:good-primes}
Let $\mathbf{G}$ be a simple simply connected algebraic group over $\overline{\mathbb{F}}_p$ with a Frobenius endomorphism $F$ such that $G=\mathbf{G}^F$ is quasisimple. For the pair $(\mathbf{G}^*,F^*)$ dual to $(\mathbf{G},F)$, let $s\in\mathbf{G}^{*F^*}$ be semisimple and let $\rho$ belong to the rational Lusztig series $\mathcal{E}(G,s)$. Let $d$ be a positive integer that is divisible by every bad prime for $\mathbf{G}$ and by every prime divisor of $p\,o(s)\,|\Zent(\mathbf{G})|$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every prime divisor of the conductor $c(\rho)$ divides $d$.
\item For each prime $\ell$ that does not divide $d$, there is an $\Aut(G)_\rho$-invariant virtual character $\Psi$ of $G$ that vanishes on the $\ell$-singular elements of $G$ and satisfies $\langle\rho,\Psi\rangle=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $\ell$ be a prime that does not divide $d$. Then $\ell$ is good for $\mathbf{G}$ and divides none of $p$, $o(s)$ and $|\Zent(\mathbf{G})|$. Let $\mathcal{B}$ be the union of the series $\mathcal{E}(G,s')$ for all semisimple elements $s'\in\mathbf{G}^{*F^*}$ of order prime to $\ell$. Geck and Hiss \cite[Theorem~5.1]{GeckHiss1991} proved the following result for groups with connected centre, and Geck \cite[Theorem~A]{Geck1993} extended it to groups with a finite centre of order prime to $\ell$. By \cite[p.~199 and Theorem~14.4]{CabanesEnguehard}, the restrictions of the characters in $\mathcal{B}$ to the set of $\ell$-regular elements of $G$ are pairwise distinct and form a basis of the space of class functions on this set, and the restriction of every irreducible character of $G$ is a linear combination of them with integral coefficients.

By \cite[Corollary~2.5.14]{GeckMalle}, the elements of $\mathcal{B}$ are the constituents of the virtual characters $R_{\mathbf{T}}^{\mathbf{G}}(\vartheta)$ for which the order of $\vartheta$ is prime to $\ell$. Hence $\Aut(G)$ and the group $I_\ell$ of Lemma~\ref{lem:linear-characters-of-the-quotient} permute $\mathcal{B}$ by \eqref{eq:action-on-deligne-lusztig-characters} and Lemma~\ref{lem:deligne-lusztig-characters}(i). If $\sigma\in I_\ell$, then $\rho$ and $\rho^\sigma$ are elements of $\mathcal{B}$ that agree on the $\ell$-regular elements, and so $\rho^\sigma=\rho$. Let $a=c(\rho)$. By the Chinese remainder theorem, the fixed field of $I_\ell$ in $\Q(\zeta_a)$ is $\Q(\zeta_{a_{\ell'}})$. It contains $\Q(\rho)$, and hence $\ell$ does not divide $a$.

(ii) Let $\ell$ and $\mathcal{B}$ be as in the proof of (i). There is exactly one class function $\Psi$ of $G$ that vanishes on the $\ell$-singular elements and satisfies $\langle\rho,\Psi\rangle=1$ and $\langle\chi,\Psi\rangle=0$ for all other $\chi\in\mathcal{B}$. It is invariant under $\Aut(G)_\rho$, because this group permutes $\mathcal{B}$ and fixes $\rho$. Let $\chi\in\Irr(G)$. Since $\Psi$ vanishes on the $\ell$-singular elements, $\langle\chi,\Psi\rangle$ is the coefficient of $\rho$ in the linear combination of elements of $\mathcal{B}$ that agrees with $\chi$ on the $\ell$-regular elements. So $\langle\chi,\Psi\rangle$ is an integer, and $\Psi$ is a virtual character.
\end{proof}

For bad primes and for the Suzuki and Ree groups, we use the sums of Deligne--Lusztig characters in the following lemma.

\begin{lemma}\label{lem:sums-of-deligne-lusztig-characters}
Let $\mathbf{G}$ be a simple simply connected algebraic group over $\overline{\mathbb{F}}_p$ with a Steinberg endomorphism $F$ such that $G=\mathbf{G}^F$ is quasisimple, let $\ell\ne p$ be a prime, let $\mathbf{T}$ be an $F$-stable maximal torus of $\mathbf{G}$ and let $T=\mathbf{T}^F$. For $\theta\in\Irr(T)$ of order prime to $\ell$, let $\eta$ run over the elements of $\Irr(T)$ whose order is a power of $\ell$, and let
\[
 \Psi_{\mathbf{T},\ell}(\theta)=\sum_\eta R_{\mathbf{T}}^{\mathbf{G}}(\theta\eta).
\]
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The virtual character $\Psi_{\mathbf{T},\ell}(\theta)$ vanishes on all $\ell$-singular elements of $G$. It is invariant under every automorphism of $G$ that fixes $R_{\mathbf{T}}^{\mathbf{G}}(\theta)$.
\item Let $(\mathbf{G}^*,F^*)$ be dual to $(\mathbf{G},F)$. If $s\in\mathbf{G}^{*F^*}$ is semisimple of order prime to $\ell$ and $\rho$ belongs to the rational Lusztig series $\mathcal{E}(G,s)$, then $\langle\rho,\Psi_{\mathbf{T},\ell}(\theta)\rangle=\langle\rho,R_{\mathbf{T}}^{\mathbf{G}}(\theta)\rangle$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $f_\ell$ be the class function on $G$ with the value $|T|_\ell$ at the $\ell$-regular elements and the value $0$ at the other elements. The sum of the characters $\eta$ is $f_\ell|_T$. Since $\ell\ne p$, the value of $f_\ell$ at an element depends only on the $p'$-part of the element. So by \cite[Proposition~3.3.16]{GeckMalle}, we have $\Psi_{\mathbf{T},\ell}(\theta)=R_{\mathbf{T}}^{\mathbf{G}}(\theta f_\ell|_T)=R_{\mathbf{T}}^{\mathbf{G}}(\theta)f_\ell$. This proves (i), since every automorphism of $G$ fixes $f_\ell$.

(ii) If $\eta\ne1$, then $\ell$ divides the order of $\theta\eta$. By \cite[Corollary~2.5.14]{GeckMalle}, the constituents of $R_{\mathbf{T}}^{\mathbf{G}}(\theta\eta)$ then belong to the rational Lusztig series of an element whose order is divisible by $\ell$, and $\rho$ is not one of them.
\end{proof}

We use part~(i) of the following lemma for elements $s$ of order $2$ or $3$. In our applications of part~(ii), we have $o(s)=3$ and $\ell=2$. Since $2$ is then a bad prime for $\mathbf{G}$, Lemma~\ref{lem:good-primes}(ii) does not apply.

\begin{lemma}\label{lem:components-of-type-a}
Let $\mathbf{G}$ be a simple simply connected algebraic group over $\overline{\mathbb{F}}_p$ with a Steinberg endomorphism $F$ such that $G=\mathbf{G}^F$ is quasisimple, let $(\mathbf{G}^*,F^*)$ be dual to $(\mathbf{G},F)$ and suppose that $-1$ belongs to the Weyl group of $\mathbf{G}$. Suppose further that $s\in\mathbf{G}^{*F^*}$ is a semisimple element of order $2$ or $3$, that $\Cent_{\mathbf{G}^*}(s)$ is connected and that all its simple components have type $\mathsf{A}$. Let $\rho$ belong to the rational Lusztig series $\mathcal{E}(G,s)$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The character $\rho$ is rational.
\item If $\Cent_{\mathbf{G}^*}(s)$ has exactly one simple component and this component has type $\mathsf{A}_2$, then for every prime $\ell$ that does not divide $p\,o(s)$ there is an $\Aut(G)_\rho$-invariant virtual character $\Psi$ of $G$ that vanishes on all $\ell$-singular elements and satisfies $\langle\rho,\Psi\rangle=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\mathbf{H}=\Cent_{\mathbf{G}^*}(s)$, let $W(s)$ be the Weyl group of $\mathbf{H}$ with respect to a maximally split torus of $\mathbf{H}$ and let $\sigma_0$ be the automorphism of $W(s)$ induced by $F^*$. The $F^*$-stable maximal tori of $\mathbf{G}^*$ that contain $s$ are the $F^*$-stable maximal tori of $\mathbf{H}$. By \cite[Remark~2.3.21]{GeckMalle}, their classes under $\mathbf{H}^{F^*}$ correspond to the $\sigma_0$-conjugacy classes $\{xw\sigma_0(x)^{-1}:x\in W(s)\}$ of $W(s)$. For $w\in W(s)$, let $R_w=R_{\mathbf{T}^*}^{\mathbf{G}}(s)$, where $\mathbf{T}^*$ belongs to the class of $w$.

Let $w$ run over representatives of the $\sigma_0$-conjugacy classes of $W(s)$. Since $\mathbf{H}$ is connected, by Jordan decomposition \cite[Theorem~2.6.22]{GeckMalle} there is a bijection from $\mathcal{E}(G,s)$ onto the unipotent characters of $\mathbf{H}^{F^*}$. The linear extension of this bijection sends $R_w$ to $R_{\mathbf{T}^*}^{\mathbf{H}}(1)$ up to a common sign. Thus by \cite[Example~2.3.22(a)]{GeckMalle}, the $R_w$ are pairwise orthogonal, and
\[
 \langle R_w,R_w\rangle=|\{x\in W(s):xw=w\sigma_0(x)\}|.
\]

We show that the $R_w$ form a basis of the space of class functions spanned by $\mathcal{E}(G,s)$. They are linearly independent because they are orthogonal and not $0$. By \cite[Theorem~2.4.1]{GeckMalle}, the multiplicities of the unipotent characters of $\mathbf{H}^{F^*}$ in the virtual characters $R_{\mathbf{T}^*}^{\mathbf{H}}(1)$ depend only on $W(s)$ and $\sigma_0$. So for the rest of this paragraph, we may replace $\mathbf{H}$ by its adjoint quotient. This quotient has connected centre, and its Weyl group is a direct product of Weyl groups of type $\mathsf{A}$. Hence its unipotent characters are linear combinations of the corresponding virtual characters $R_{\mathbf{T}^*}^{\mathbf{H}}(1)$ by \cite[Example~2.4.18 and Remark~2.4.31]{GeckMalle}.

(i) Let $R_{\mathbf{T}}^{\mathbf{G}}(\theta)$ be one of the $R_w$. As $-1$ belongs to the Weyl group of $\mathbf{G}$, by Lemma~\ref{lem:deligne-lusztig-characters}(iii) with $\tau=1$ and $k=-1$ we have $R_{\mathbf{T}}^{\mathbf{G}}(\theta^{-1})=R_{\mathbf{T}}^{\mathbf{G}}(\theta)$. Since $o(\theta)=o(s)\le3$ by \cite[Corollary~2.5.14]{GeckMalle}, every Galois conjugate of $\theta$ is $\theta$ or $\theta^{-1}$. Hence all $R_w$ are rational by Lemma~\ref{lem:deligne-lusztig-characters}(i). The coefficients of $\rho$ in the orthogonal basis of the $R_w$ are the rational numbers $\langle\rho,R_w\rangle/\langle R_w,R_w\rangle$. So $\rho$ is rational.

(ii) Since $W(s)\cong\mathfrak{S}_3$, the automorphism $\sigma_0$ is conjugation by some $v\in W(s)$. As $xw\sigma_0(x)^{-1}v=xwvx^{-1}$, the elements $wv$ run over representatives of the three conjugacy classes, and $\langle R_w,R_w\rangle=|\Cent_{W(s)}(wv)|$. These orders are $6$, $2$ and $3$. Since the $R_w$ form a basis, $\mathcal{E}(G,s)$ has three elements. Let $R_{\mathbf{T}}^{\mathbf{G}}(\theta)$ be the unique $R_w$ with $\langle R_w,R_w\rangle=3$. The multiplicities of the three characters in $R_{\mathbf{T}}^{\mathbf{G}}(\theta)$ are integers, and the sum of their squares is $3$. Thus each multiplicity is $1$ or $-1$.

Let $a\in\Aut(G)_\rho$. By \eqref{eq:action-on-deligne-lusztig-characters}, the virtual character $R_{\mathbf{T}}^{\mathbf{G}}(\theta)\circ a^{-1}$ is a Deligne--Lusztig character with constituent $\rho$. Since $\rho$ belongs to only one rational Lusztig series, this virtual character is one of the $R_w$. Its scalar product with itself is $3$, and hence it is equal to $R_{\mathbf{T}}^{\mathbf{G}}(\theta)$. The order of $\theta$ is $o(s)$, and $\ell$ does not divide $p\,o(s)$. So by Lemma~\ref{lem:sums-of-deligne-lusztig-characters}, we can take $\Psi=\Psi_{\mathbf{T},\ell}(\theta)$ or $\Psi=-\Psi_{\mathbf{T},\ell}(\theta)$.
\end{proof}

\subsection{Galois conjugates of irreducible characters}
In the rest of this section, $F$ is a Frobenius endomorphism. The group $\operatorname{Outdiag}(G)$ of Section~\ref{sec:lusztig-induction-and-the-semisimple-element} is an abelian normal subgroup of $\Out(G)$ by \eqref{eq:automorphism-group}. For $\chi\in\Irr(G)$ and $t\in\Out(G)$, let $\chi^t=\chi^a$, where $a\in\Aut(G)$ has the image $t$. This is a right action, and it commutes with the action of $\mathcal{G}$. For a subgroup $D$ of $\Out(G)$, let $D_\chi$ be the stabiliser of $\chi$ in $D$. We use regular embeddings $\mathbf{G}\subseteq\widetilde{\mathbf{G}}$ \cite[Definition~1.7.1]{GeckMalle} and write $\widetilde{G}=\widetilde{\mathbf{G}}^F$.

\begin{proposition}\label{prop:galois-conjugates}
Let $\mathbf{G}$ be a simple simply connected algebraic group over $\overline{\mathbb{F}}_p$ with a Frobenius endomorphism $F$ such that $G=\mathbf{G}^F$ is quasisimple. For the pair $(\mathbf{G}^*,F^*)$ dual to $(\mathbf{G},F)$, let $s\in\mathbf{G}^{*F^*}$ be semisimple, let $\rho$ belong to the rational Lusztig series $\mathcal{E}(G,s)$ and let $D=\operatorname{Outdiag}(G)$. Suppose that $e$ is a positive integer divisible by $o(s)$, by $3$ if $\mathbf{G}$ has type $\mathsf{G}_2$ or $\mathsf{E}_6$, by $12$ if $\mathbf{G}$ has type $\mathsf{F}_4$ or $\mathsf{E}_7$, and by $60$ if $\mathbf{G}$ has type $\mathsf{E}_8$. Suppose also that $\sqrt{p}\in\Q(\zeta_e)$ if $\mathbf{G}$ has type $\mathsf{E}_7$ or $\mathsf{E}_8$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $\sigma\in\mathcal{G}_{\Q(\zeta_e)}=\Gal(\Qab/\Q(\zeta_e))$, there is an element $t\in D$ such that $\rho^\sigma=\rho^t$. In particular, $\Q(\rho)\subseteq\Q(\zeta_e)$ if $D_\rho=D$.
\item Suppose that $G$ has an automorphism $\alpha$ such that $\rho^\alpha$ lies in the $D$-orbit of a Galois conjugate of $\rho$ and the image of $\alpha$ in $\Out(G)$ has trivial centraliser in $D$. Then $\Q(\rho)\subseteq\Q(\zeta_e)$.
\end{enumerate}
The conditions on $e$ are satisfied for $e=\operatorname{lcm}(12,p)$ in type $\mathsf{E}_7$ if $p$ is odd, for $e=24$ in type $\mathsf{E}_7$ if $p=2$ and for $e=\operatorname{lcm}(120,p)$ in type $\mathsf{E}_8$, provided that $o(s)$ divides $e$.
\end{proposition}

\begin{proof}
For the last assertion, we note that $4p$ divides each of the three values of $e$. We have $\sqrt{2}=\zeta_8+\zeta_8^{-1}$. For odd $p$, the quadratic Gauss sum lies in $\Q(\zeta_p)$ and has square $(-1)^{(p-1)/2}p$. Hence $\sqrt{p}\in\Q(\zeta_{4p})\subseteq\Q(\zeta_e)$ for every $p$.

By \cite[Definition~6.5]{SchaefferFryTaylorVinroot2025}, there is a regular embedding $\mathbf{G}\subseteq\widetilde{\mathbf{G}}$ to which $F$ extends as a Frobenius endomorphism. We fix such an embedding and let $\widetilde{G}=\widetilde{\mathbf{G}}^F$. Let $i^*\colon\widetilde{\mathbf{G}}^*\to\mathbf{G}^*$ be the dual homomorphism. By \cite[Lemma~1.7.12]{GeckMalle}, its kernel is a central torus, and it maps $\widetilde{\mathbf{G}}^{*F^*}$ onto $\mathbf{G}^{*F^*}$. So there is an element $\widetilde{s}\in\widetilde{\mathbf{G}}^{*F^*}$ with $i^*(\widetilde{s})=s$. The unipotent part of $\widetilde{s}$ lies in the kernel of $i^*$ and is trivial, because this kernel is a torus. So $\widetilde{s}$ is semisimple. By \cite[Proposition~2.6.16]{GeckMalle}, there is a character $\widetilde{\rho}\in\mathcal{E}(\widetilde{G},\widetilde{s})$ over $\rho$.

Let $\mathbf{H}=\Cent_{\widetilde{\mathbf{G}}^*}(\widetilde{s})$. As the centre of $\widetilde{\mathbf{G}}$ is connected, $\mathbf{H}$ is connected by \cite[Remark~2.6.3]{GeckMalle}. Since $F$ is a Frobenius endomorphism of $\widetilde{\mathbf{G}}$, it follows from \cite[Proposition~1.4.28(ii)]{GeckMalle} that $F^*$ is a Frobenius endomorphism of $\widetilde{\mathbf{G}}^*$. By \cite[Remark~1.4.3]{GeckMalle}, the restriction of $F^*$ to $\mathbf{H}$ is also a Frobenius endomorphism.

\proofstep{Let $\mathbf{G}\subseteq\widetilde{\mathbf{G}}$ be a regular embedding to which $F$ extends as a Frobenius endomorphism. Suppose that $\widetilde{s}\in\widetilde{\mathbf{G}}^{*F^*}$ maps to $s$ under the dual homomorphism. Then the unipotent characters of $\mathbf{H}^{F^*}=\Cent_{\widetilde{\mathbf{G}}^*}(\widetilde{s})^{F^*}$ have values in $\Q(\zeta_e)$.}
By \cite[Remark~4.2.1]{GeckMalle}, the values of a unipotent character of $\mathbf{H}^{F^*}$ are products of values of unipotent characters of groups $\mathbf{K}^{F'}$, where $\mathbf{K}$ is a simple factor of the adjoint quotient of $\mathbf{H}$ and $F'$ is the least positive power of $F^*$ that stabilises $\mathbf{K}$. Since $F^*$ is a Frobenius endomorphism of $\mathbf{H}$, the restriction of $F'$ to $\mathbf{K}$ is a Frobenius endomorphism for a power $q$ of $p$ by \cite[Proposition~1.4.28(ii)]{GeckMalle}. By \cite[Table~1 and Proposition~5.6]{Geck2003}, the unipotent characters of $\mathbf{K}^{F'}$ are rational in the classical types and in type ${}^3\mathsf{D}_4$. For $\mathsf{G}_2$ and $\mathsf{E}_6$, their values lie in $\Q(\zeta_3)$, and for $\mathsf{F}_4$ they lie in $\Q(\zeta_{12})$. In types $\mathsf{E}_7$ and $\mathsf{E}_8$, their values belong to $\Q(\zeta_{12},\sqrt{q})$ and $\Q(\zeta_{60},\sqrt{q})$, respectively.

By \cite[proof of Lemma~2.6.20]{GeckMalle}, the homomorphism $i^*$ maps $\mathbf{H}$ onto $\Cent_{\mathbf{G}^*}(s)^\circ$ with central kernel. Since $\mathbf{G}^*$ is simple and adjoint, we can apply Lemma~\ref{lem:extended-dynkin-diagram}(i), where we take the stabiliser of $s$ in the Weyl group for $\Gamma$. Thus the Dynkin diagram of $\mathbf{K}$ is a connected subdiagram of the extended Dynkin diagram of $\mathbf{G}^*$. Hence if $\mathbf{K}$ has exceptional type, then the types of $\mathbf{K}$ and $\mathbf{G}$ coincide or are $\mathsf{E}_m$ and $\mathsf{E}_r$ with $m<r$. Since $\sqrt{q}\in\Q(\sqrt{p})$, the values of the unipotent characters of $\mathbf{K}^{F'}$ lie in $\Q(\zeta_e)$ by the choice of $e$.

\proofstep{With the regular embedding $\mathbf{G}\subseteq\widetilde{\mathbf{G}}$ and the element $\widetilde{s}$ of Step~1, let $\widetilde{G}=\widetilde{\mathbf{G}}^F$ and let $\widetilde{\rho}\in\mathcal{E}(\widetilde{G},\widetilde{s})$ lie over $\rho$. For every $\sigma\in\mathcal{G}_{\Q(\zeta_e)}$, the character $\widetilde{\rho}^{\,\sigma}$ is the product of $\widetilde{\rho}$ and a linear character of $\widetilde{G}$.}
Let $\sigma\in\mathcal{G}_{\Q(\zeta_e)}$ and let $k$ be a positive integer such that $\sigma$ raises every root of unity of order dividing $e\,o(\widetilde{s})$ to the $k$th power. Then $e$ divides $k-1$, and so does $o(s)$. Hence $z=\widetilde{s}^{\,k-1}$ lies in the kernel of $i^*$ and is central, and $\widetilde{s}^{\,k}=\widetilde{s}z$. Let $\widehat{z}$ be the linear character of $\widetilde{G}$ that corresponds to $z$ by \cite[Proposition~2.5.20]{GeckMalle}.

For groups with connected centre, Digne and Michel \cite[Theorem~7.1(iii)]{DigneMichel1990} proved that Jordan decomposition is compatible with multiplication by the linear characters corresponding to central elements of the dual group, and Srinivasan and Vinroot \cite[Theorem~5.1]{SrinivasanVinroot2020} proved that it commutes with Galois conjugation. All centralisers of semisimple elements of $\widetilde{\mathbf{G}}^*$ are connected. So by \cite[Theorem~1.1]{SchaefferFryTaylorVinroot2025}, there are bijections $J_{\widetilde{s}_1}$ from $\mathcal{E}(\widetilde{G},\widetilde{s}_1)$ onto the set of unipotent characters of $\Cent_{\widetilde{\mathbf{G}}^*}(\widetilde{s}_1)^{F^*}$ for all semisimple elements $\widetilde{s}_1\in\widetilde{\mathbf{G}}^{*F^*}$, and by \cite[Theorem~2.1(3) and Lemma~6.4]{SchaefferFryTaylorVinroot2025} they satisfy $J_{\widetilde{s}z}(\chi\widehat{z})=J_{\widetilde{s}}(\chi)$ and $J_{\widetilde{s}^{\,k}}(\chi^\sigma)=J_{\widetilde{s}}(\chi)^\sigma$ for all $\chi\in\mathcal{E}(\widetilde{G},\widetilde{s})$. By Step~1, the character $J_{\widetilde{s}}(\widetilde{\rho})$ is fixed by $\sigma$. Hence
\[
 J_{\widetilde{s}z}(\widetilde{\rho}^{\,\sigma})=J_{\widetilde{s}}(\widetilde{\rho})^\sigma=J_{\widetilde{s}}(\widetilde{\rho})=J_{\widetilde{s}z}(\widetilde{\rho}\,\widehat{z})
\]
and therefore
\begin{equation}\label{eq:galois-conjugate-and-linear-character}
 \widetilde{\rho}^{\,\sigma}=\widetilde{\rho}\,\widehat{z}.
\end{equation}

\proofstep{For every $\sigma\in\mathcal{G}_{\Q(\zeta_e)}$, the character $\rho^\sigma$ lies in the $D$-orbit of $\rho$.}
Let $\sigma\in\mathcal{G}_{\Q(\zeta_e)}$. Since $G$ is perfect, $\widehat{z}$ is trivial on $G$, and by \eqref{eq:galois-conjugate-and-linear-character} the character $\rho^\sigma$ is a constituent of $\widetilde{\rho}|_G$. By \cite[Remark~1.7.6(a)]{GeckMalle}, the group $\widetilde{G}$ induces $\operatorname{Inndiag}(G)$ on $G$. So by Clifford's theorem, the constituents of $\widetilde{\rho}|_G$ form the $D$-orbit of $\rho$, and $\rho^\sigma=\rho^t$ for some $t\in D$. This proves (i).

\proofstep{Under the hypotheses of (ii), every element of $\mathcal{G}_{\Q(\zeta_e)}$ fixes $\rho$.}
Let $A=\Out(G)\times\mathcal{G}$ and let $\overline{\alpha}$ be the image of $\alpha$ in $\Out(G)$. By hypothesis, there is an element $\tau\in\mathcal{G}$ such that $b=(\overline{\alpha},\tau^{-1})$ maps $\rho$ into its $D$-orbit. If $x\in A$ and $t\in D$ satisfy $\rho^x=\rho^t$, then $xt^{-1}\in A_\rho$. Thus by Step~3, the abelian group $B_1=\langle b,\mathcal{G}_{\Q(\zeta_e)}\rangle$ lies in $A_\rho D=DA_\rho$. Since $\Cent_D(b)=1$, a conjugate of $B_1$ under $D$ lies in $A_\rho$ by Lemma~\ref{lem:nilpotent-subgroup}. As $\mathcal{G}_{\Q(\zeta_e)}$ centralises $D$, it fixes $\rho$.
\end{proof}

\section{Extensions and the Lang--Steinberg theorem}\label{sec:extensions-and-the-lang-steinberg-theorem}

In this section, we prove a criterion for the relation $\succeq$ that we apply in Sections~\ref{sec:groups-of-types-b-c-and-d} to~\ref{sec:groups-of-types-e-six-and-e-seven}. We use the notation $\mathcal{G}$, $\mathcal{G}_K$ and $\mu_n$ of Sections~\ref{sec:reduction-to-simple-groups} and~\ref{sec:fields-of-values-of-extensions}. Let $\mathbf{G}$ be a simple simply connected algebraic group over $\overline{\mathbb{F}}_p$, let $F$ be a Steinberg endomorphism of $\mathbf{G}$ and suppose that $G=\mathbf{G}^F$ is quasisimple. For $B\le\Aut(G)$, we regard $G$ and $B$ as subgroups of $G\rtimes B$ and write $xb$ for $(x,b)$. Let $B_0$ be as in Lemma~\ref{lem:lifts-of-automorphisms}. By Lemma~\ref{lem:lifts-of-automorphisms}(iii),(iv), every subgroup $V$ of $B$ that contains $B_0$ is normal in $B$, and $B/V$ is cyclic. By Section~\ref{sec:reduction-to-simple-groups}, the map $y\mapsto(y^{-1},\operatorname{Int}(y))$ is a homomorphism from $\operatorname{Int}^{-1}(B)$ to $G\rtimes B$ whose image centralises $G$.

In the proof of Theorem~\ref{thm:extensions-and-the-lang-steinberg-theorem}, we first extend $\rho\in\Irr(G)$ to a character $\chi$ of $G\rtimes B$. This extension need not satisfy the condition on the fields of values in Definition~\ref{def:relation-between-character-triples}. We therefore use the Lang--Steinberg theorem to construct a subgroup $H$ of $G\rtimes B$ and a linear character $\lambda$ of $H$ such that $\chi(xh)\overline{\lambda(h)}$ belongs to $\Q(\lambda|_{G\cap H})$ for all $x\in G$ and $h\in H$. These numbers are the values of the character $\xi$ in this definition.

\begin{theorem}\label{thm:extensions-and-the-lang-steinberg-theorem}
Let $\mathbf{G}$ be a simple simply connected algebraic group over $\overline{\mathbb{F}}_p$ with a Steinberg endomorphism $F$ such that $G=\mathbf{G}^F$ is quasisimple, let $\rho\in\Irr(G)$ and let $B$ be a subgroup of $\Aut(G)$ such that $M=\operatorname{Int}^{-1}(B)$ is a proper subgroup of $G$. With $B_0$, $F_B$ and $\mathbf{J}=(\mathbf{G}^{B_0})^\circ$ as in Lemma~\ref{lem:lifts-of-automorphisms}, let $V$ be a group with $B_0\le V\le B$, let $m=|B:V|$ and let $d$ be a positive integer. Suppose that the following conditions hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The group $\mathbf{J}\cap \Cent_G(B)$ contains an element $u$ of order $d$ with $\langle u\rangle\cap M=1$.
\item The character $\rho$ has a $B$-invariant extension $\psi$ to $G\rtimes V$.
\end{enumerate}
Let $\omega$ be the linear character of $M$ with $\psi(y^{-1},\operatorname{Int}(y))=\rho(1)\overline{\omega(y)}$ for all $y\in M$, let $K=\Q(\omega,\zeta_d)$ and let $e=\operatorname{lcm}(2,d,o(\omega))$, where $o(\omega)$ is the order of $\omega$. Suppose also that the following conditions hold.
\begin{enumerate}[label=\textup{(\alph*)},resume]
\item The character $\psi$ has values in $K$, and $m$ is prime to $e/d$.
\item Condition~\ref{cond:invariant-virtual-characters} holds for $G\rtimes B$, $\rho$, $m$ and $e$.
\end{enumerate}
Then the relation $\succeq$ of Definition~\ref{def:relation-between-character-triples} holds for $\rho$ with respect to $\operatorname{Inn}(G)B$.
\end{theorem}

For $y\in M$, we have $\operatorname{Int}(y)\in B_0\le V$ by Lemma~\ref{lem:lifts-of-automorphisms}(iii). The linear character $\omega$ exists by Schur's lemma, because $\psi|_G=\rho$ is irreducible and the elements $(y^{-1},\operatorname{Int}(y))$ centralise $G$. We have $K=\Q(\zeta_e)$.

\begin{proof}
Let $n=|B:B_0|$ and let $g=F_B|_G$. By Lemma~\ref{lem:lifts-of-automorphisms}(iv), the image of $g$ generates $B/B_0$. Hence $gV$ generates $B/V$. Thus $m$ divides $n$, and $g^m\in V$. Since $\rho=\psi|_G$, the group $B$ fixes $\rho$, and by (c) we have $\Q(\rho)\subseteq K$.

\proofstep{The character $\psi$ has an extension $\chi$ to $A=G\rtimes B$. For $\sigma\in\mathcal{G}_K=\Gal(\Qab/K)$, let $a_\sigma$ be the linear character of $A/G$ with $\chi^\sigma=\chi a_\sigma$. There is an $md$th root of unity $\varepsilon$ such that $a_\sigma(g)=\sigma(\varepsilon)/\varepsilon$ for $g=F_B|_G$ and every $\sigma\in\mathcal{G}_K$.}
More precisely, we show that there are a root of unity $\varepsilon\in\mu_{md}$ and an integer $k$ with $\varepsilon^n=\zeta_d^k$ and
\begin{equation}\label{eq:value-of-the-linear-character}
 a_\sigma(g)=\sigma(\varepsilon)/\varepsilon\qquad\text{for all }\sigma\in\mathcal{G}_K.
\end{equation}

Since $\psi$ is $B$-invariant and $B/V$ is cyclic, $\psi$ has an extension $\chi$ to $A$. Let $\sigma\in\mathcal{G}_K$. By (c), both $\chi$ and $\chi^\sigma$ are extensions of $\psi$. Hence $a_\sigma$ is trivial on $G\rtimes V$ by Gallagher's theorem, and $a_\sigma(g)^m=1$. The number $e$ is even, and $\Q(\rho)\subseteq K=\Q(\zeta_e)$. By (d), we can therefore apply Theorem~\ref{thm:fields-of-values-of-extensions} to the extension $\chi$ of $\rho$, the element $g$ and the integers $m$ and $e$ in place of $n$ and $d$. We obtain a root of unity $\varepsilon$ that satisfies \eqref{eq:value-of-the-linear-character} and has $\varepsilon^m\in\mu_e$. Every prime divisor of $o(\varepsilon)$ divides $m$. Since $m$ is prime to $e/d$ and the order of $\varepsilon^m$ divides $e$, this order also divides $d$. Hence $\varepsilon\in\mu_{md}$, and $\varepsilon^n\in\mu_d$ because $m$ divides $n$.

\proofstep{There is a proper subgroup $H$ of $A=G\rtimes B$ such that $A=GH$, $\Cent_A(G)\le H$ and $G\cap H$ is conjugate to $M\times\langle u\rangle$ in $\mathbf{G}$.}
By Lemma~\ref{lem:lifts-of-automorphisms}(iii), conjugation by each element of $M$ on $\mathbf{G}$ belongs to $B_0$. Hence $M$ centralises $\mathbf{J}$. By Lemma~\ref{lem:lifts-of-automorphisms}(v) and the Lang--Steinberg theorem \cite[Theorem~1.4.8]{GeckMalle}, there is an element $c\in\mathbf{J}$ with $F(c)=cu^{-k}$ for the integer $k$ of Step~1. Let $u_1=cuc^{-1}$ and $t=cF_B(c)^{-1}$. Both lie in $\mathbf{J}$ since $F_B$ stabilises $\mathbf{J}$. As $F$ and $F_B$ commute and fix $u$, we have
\[
 F(u_1)=u_1,\qquad F(t)=cu^{-k}(F_B(c)u^{-k})^{-1}=t .
\]
Thus $u_1,t\in G$. Since $c$ centralises $M$, by condition (a) we have the direct product $P=M\times\langle u_1\rangle=c(M\times\langle u\rangle)c^{-1}$. If $P=G$, then $u_1=1$ because $G$ is perfect. This implies $M=G$, a contradiction.

The group $B$ normalises $M$ and $B_0$, and $B_0$ fixes $u_1$. Let $L=P\rtimes B_0$ and $h_1=tg\in A$. Since $t$ centralises $M$ and $B_0$, conjugation by $h_1$ on both groups agrees with conjugation by $g$. Moreover, $h_1u_1h_1^{-1}=tF_B(u_1)t^{-1}=u_1$. Thus $h_1$ normalises $L$. By Lemma~\ref{lem:lifts-of-automorphisms}(iv), the element $F_B^nF^{-1}$ belongs to $B_0$ and hence fixes $F(c)\in\mathbf{J}$. Therefore $F_B^n(c)=F(c)$. Since $g^n\in B_0$, we obtain
\[
 h_1^n=\Bigl(\prod_{i=0}^{n-1}F_B^i(t)\Bigr)g^n=cF_B^n(c)^{-1}g^n=u_1^kg^n\in L .
\]

Let $H=L\langle h_1\rangle$. We have $A=GH$ because $H$ maps onto $B$ under the projection $A\to B$. Since $h_1^n\in L$ and $gB_0$ has order $n$, the induced homomorphism $H/L\to B/B_0$ is an isomorphism. Thus $G\cap H=G\cap L=P$ and $H\ne A$. The elements $y^{-1}\operatorname{Int}(y)$ with $y\in M$ form $\Cent_A(G)$ and lie in $L$.

\proofstep{The relation $\succeq$ holds for $\rho$ with respect to $\operatorname{Inn}(G)B$.}
The group $B$ fixes $\omega$ by the definition of $\omega$ and the $B$-invariance of $\psi$. Since $B_0$ and $h_1$ centralise $u_1$ and since $h_1$ acts on $M$ as $g$ does, the formula
\[
 \lambda_0(yu_1^ib)=\omega(y)\zeta_d^i\qquad (y\in M,\ i\in\Z,\ b\in B_0)
\]
defines an $h_1$-invariant linear character of $L$. By Step~2, we have $h_1^n=u_1^kg^n$ with $g^n\in B_0$. Thus $\lambda_0(h_1^n)=\zeta_d^k$, and $\zeta_d^k=\varepsilon^n$ by Step~1. Since $h_1L$ generates $H/L$ and has order $n$, the character $\lambda_0$ extends to a linear character $\lambda$ of $H$ with $\lambda(h_1)=\varepsilon$. For $\alpha=\lambda|_P$, we have $\Q(\alpha)=\Q(\omega,\zeta_d)=K$.

Let $\sigma\in\mathcal{G}_K$. Then $\sigma$ fixes $\lambda_0$, and $a_\sigma$ is trivial on $L\le G\rtimes B_0$ by Step~1. Since $a_\sigma(h_1)=a_\sigma(g)=\sigma(\varepsilon)/\varepsilon$ by \eqref{eq:value-of-the-linear-character}, we obtain $\lambda^\sigma=\lambda\,a_\sigma|_H$. Moreover, for $y\in M$ we have
\[
 \lambda(y^{-1}\operatorname{Int}(y))=\overline{\omega(y)}=\chi(y^{-1}\operatorname{Int}(y))/\chi(1).
\]
Thus $\chi$ and $\lambda$ lie over the same linear character of $\Cent_A(G)$.

Let $\pi\colon H\to\Aut(G)$ be the homomorphism given by conjugation and let $R=\pi(H)$. We have $\operatorname{Inn}(G)R=\operatorname{Inn}(G)B$ because $A=GH$, and $\operatorname{Int}^{-1}(R)=G\cap H=P$ because $\Cent_A(G)\le H$. By Lemma~\ref{lem:character-from-two-extensions}, there is a character $\xi$ of $G\rtimes R$ with
\[
 \xi(x,\pi(h))=\chi(xh)\,\overline{\lambda(h)}\qquad\text{for $x\in G$ and $h\in H$}
\]
and $\xi\circ j=\rho\times\overline{\alpha}$ for the homomorphism $j\colon G\times P\to G\rtimes R$ in \eqref{eq:homomorphism-to-the-semidirect-product}. Since $\xi$ extends $\rho$, it is irreducible. For $\sigma\in\mathcal{G}_K$, we have $\xi^\sigma=\xi$, because $\chi^\sigma=\chi a_\sigma$, $\lambda^\sigma=\lambda\,a_\sigma|_H$ and $a_\sigma$ is trivial on $G$. Hence $\Q(\xi)\subseteq K=\Q(\alpha)$. The assertion follows from Definition~\ref{def:relation-between-character-triples}(ii).
\end{proof}

In Corollary~\ref{cor:even-divisor}, we apply Theorem~\ref{thm:extensions-and-the-lang-steinberg-theorem} to groups of automorphisms that are induced by a Steinberg endomorphism $\varphi$ of $\mathbf{G}$ and an automorphism $\delta$ of the algebraic group $\mathbf{G}$ that commutes with $\varphi$. These two elements generate an abelian subgroup $\langle\varphi,\delta\rangle$ of the group $\Aut_1(\mathbf{G})$ of Section~\ref{sec:lusztig-induction-and-the-semisimple-element}. We use the next lemma to find the element $u$ of Theorem~\ref{thm:extensions-and-the-lang-steinberg-theorem}(a). Let $\mathbf{T}_0$ be the maximal torus that belongs to the Chevalley generators of $\mathbf{G}$ fixed in Section~\ref{sec:lusztig-induction-and-the-semisimple-element}.

\begin{lemma}\label{lem:orders-of-fixed-elements}
The following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $\mathbf{Y}$ be a connected reductive group with a Steinberg endomorphism $F$, and let $r$ be a positive integer. If $\mathbf{Y}$ contains a unipotent element of order $r$, then $\mathbf{Y}^F$ contains a unipotent element of order $r$.
\item For a prime $p$, let $\mathbf{G}$ be a simple simply connected algebraic group over $\overline{\mathbb{F}}_p$ of a type in Table~\ref{tab:orders-of-fixed-elements}, let $\delta$ be a graph automorphism of the order in the second column and let $d$ be a number in the last column of the same row. Let $\varphi$ be the Steinberg endomorphism $F_0$ defined before Lemma~\ref{lem:lifts-of-automorphisms}. Then $(\mathbf{G}^\delta)^\circ$ contains an element $u$ of order $d$ with $\varphi(u)=u$ and $\langle u\rangle\cap \Zent(\mathbf{G})=1$.
\end{enumerate}
\end{lemma}

\begin{table}[ht]
\caption{Orders $d$ of elements fixed by $\varphi$ and $\delta$ in Lemma~\ref{lem:orders-of-fixed-elements}(ii).}\label{tab:orders-of-fixed-elements}

\begin{center}
\begin{tabular}{lll}
\toprule
Type of $\mathbf{G}$ & Order of $\delta$ & $d$\\
\midrule
$\mathsf{C}_n$ ($n\ge2$), $p=2$ & 1 & 4\\
$\mathsf{D}_n$ ($n\ge4$), $p=2$ & 2 & 8\\
$\mathsf{D}_4$ & 3 & $\operatorname{lcm}(4,p)$, and also $6p$ if $p\ne3$\\
$\mathsf{D}_5$, $\mathsf{E}_6$ & 2 & $\operatorname{lcm}(24,p)$\\
$\mathsf{E}_7$ & 1 & $\operatorname{lcm}(24,p)$\\
$\mathsf{E}_8$ & 1 & $\operatorname{lcm}(120,p)$\\
$\mathsf{F}_4$ & 1 & $\operatorname{lcm}(24,p)$ if $p\ne2$, and $12$ if $p=2$\\
$\mathsf{G}_2$ & 1 & $6p$ if $p\ge5$, $12$ if $p=2$, and $6$ if $p=3$\\
\bottomrule
\end{tabular}
\end{center}

\end{table}

\begin{proof}
(i) The regular unipotent elements of $\mathbf{Y}$ form one conjugacy class, this class is dense in the set of unipotent elements of $\mathbf{Y}$, and $F$ fixes an element $w$ of it \cite[2.2.21]{GeckMalle}. The equation $x^{o(w)}=1$ holds for all elements $x$ of this class and defines a closed subset of $\mathbf{Y}$. So it holds for every unipotent element of $\mathbf{Y}$. Hence $r$ divides $o(w)$, and a power of $w$ has order $r$ and belongs to $\mathbf{Y}^F$.

(ii) Let $\mathbf{H}=(\mathbf{G}^\delta)^\circ$. If $\delta\ne1$, then $\varphi=F_p$, and by \cite[Theorem~1.15.2(d)]{GorensteinLyonsSolomon1998} the group $\mathbf{H}$ is simple. It has type $\mathsf{B}_{n-1}$ if $\mathbf{G}$ has type $\mathsf{D}_n$ and $o(\delta)=2$, type $\mathsf{F}_4$ if $\mathbf{G}$ has type $\mathsf{E}_6$, and type $\mathsf{G}_2$ if $o(\delta)=3$. Since $\mathbf{G}$ is simply connected, the simple coroots form a basis of the cocharacter group $Y(\mathbf{T}_0)$. The automorphism $\delta$ permutes the corresponding factors of $\mathbf{T}_0$. Hence $\mathbf{T}_0^\delta$ is a torus with one factor for each orbit of $\delta$ on the nodes of the Dynkin diagram. Its dimension equals the rank of $\mathbf{H}$ in each case. Thus $\mathbf{T}_0^\delta$ is a maximal torus of $\mathbf{H}$. Since $F_p$ acts on it by $z\mapsto z^p$, the group $\mathbf{H}$ is split over $\mathbb{F}_p$.

Since $\Zent(\mathbf{G})\cap\mathbf{H}\le \Zent(\mathbf{H})$, it is sufficient to find an element $u\in\mathbf{H}^\varphi$ of order $d$ with $\langle u\rangle\cap \Zent(\mathbf{H})=1$. By \cite[Proposition~9.15 and Table~9.2]{MalleTesterman}, the group $\Zent(\mathbf{H})$ is trivial in types $\mathsf{G}_2$, $\mathsf{F}_4$ and $\mathsf{E}_8$, and for $p=2$ also in types $\mathsf{B}_l$, $\mathsf{C}_l$ and $\mathsf{E}_7$.

\proofcase{1}{Either $p=2$ and $\mathbf{G}$ has neither type $\mathsf{E}_7$ nor type $\mathsf{E}_8$, or $p=3$ and $\mathbf{G}$ has type $\mathsf{G}_2$.}
If $\mathbf{G}$ has type $\mathsf{G}_2$, then we have $\mathbf{H}^\varphi={}^2G_2(3)$ for $p=3$ and $\mathbf{H}^\varphi=G_2(2)$ for $p=2$. The group ${}^2G_2(3)$ has derived subgroup $\PSL_2(8)$ and contains elements of order~$6$ by \cite[p.~6]{ConwayEtAl1985}. The group $G_2(2)$ has derived subgroup $\PSU_3(3)$ and contains elements of order~$12$ by \cite[p.~14]{ConwayEtAl1985}. If $\mathbf{G}$ has type $\mathsf{D}_4$ and $o(\delta)=3$, then $p=2$ and $\mathbf{H}^\varphi=G_2(2)$ as well. In this case, $12=6p$, and the cubes of elements of order~$12$ have order~$4=\operatorname{lcm}(4,p)$. If $\mathbf{G}$ has type $\mathsf{F}_4$, then the group $\mathbf{H}^\varphi={}^2F_4(2)$ has the Tits group as its derived subgroup and contains elements of order~$12$ by \cite[pp.~74 and~75]{ConwayEtAl1985}. If $\mathbf{G}$ has type $\mathsf{E}_6$, then the group $\mathbf{H}^\varphi=F_4(2)$ contains elements of order~$24$ by \cite[p.~169]{ConwayEtAl1985}.

Let $\mathbf{G}$ have type $\mathsf{D}_n$ with $o(\delta)=2$. Then $\mathbf{H}$ has type $\mathsf{B}_{n-1}$ with $n-1\ge3$. Since $p=2$, the central isogeny $\mathbf{H}\to\mathrm{SO}_{2n-1}$ is bijective, and so is the natural morphism $\mathrm{SO}_{2n-1}\to\mathrm{Sp}_{2n-2}$ by \cite[Remark~18.14(a)]{MalleTesterman}. Both morphisms commute with $F_2$. So $\mathbf{H}^{F_2}$ is isomorphic to $\mathrm{Sp}_{2n-2}(2)$. This group contains $\mathrm{Sp}_6(2)$, which has elements of order~$8$ by \cite[p.~47]{ConwayEtAl1985}. For $n=5$, we have $\mathbf{H}^{F_2}\cong\mathrm{Sp}_8(2)$. Hence $\mathbf{H}^{F_2}$ also contains elements of order~$24$ by \cite[p.~125]{ConwayEtAl1985}.

Let $\mathbf{G}$ have type $\mathsf{C}_n$. Then $\mathbf{G}\cong\mathrm{Sp}_{2n}$ contains $\mathrm{Sp}_4(2)\cong\mathfrak{S}_6$ and hence an element of order $4$. This element is unipotent, because $p=2$. So by (i) for $\mathbf{G}$ and $\varphi$, the group $\mathbf{G}^\varphi$ also contains an element of order $4$.

\proofcase{2}{Either $\mathbf{G}$ has type $\mathsf{E}_7$ or $\mathsf{E}_8$, or $p$ is odd and $\mathbf{G}$ has type $\mathsf{D}_5$, $\mathsf{E}_6$ or $\mathsf{F}_4$.}
Then $\mathbf{H}$ has type $\mathsf{B}_4$, $\mathsf{F}_4$, $\mathsf{E}_7$ or $\mathsf{E}_8$. It is simply connected by hypothesis if $\mathbf{H}=\mathbf{G}$ and by \cite[Table~9.2]{MalleTesterman} if it has type $\mathsf{F}_4$. Otherwise, $\mathbf{G}$ has type $\mathsf{D}_5$, and $p$ is odd. Then $\Zent(\mathbf{G})\le\mathbf{T}_0$ is cyclic of order~$4$, and its unique involution lies in $\mathbf{T}_0^\delta\le\mathbf{H}$. So the group $\mathbf{H}$ of type $\mathsf{B}_4$ has a nontrivial centre and is also simply connected by \cite[Table~9.2]{MalleTesterman}.

Let $(l,m)$ be $(2,2)$ in types $\mathsf{B}_4$ and $\mathsf{F}_4$, $(4,3)$ in type $\mathsf{E}_7$ and $(4,4)$ in type $\mathsf{E}_8$. We number the nodes of the Dynkin diagram as in \cite[Table~9.1]{MalleTesterman} and remove node~$3$ in types $\mathsf{B}_4$ and $\mathsf{F}_4$ and node~$5$ in types $\mathsf{E}_7$ and $\mathsf{E}_8$. The derived subgroup of the standard Levi subgroup that belongs to the remaining nodes has type $\mathsf{A}_l\times\mathsf{A}_{m-1}$ and is simply connected by \cite[Proposition~12.14]{MalleTesterman}. So $\mathbf{H}^{F_p}$ contains $\mathrm{SL}_{l+1}(p)\times\mathrm{SL}_m(p)$.

Let $p$ be odd. Then $8$ divides $p^2-1$ and hence $p^l-1$, since $l$ is even. By Fermat's theorem, the odd prime divisors of $d/p$ divide $p^l-1$ as well. Hence $d/p$ divides $p^l-1$. The group $\mathrm{SL}_{l+1}(p)$ contains a subgroup isomorphic to $\mathrm{GL}_l(p)$ and hence a cyclic subgroup of order $p^l-1$. Let $s$ be an element of order $d/p$ of this cyclic subgroup, and let $v$ be a transvection in $\mathrm{SL}_m(p)$. Then $u=sv$ has order $d$. The involution of $\langle u\rangle$ lies in $\mathrm{SL}_{l+1}(p)$ and is not central in this group since $l+1$ is odd. As $|\Zent(\mathbf{H})|$ divides $2$, we have $\langle u\rangle\cap\Zent(\mathbf{H})=1$.

Let $p=2$. Then $\mathbf{H}=\mathbf{G}$ has type $\mathsf{E}_7$ or $\mathsf{E}_8$. The group $\mathrm{SL}_5(2)$ contains a unipotent element with a single Jordan block. This element has order $8$. The groups $\mathrm{SL}_3(2)$ and $\mathrm{SL}_4(2)=\mathrm{GL}_4(2)$ contain elements of orders $3$ and $15$, respectively. So $\mathbf{G}^{F_2}$ contains an element of order $24$ in type $\mathsf{E}_7$ and of order $120$ in type $\mathsf{E}_8$.

\proofcase{3}{Either $p$ is odd and $\mathbf{G}$ has type $\mathsf{D}_4$, or $p\ge5$ and $\mathbf{G}$ has type $\mathsf{G}_2$.}
Then $\mathbf{H}$ has type $\mathsf{G}_2$. Let $\alpha$ and $\beta$ be orthogonal roots of $\mathbf{H}$ of different lengths. For nonzero integers $i$ and $j$, the vector $i\alpha+j\beta$ is not a root, because it is longer than every root. So the root subgroups for $\pm\alpha$ commute with those for $\pm\beta$. Since $\mathbf{H}$ is simply connected and split over $\mathbb{F}_p$, the group $\mathbf{H}^{F_p}$ contains two commuting subgroups that are isomorphic to $\mathrm{SL}_2(p)$. The group $\mathrm{SL}_2(p)$ has cyclic subgroups of orders $p-1$ and $p+1$. So it contains an element of order $4$, and an element of order $6$ if $p\ge5$. In the first of the two commuting subgroups isomorphic to $\mathrm{SL}_2(p)$, we take an element of order $4$ and in the second an element of order $p$. Their product has order~$4p=\operatorname{lcm}(4,p)$. For $p\ge5$, we also obtain an element of order~$6p$ by taking an element of order $6$ in the first subgroup.
\end{proof}

\begin{corollary}\label{cor:even-divisor}
Let $\mathbf{G}$, $\varphi$ and $\delta$ be as in Lemma~\ref{lem:orders-of-fixed-elements}(ii) for a row of Table~\ref{tab:orders-of-fixed-elements}, and let $d$ be an even divisor of a number in the last column of this row. Suppose that $F=\delta^i\varphi^{t_0}$ with $i\in\{0,1\}$ and an integer $t_0\ge1$ and that $G=\mathbf{G}^F$ is quasisimple. For $\rho\in\Irr(G)$, let $B$ be a group of automorphisms of $G$ that fix $\rho$ and are restrictions of elements of $\langle\varphi,\delta\rangle$, and let $U=B\cap\langle\delta|_G\rangle$. Suppose that the following conditions hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item We have $\Q(\rho)\subseteq\Q(\zeta_d)$. If $|U|=2$, then $8$ divides $d$, we have $\Q(\rho)\subseteq\Q(\zeta_{d/2})$, and $\rho$ has an extension to $G\rtimes B$. If $|U|=3$, then $\zeta_3\notin\Q(\rho)$.
\item Condition~\ref{cond:invariant-virtual-characters} holds for $G\rtimes B$, $\rho$, $|B|$ and $d$.
\end{enumerate}
Then the relation $\succeq$ of Definition~\ref{def:relation-between-character-triples} holds for $\rho$ with respect to $\operatorname{Inn}(G)B$.
\end{corollary}

\begin{proof}
Since $\deg F=t_0>0$, the map $F$ is a Steinberg endomorphism. By Corollary~\ref{cor:degrees-of-lifts}(ii) with $\Lambda=\langle\delta\rangle$, the maps $\varphi$ and $\delta$ commute and thus centralise $F$, and we have $B_0\le\langle\delta\rangle$. Restriction maps $B_0$ onto $U$. Since $B$ consists of restrictions of elements of $\langle\varphi,\delta\rangle$, it is contained in the group $E$ of \eqref{eq:automorphism-group}, which intersects $\operatorname{Inndiag}(G)$ trivially. Hence $\operatorname{Int}^{-1}(B)=\Zent(G)<G$.

A power $u$ of the element in Lemma~\ref{lem:orders-of-fixed-elements}(ii) has order $d$ and satisfies $\langle u\rangle\cap\Zent(\mathbf{G})=1$. It is fixed by $\varphi$ and $\delta$. So it lies in $\Cent_G(B)$, and it lies in $(\mathbf{G}^\delta)^\circ\le(\mathbf{G}^{B_0})^\circ=\mathbf{J}$. We apply Theorem~\ref{thm:extensions-and-the-lang-steinberg-theorem} with $V=U$. Since $\Zent(G)\le\Zent(\mathbf{G})$ by Lemma~\ref{lem:lifts-of-automorphisms}(i), condition (a) holds. For every extension $\psi$ of $\rho$ to $G\rtimes U$, the corresponding linear character $\omega$ satisfies $\rho|_{\Zent(G)}=\rho(1)\omega$. So the values of $\omega$ lie in $\Q(\rho)\subseteq\Q(\zeta_d)$. Since $d$ is even, we have $K=\Q(\zeta_d)$ and $e=d$. As $m=|B:U|$ divides $|B|$, every pair of primes in condition (d) of Theorem~\ref{thm:extensions-and-the-lang-steinberg-theorem} also occurs in hypothesis (b) of this corollary. Thus (d) holds. It remains to find a $B$-invariant extension $\psi$ of $\rho$ to $G\rtimes U$ with values in $\Q(\zeta_d)$. The order of $U$ is at most $3$. If $U=1$, then we take $\psi=\rho$.

Let $|U|=2$. By hypothesis (a), the character $\rho$ has an extension to $G\rtimes B$. The restriction $\psi$ of this extension to $G\rtimes U$ is $B$-invariant. Since $8$ divides $d$, the numbers $d/2$ and $d$ have the same prime divisors, and both are divisible by $4$. As $|B|$ is even, for each prime $\ell$ not dividing $d/2$ we can take a virtual character for $(2,\ell)$ as in hypothesis (b). It is invariant under $G\rtimes U$ and has odd scalar product with $\rho$. Thus Condition~\ref{cond:invariant-virtual-characters} holds for $G\rtimes U$, $\rho$, $2$ and $d/2$. Every linear character of $U$ has square $1$ since $|U|=2$. As $\Q(\rho)\subseteq\Q(\zeta_{d/2})$, by Theorem~\ref{thm:fields-of-values-of-extensions} for the generator of $U$ with $n=2$ and $d/2$ in place of $d$ we have $\Q(\psi)\subseteq\Q(\zeta_d)$.

Let $|U|=3$. Since $\zeta_3\notin\Q(\rho)$, some automorphism $\sigma$ of $\Q(\zeta_{|G\rtimes U|})$ fixes $\rho$ and inverts $\zeta_3$. It interchanges the two nontrivial irreducible characters of $U$. By \cite[Theorem~6.5]{Navarro2018}, the character $\rho$ has a unique $\sigma$-invariant extension $\psi$ to $G\rtimes U$, and $\Q(\psi)=\Q(\rho)\subseteq\Q(\zeta_d)$. As $B$ fixes $\rho$ and commutes with $\sigma$ on characters, $\psi$ is $B$-invariant by uniqueness.
\end{proof}

\section{Groups of types \texorpdfstring{$\mathsf{B}$, $\mathsf{C}$ and $\mathsf{D}$}{B, C and D}}\label{sec:groups-of-types-b-c-and-d}

We verify Condition~\ref{cond:quasisimple-groups} for the groups $G=\mathbf{G}^F$ of types $\mathsf{B}_n$, $\mathsf{C}_n$ and $\mathsf{D}_n$. By Theorem~\ref{thm:order-of-the-semisimple-element}, it remains to consider the characters in the rational Lusztig series of elements $s$ with $s^4=1$, and in type $\mathsf{D}_4$ also the characters in the series of elements $s$ with $o(s)=3$. We use the lifts of the automorphisms of $G$ in Lemma~\ref{lem:lifts-of-automorphisms} to choose a graph automorphism $\delta$. If $p=2$ or $o(\delta)=3$, then we apply Corollary~\ref{cor:even-divisor}. In the remaining cases, we use Brauer's induction theorem and Theorem~\ref{thm:extensions-and-the-lang-steinberg-theorem}.

\begin{theorem}\label{thm:groups-of-types-b-c-and-d}
Let $p$ be a prime and let $\mathbf{G}$ be a simple simply connected algebraic group over $\overline{\mathbb{F}}_p$ of type $\mathsf{C}_n$ with $n\ge2$, of type $\mathsf{B}_n$ with $n\ge3$ and $p$ odd, or of type $\mathsf{D}_n$ with $n\ge4$. For an integer $f\ge1$, let $F=\gamma F_p^f$, where $F_p$ and the possibly trivial graph automorphism $\gamma$ are as in Section~\ref{sec:lusztig-induction-and-the-semisimple-element}. Suppose that the group $G=\mathbf{G}^F$ is not $\mathrm{Sp}_4(2)$. Then $G$ satisfies Condition~\ref{cond:quasisimple-groups}.
\end{theorem}

By \cite[Theorem~24.17]{MalleTesterman}, the group $G$ is quasisimple. The automorphism $\gamma$ has finite order, stabilises the maximal torus that belongs to the Chevalley generators, and commutes with $F_p$. Hence $F$ is a Frobenius endomorphism by \cite[Proposition~1.4.28(iii)]{GeckMalle}. The only bad prime for $\mathbf{G}$ is $2$, and $|\Zent(\mathbf{G})|$ is a power of $2$. Thus $D=\operatorname{Outdiag}(G)\cong\Zent(G)$ is a $2$-group by \eqref{eq:automorphism-group}. Let $E$ be the group of automorphisms of $G$ in \eqref{eq:automorphism-group}. We write $E$ also for its image in $\Out(G)=D\rtimes E$.

For odd $p$, we need unipotent elements in the identity component of a group of fixed points.

\begin{lemma}\label{lem:unipotent-elements-in-the-identity-component}
Let $p$ be odd, let $\mathbf{H}$ be a connected reductive group over $\overline{\mathbb{F}}_p$, and let $X$ be a finite $2$-group of automorphisms of the algebraic group $\mathbf{H}$. Then $(\mathbf{H}^X)^\circ$ is reductive and contains all unipotent elements of $\mathbf{H}^X$.
\end{lemma}

\begin{proof}
We use induction on $|X|$. For $X=1$, there is nothing to prove. Let $X\ne1$, let $Y$ be a normal subgroup of $X$ of index $2$ and let $\mathbf{K}=(\mathbf{H}^Y)^\circ$. By induction, $\mathbf{K}$ is reductive and contains all unipotent elements of $\mathbf{H}^Y$. The group $X$ acts on $\mathbf{K}$ through $X/Y$. Let $x$ be the automorphism of $\mathbf{K}$ induced by a generator of $X/Y$. Then $\mathbf{K}^x=\mathbf{K}\cap\mathbf{H}^X$ contains all unipotent elements of $\mathbf{H}^X$. The connected group $(\mathbf{H}^X)^\circ$ lies in $\mathbf{H}^Y$ and hence in $\mathbf{K}$. Therefore $(\mathbf{H}^X)^\circ=(\mathbf{K}^x)^\circ$.

Since $p$ is odd, $x$ is a semisimple element of $\mathbf{K}\rtimes\langle x\rangle$. By \cite[Proposition~1.3(ii)]{DigneMichel1994}, it stabilises a maximal torus of $\mathbf{K}$ and a Borel subgroup that contains this torus. So by \cite[Theorem~1.8(i)]{DigneMichel1994}, the group $(\mathbf{K}^x)^\circ$ is reductive, and $\mathbf{K}^x/(\mathbf{K}^x)^\circ$ consists of semisimple elements. Hence $(\mathbf{K}^x)^\circ$ contains all unipotent elements of $\mathbf{K}^x$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:groups-of-types-b-c-and-d}]
Let $\rho\in\Irr(G)$, let $\overline{B}$ be a nilpotent subgroup of $\Out(G)_\rho$ and let $\widehat{B}$ be the full inverse image of $\overline{B}$ in $\Aut(G)$. We show that the relation $\succeq$ of Definition~\ref{def:relation-between-character-triples}(ii) holds for $\rho$ with respect to $\widehat{B}$. Let $B$ be the image of $\overline{B}$ under the projection onto $E$. We first choose a graph automorphism $\delta$ such that all lifts of elements of $B$ lie in $\langle\varphi,\delta\rangle$, where $\varphi=F_0$ as defined before Lemma~\ref{lem:lifts-of-automorphisms}.

Let $\Lambda$ be the group of graph automorphisms of $\mathbf{G}$ that commute with $F$. Then $\langle\varphi\rangle\times\Lambda$ contains $F$ and induces $E$ on $G$. By Lemma~\ref{lem:lifts-of-automorphisms}(ii) and Corollary~\ref{cor:degrees-of-lifts}(ii), we have $\mathfrak{X}_B/\langle F\rangle\cong B$ and $\mathfrak{X}_B\le\langle\varphi\rangle\times\Lambda$. Since $B$ is nilpotent and $F$ is central in $\mathfrak{X}_B$, the group $\mathfrak{X}_B$ is nilpotent. By \cite[Theorem~1.15.2(b)]{GorensteinLyonsSolomon1998}, the group of graph automorphisms is isomorphic to $\mathfrak{S}_3$ in type $\mathsf{D}_4$ and has order at most $2$ otherwise. Hence the image of $\mathfrak{X}_B$ under the projection onto $\Lambda$ is cyclic of order at most $3$, since every nilpotent subgroup of $\mathfrak{S}_3$ is cyclic.

If this image is nontrivial, then let $\delta$ generate it. Since $F$ projects to $\gamma$, we can take $\delta=\gamma$ if $\gamma\ne1$. If the image is trivial, then let $\delta$ be any graph automorphism of order $2$ in type $\mathsf{D}_n$ and let $\delta=1$ otherwise. In all cases, $\mathfrak{X}_B\le\langle\varphi,\delta\rangle$.

Every element of $\widehat{B}$ is a product of an inner-diagonal automorphism and an element of $B$. Each inner-diagonal automorphism has a lift that is an inner automorphism of $\mathbf{G}$. Since two lifts of the same automorphism differ by a power of $F\in\mathfrak{X}_B$, every element of $\mathfrak{X}_{\widehat{B}}$ is a product of an inner automorphism of $\mathbf{G}$ and an element of $\mathfrak{X}_B$. The elements of degree~$0$ in $\mathfrak{X}_B$ are powers of $\delta$. Thus the order of the group $\Delta_{\widehat{B}}$ in Theorem~\ref{thm:automorphisms-of-the-root-datum} divides $o(\delta)$.

Suppose for the moment that $p=2$ or $o(\delta)=3$. We show that $\Cent_D(\overline{b})=1$ for some $\overline{b}\in\overline{B}$. For $p=2$ or $o(\gamma)=3$, we have $D=1$ by \cite[Theorems~2.5.12(c) and 2.5.14(d),(e)]{GorensteinLyonsSolomon1998}. In the remaining case, $\mathbf{G}$ has type $\mathsf{D}_4$, $p$ is odd, $\gamma=1$, and $o(\delta)=3$. By the choice of $\delta$, some $\overline{b}\in\overline{B}$ projects to the restriction of $\delta F_p^i$ for an integer $i$. By \cite[Theorems~2.5.12(c),(h),(j) and 2.5.14(d)--(f)]{GorensteinLyonsSolomon1998}, the group $D$ is elementary abelian of order $4$, the automorphism $F_p|_G$ centralises $D$, and $\delta|_G$ permutes its three involutions transitively. Since $D$ is abelian, we obtain $\Cent_D(\overline{b})=1$.

Thus for $p=2$ or $o(\delta)=3$, a conjugate of $\overline{B}$ under $D$ lies in $B$ by Lemma~\ref{lem:nilpotent-subgroup} applied to $D\rtimes B$. This conjugate still projects onto $B$ and hence equals $B$. As the relation $\succeq$ is compatible with isomorphisms, we can conjugate $\rho$ as well and assume that $\overline{B}=B$ in these cases.

Let $(\mathbf{G}^*,F^*)$ be dual to $(\mathbf{G},F)$ and let $s\in\mathbf{G}^{*F^*}$ be semisimple with $\rho$ in the rational Lusztig series $\mathcal{E}(G,s)$. Since the order of $\Delta_{\widehat{B}}$ divides $o(\delta)$, by Theorem~\ref{thm:order-of-the-semisimple-element} we may assume that $s^4=1$ or that $o(\delta)=o(s)=3$ and $\Cent_{\mathbf{G}^*}(s)$ is connected of type $\mathsf{A}_2$.

\proofcase{1}{The prime $p$ is odd, and the graph automorphism $\delta$ chosen at the beginning of the proof does not have order~$3$.}
Then $s^4=1$ and $\gamma^2=1$. By Lemma~\ref{lem:good-primes}(i) with $d=2p$, every prime divisor of the conductor $c(\rho)$ is $2$ or $p$. The Sylow $2$-subgroup of $\overline{B}$ need not be cyclic. From Theorem~\ref{thm:brauer-induction}, we obtain a $2$-group $Q$ of automorphisms that maps onto this Sylow subgroup. We show that $Q$ commutes with an automorphism $b$ whose image generates the Hall $2'$-subgroup of $\overline{B}$, and we apply Theorem~\ref{thm:extensions-and-the-lang-steinberg-theorem} to $Q\times\langle b\rangle$.

\proofstep{For the character $\rho\in\Irr(G)$ chosen at the beginning of the proof, we write the nilpotent subgroup $\overline{B}\le\Out(G)_\rho$ as the direct product of a $2$-group $P$ and a group $C$ of odd order $m$, and let $\widehat{P}$ be the full inverse image of $P$ in $\Aut(G)$. We construct a $2$-group $Q$ with $\widehat{P}=\operatorname{Inn}(G)Q$, an extension $\psi$ of $\rho$ to $G\rtimes Q$ and a unipotent element $v\in\Cent_G(Q)$. We take $d=o(v)$ in Theorem~\ref{thm:extensions-and-the-lang-steinberg-theorem}.}
Since $c(\rho)$ has at most two prime divisors, Theorem~\ref{thm:brauer-induction} applies to $\rho$ and $\widehat{P}$. So we obtain a $2$-elementary subgroup $R$ of $\widehat{P}$ with $\widehat{P}=\operatorname{Inn}(G)R$ and a linear character $\alpha$ of $M=\operatorname{Int}^{-1}(R)$. For the homomorphism $j\colon G\times M\to G\rtimes R$ in \eqref{eq:homomorphism-to-the-semidirect-product}, there is also a character $\xi\in\Irr(G\rtimes R)$ with $\xi\circ j=\rho\times\overline{\alpha}$ and $\Q(\xi)\subseteq\Q(\alpha)$. Let $R=Q\times R_{2'}$ with a $2$-group $Q$ and a cyclic group $R_{2'}$ of odd order. Then $R_{2'}\le\operatorname{Inn}(G)$ and $\widehat{P}=\operatorname{Inn}(G)Q$. The restriction $\psi$ of $\xi$ to $G\rtimes Q$ is an extension of $\rho$.

The group $M_2=\operatorname{Int}^{-1}(Q)$ is a $2$-group since $\Zent(G)$ is a $2$-group. Choose $z\in G$ such that $\operatorname{Int}(z)$ generates $R_{2'}$. We may take $z$ of odd order, because its $2'$-part induces the same automorphism. Then $M=M_2\langle z\rangle$. As $Q$ centralises $R_{2'}$, it stabilises $z\Zent(G)$ and hence fixes $z$, the only element of odd order in this coset. The $p$-part $v$ of $z$ is therefore a unipotent element fixed by $Q$.

\proofstep{For the $2$-group $Q$ and the group $C$ of odd order $m$ from Step~1, there is an automorphism $b$ of $G$ of order $m$ that commutes with $Q$ and whose image in $\Out(G)$ generates $C$. The degree of $b$ modulo $f$, defined in Corollary~\ref{cor:degrees-of-lifts}(i), has order $m$.}
Let $C'\le B$ be the image of $C$ under the projection onto $E$. Since $D$ is a $2$-group, we have $|C'|=m$. Every lift of degree~$0$ of an element of $C'$ lies in $\langle\delta\rangle$, because $\mathfrak{X}_{C'}\le\mathfrak{X}_B\le\langle F_p,\delta\rangle$. As $C'$ has odd order and $\delta^2=1$, such a lift restricts to the identity on $G$. Thus by Lemma~\ref{lem:lifts-of-automorphisms}(iii),(iv), the lift is trivial, and there is a lift $F_1$ of positive degree such that $F_1^m=F$ and $b_1=F_1|_G$ generates $C'$. We have $\deg F=f$ since $p$ is odd. Thus $\deg F_1=f/m$ has order $m$ modulo $f$. Since $m$ is odd and $\delta^2=1$, the equality $F_1^m=F$ implies $F_1=\gamma F_p^{f/m}$.

Let $F_{\mathrm{ad}}$ and $F_{1,\mathrm{ad}}$ be the endomorphisms of the adjoint quotient $\mathbf{G}_{\mathrm{ad}}$ induced by $F$ and $F_1$. Up to positive factors, both act on the root system as $\gamma$. Since $\gamma^2=1$, the numbers $\varepsilon_i$ in the order formula \cite[Corollary~24.6]{MalleTesterman} are $\pm1$, and they are the same for $F$ and $F_1$. As $(x^m\pm1)/(x\pm1)$ is odd for every odd integer $x>1$, the group $\mathbf{G}_{\mathrm{ad}}^{F_{1,\mathrm{ad}}}$ has odd index in $\mathbf{G}_{\mathrm{ad}}^{F_{\mathrm{ad}}}$. The automorphisms of $G$ induced by $\mathbf{G}_{\mathrm{ad}}^{F_{1,\mathrm{ad}}}$ commute with $b_1$. Hence the centraliser of $b_1$ in $\operatorname{Inndiag}(G)$ has odd index and maps onto the $2$-group $D$. Also, $b_1$ centralises $B$, since $\mathfrak{X}_B$ is abelian. Thus the centraliser of $b_1$ in $A=\operatorname{Inndiag}(G)\rtimes B$ has odd index in $A$ and maps onto $D\rtimes B$.

Let $\overline{b}_1$ be the image of $b_1$ in $\Out(G)$. It is central in $D\rtimes B$. As $C$ projects onto $C'=\langle b_1\rangle$, we have $C\le D\times\langle\overline{b}_1\rangle$. Since $C$ has odd order $m$ and $D$ is a $2$-group, we obtain $C=\langle\overline{b}_1\rangle$. The group $Q\le\widehat{B}\le A$ acts on the conjugacy class of $b_1$ in $A$. The size of the class is odd, and hence $Q$ fixes a conjugate $b$ of $b_1$. Its image in $\Out(G)$ is $\overline{b}_1$, and by Corollary~\ref{cor:degrees-of-lifts}(i) its degree modulo $f$ is that of $b_1$.

\proofstep{Let $Q$, $\psi$ and $v$ be as in Step~1 and let $b$ be as in Step~2. The hypotheses of Theorem~\ref{thm:extensions-and-the-lang-steinberg-theorem} hold for $L=Q\times\langle b\rangle$ in place of $B$, for $V=Q$ and for the extension $\psi$ and the integer $d=o(v)$.}
We have $\widehat{B}=\operatorname{Inn}(G)L$ and $|L:Q|=m$. Let $L_0$, $F_L$ and $\mathbf{J}=(\mathbf{G}^{L_0})^\circ$ be as in Lemma~\ref{lem:lifts-of-automorphisms} for $L$ in place of $B$. As a subgroup of $L$, the group $L_0$ consists of the elements of degree~$0$ modulo $f$. They lie in $Q$, because $Q$ is a $2$-group and the degree of $b$ modulo $f$ has the odd order $m=o(b)$. By Lemma~\ref{lem:lifts-of-automorphisms}(iii), the inner automorphisms in $L$ belong to $L_0$. Thus $\operatorname{Int}^{-1}(L)=M_2$, and this $2$-group is a proper subgroup of $G$.

(a) The $2$-group $L_0$ consists of automorphisms of the algebraic group $\mathbf{G}$ and fixes $v$. By Lemma~\ref{lem:unipotent-elements-in-the-identity-component}, the group $\mathbf{J}$ is reductive and contains $v$. By Lemmas~\ref{lem:lifts-of-automorphisms}(v) and \ref{lem:orders-of-fixed-elements}(i), there is an element $u$ of order $d$ in $\mathbf{J}^{F_L}$, and $\mathbf{J}^{F_L}\le \Cent_G(L)$ by Lemma~\ref{lem:lifts-of-automorphisms}(iv). Since $d$ is odd, $\langle u\rangle\cap M_2=1$.

(b) The automorphism $b$ fixes $\rho$ and commutes with $Q$. So it maps $\psi$ to $\psi\nu$ with a linear character $\nu$ of $Q$, and it fixes $\nu$. Since $b^m=1$, we have $\nu^m=1$. As $m$ is odd and $Q$ is a $2$-group, we obtain $\nu=1$. Thus $\psi$ is $L$-invariant.

For (c) and (d), let $\ell$ be any prime that does not divide $2p$. Since $L$ fixes $\rho$, by Lemma~\ref{lem:good-primes}(ii) with $2p$ in place of $d$ there is an $L$-invariant virtual character $\Psi_\ell$ of $G$ that vanishes on the $\ell$-singular elements and satisfies $\langle\rho,\Psi_\ell\rangle=1$.

(c) For $y\in M_2$, it follows from Step~1 that $\psi(y^{-1},\operatorname{Int}(y))=\xi(j(1,y))=\rho(1)\overline{\alpha(y)}$. Thus the character $\omega$ of Theorem~\ref{thm:extensions-and-the-lang-steinberg-theorem} is $\alpha|_{M_2}$. By Step~1, we have $\Q(\psi)\subseteq\Q(\xi)\subseteq\Q(\alpha)$, and $\Q(\alpha)\subseteq\Q(\zeta_{o(\omega)o(z)})$ since $M=M_2\langle z\rangle$. Let $\sigma$ be an element of the group $I_\ell$ in Lemma~\ref{lem:linear-characters-of-the-quotient}. Since $c(\rho)$ has no prime divisors other than $2$ and $p$, we have $\rho^\sigma=\rho$. Let $a_\sigma$ be the linear character of $Q$ with $\psi^\sigma=\psi a_\sigma$. As $Q$ is a $2$-group, by Lemma~\ref{lem:linear-characters-of-the-quotient} with $\Psi_\ell$ and $r=2$ we have $a_\sigma(x)=1$ for every $x\in Q$. Thus the groups $I_\ell$ for all $\ell$ not dividing $2p$ fix $\psi$. Since $o(\omega)$ is a power of $2$ and $d$ is the $p$-part of the odd number $o(z)$, the common fixed field of these groups $I_\ell$ in $\Q(\zeta_{o(\omega)o(z)})$ is $\Q(\omega,\zeta_d)$ by the Chinese remainder theorem. Thus $\Q(\psi)\subseteq\Q(\omega,\zeta_d)$. For $e=\operatorname{lcm}(2,d,o(\omega))$, the number $e/d$ is a power of $2$ and hence prime to $m$.

(d) If $d=1$, then $\gcd(m,e)=1$ and there is no pair of primes to consider. Otherwise, $2p$ divides $e$. Since $m$ is odd, the only possible pairs in Condition~\ref{cond:invariant-virtual-characters} for $G\rtimes L$, $\rho$, $m$ and $e$ are $(p,\ell)$ with $\ell$ not dividing $e$. For each such pair, we take $\Psi_\ell$.

By Theorem~\ref{thm:extensions-and-the-lang-steinberg-theorem}, the relation $\succeq$ holds for $\rho$ with respect to $\widehat{B}$.

\proofcase{2}{The prime $p$ is $2$, or the graph automorphism $\delta$ has order~$3$.}
By the conjugation before Case~1, we have $\overline{B}=B\le E$, and some element of $B$ has trivial centraliser in $D=\operatorname{Outdiag}(G)$. Thus $B$ fixes $\rho$, and $\widehat{B}=\operatorname{Inn}(G)B$. Let $U=B\cap\langle\delta|_G\rangle$. In type $\mathsf{C}_2$, we have $\varphi^2=F_2$ and $F=\varphi^{2f}$. Otherwise, we have $\varphi=F_p$, and $F$ is either $\varphi^f$ or $\delta\varphi^f$. For the semisimple element $s$ chosen before Case~1, we have $\rho\in\mathcal{E}(G,s)$. We choose $d$ from Table~\ref{tab:orders-of-fixed-elements} for Corollary~\ref{cor:even-divisor}. In type $\mathsf{C}_n$, let $d=4$, and in type $\mathsf{D}_n$ with $o(\delta)=2$ let $d=8$. For $o(\delta)=3$, we take $d=\operatorname{lcm}(4,p)$ if $s^4=1$ and $d=6p$ if $o(s)=3$. Since $s$ is semisimple, $o(s)=3$ implies $p\ne3$. We verify the conditions of Corollary~\ref{cor:even-divisor}.

(a) If $s^4=1$, then $\Q(\rho)\subseteq\Q(\zeta_4)$ by Proposition~\ref{prop:galois-conjugates}(ii) with $e=4$, since some element of $\overline{B}$ has trivial centraliser in $D$ and all elements of $\overline{B}$ fix $\rho$. For $o(s)=3$, the character $\rho$ is rational by Lemma~\ref{lem:components-of-type-a}(i), because the Weyl group of type $\mathsf{D}_4$ contains $-1$. Thus $\Q(\rho)\subseteq\Q(\zeta_d)$ and $\zeta_3\notin\Q(\rho)$.

Suppose that $|U|=2$. Then $o(\delta)=2$. Hence $p=2$, and $\mathbf{G}$ has type $\mathsf{D}_n$. We have $d=8$ and $\Q(\rho)\subseteq\Q(\zeta_{d/2})$. Since $s^4=1$ and $p=2$, we have $s=1$. The group $G$ is simple because $\Zent(G)\cong D=1$ by \eqref{eq:automorphism-group}. We regard $G$ as a subgroup of $\Aut(G)$ via $x\mapsto\operatorname{Int}(x)$. By \cite[Theorem~2.4]{Malle2008}, the unipotent character $\rho$ extends to its stabiliser in $\Aut(G)$. We compose this extension with the homomorphism $(x,b)\mapsto xb$ from $G\rtimes B$ to $\Aut(G)_\rho$. The resulting character extends $\rho$, and (a) holds.

(b) The number $d$ is divisible by $2$, by $p$ and by $o(s)$. For each pair $(r,\ell)$ of primes in Condition~\ref{cond:invariant-virtual-characters} with $\ell$ not dividing $d$, we can take a virtual character as in Lemma~\ref{lem:good-primes}(ii). It remains to consider $(2,2)$ if $|B|$ is even and $4$ does not divide $d$. Then $o(s)=3$, and $p$ is odd. So Lemma~\ref{lem:components-of-type-a}(ii) applies with $\ell=2$. This proves (b).

By Corollary~\ref{cor:even-divisor}, the relation $\succeq$ holds for $\rho$ with respect to $\widehat{B}$, and $G$ satisfies Condition~\ref{cond:quasisimple-groups}.
\end{proof}

\section{Exceptional groups with trivial centre}

In this section, we verify Condition~\ref{cond:quasisimple-groups} for the groups of types $\mathsf{G}_2$, $\mathsf{F}_4$ and $\mathsf{E}_8$ and for the Suzuki and Ree groups. We apply Corollary~\ref{cor:even-divisor} with $\delta=1$. For the Suzuki and Ree groups $\mathbf{G}^F$, the Steinberg endomorphism $F$ is not a Frobenius endomorphism, and Proposition~\ref{prop:galois-conjugates} and Lemma~\ref{lem:good-primes} do not apply. For these groups, we use instead that the group of field automorphisms has odd order.

Let $q=p^f$ be a power of a prime $p$, and let $\mathbf{G}$ be a simple simply connected algebraic group over $\overline{\mathbb{F}}_p$ of type $\mathsf{G}_2$, $\mathsf{F}_4$ or $\mathsf{E}_8$, or of type $\mathsf{B}_2$ with $p=2$. As in Corollary~\ref{cor:even-divisor}, let $\varphi$ be the Steinberg endomorphism $F_0$ defined before Lemma~\ref{lem:lifts-of-automorphisms}. We have $\varphi^2=F_p$ if $p=2$ and $\mathbf{G}$ has one of the types $\mathsf{B}_2$ and $\mathsf{F}_4$, or if $p=3$ and $\mathbf{G}$ has type $\mathsf{G}_2$. In all other cases, we have $\varphi=F_p$. The groups $G_2(q)$, $F_4(q)$ and $E_8(q)$ are the groups of fixed points of $F=F_p^{\,f}$. If $\varphi\ne F_p$ and $f$ is odd, then the group of fixed points of $F=\varphi^f$ is ${}^2B_2(q)$ in type $\mathsf{B}_2$, ${}^2F_4(q)$ in type $\mathsf{F}_4$ and ${}^2G_2(q)$ in type $\mathsf{G}_2$. For the Suzuki and Ree groups, Geck and Malle \cite[Example~1.4.22]{GeckMalle} write $q$ for our $\sqrt{q}$. In all cases, let $G=\mathbf{G}^F$.

Let $\mathbf{T}_0$ be the maximal torus that belongs to the Chevalley generators, and let $W$ be its Weyl group. For $v\in W$, let $\mathbf{T}_v$ be an $F$-stable maximal torus of type $v$ with respect to $\mathbf{T}_0$ as in \cite[2.3.20]{GeckMalle}. We take $\mathbf{T}_1=\mathbf{T}_0$ and write $R_v=R_{\mathbf{T}_v}^{\mathbf{G}}(1)$. By \cite[Remark~2.3.21]{GeckMalle}, the tori $\mathbf{T}_v$ and $\mathbf{T}_{v'}$ are conjugate under $G$ if and only if $v'=zvF(z)^{-1}$ for some $z\in W$.

\begin{theorem}\label{thm:exceptional-groups-with-trivial-centre}
Let $q=p^f$ be a power of a prime $p$. Then the groups $G_2(q)$ with $q\ge3$, $F_4(q)$ and $E_8(q)$ satisfy Condition~\ref{cond:quasisimple-groups}. If $f\ge3$ is odd, then the groups ${}^2B_2(q)$ and ${}^2F_4(q)$ for $p=2$ and the group ${}^2G_2(q)$ for $p=3$ satisfy Condition~\ref{cond:quasisimple-groups}.
\end{theorem}

\begin{proof}
Let $G$ be one of these groups. It is quasisimple by \cite[Theorem~24.17]{MalleTesterman}, and $F$ is a power of $\varphi$. By \cite[Proposition~9.15 and Table~9.2]{MalleTesterman}, the centre of $\mathbf{G}$ is trivial in types $\mathsf{G}_2$, $\mathsf{F}_4$ and $\mathsf{E}_8$ and also in type $\mathsf{B}_2$ since $p=2$ in that case. Hence $\Zent(G)=1$, and by \eqref{eq:automorphism-group} we have $\operatorname{Outdiag}(G)=1$. We regard $G$ as a subgroup of $\Aut(G)$ by the map $x\mapsto\operatorname{Int}(x)$. Then $\Aut(G)=G\rtimes E$, where $E$ is generated by $\varphi|_G$. Let $\rho\in\Irr(G)$, let $\overline{B}$ be a nilpotent subgroup of $\Out(G)_\rho$ and let $B$ be the subgroup of $E_\rho$ with image $\overline{B}$ in $\Out(G)$. Then $GB$ is the full inverse image of $\overline{B}$ in $\Aut(G)$, and we have to show that the relation $\succeq$ holds for $\rho$ with respect to $GB$.

Let $d$ be the number in Table~\ref{tab:orders-of-fixed-elements} for $\mathbf{G}$ and $p$. The type $\mathsf{B}_2$ is listed there as $\mathsf{C}_2$. By Corollary~\ref{cor:even-divisor} with $\delta=1$, it is sufficient to find an even divisor $d'$ of $d$ with the following two properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item We have $\Q(\rho)\subseteq\Q(\zeta_{d'})$.
\item Condition~\ref{cond:invariant-virtual-characters} holds for $G\rtimes B$, $\rho$, $|B|$ and $d'$.
\end{enumerate}

Let $(\mathbf{G}^*,F^*)$ be dual to $(\mathbf{G},F)$ and let $s\in\mathbf{G}^{*F^*}$ be a semisimple element with $\rho\in\mathcal{E}(G,s)$. By Theorem~\ref{thm:order-of-the-semisimple-element}, we may assume that $s$ satisfies the condition in Table~\ref{tab:conditions-on-the-semisimple-element}. In type $\mathsf{B}_2$, this means that $o(s)$ divides $4$. In the other types, $\Cent_{\mathbf{G}^*}(s)$ is connected, and its Dynkin diagram is obtained from the extended Dynkin diagram of $\mathbf{G}^*$ by omitting a node whose coefficient is $o(s)$. The diagrams and the coefficients are given in \cite[Table~1]{Bonnafe2005}. As $s$ is semisimple, $p$ does not divide $o(s)$.

For $s=1$, we use the following observation. Since $\varphi$ commutes with $F$ and stabilises $\mathbf{T}_0$, the torus $\varphi(\mathbf{T}_v)$ has type $\varphi(v)$. Suppose that $\varphi(v)=zvF(z)^{-1}$ for some $z\in W$. Then $\varphi(\mathbf{T}_v)$ is conjugate to $\mathbf{T}_v$ under $G$, and $\varphi|_G$ fixes $R_v$ by Lemma~\ref{lem:deligne-lusztig-characters}(ii) and \cite[Corollary~2.2.10]{GeckMalle}. Hence for every prime $\ell\ne p$, the virtual character $\Psi_{\mathbf{T}_v,\ell}(1)$ is $B$-invariant, vanishes on the $\ell$-singular elements of $G$ and satisfies $\langle\rho,\Psi_{\mathbf{T}_v,\ell}(1)\rangle=\langle\rho,R_v\rangle$ by Lemma~\ref{lem:sums-of-deligne-lusztig-characters}.

\proofcase{1}{The group $G$ is $E_8(q)$, $F_4(q)$ or $G_2(q)$.}
Then $F$ is a Frobenius endomorphism. We take $d'=d$. By Table~\ref{tab:orders-of-fixed-elements}, the number $d$ is divisible by $p$ and by every bad prime for $\mathbf{G}$. In addition, $d$ is a multiple of $12$ in type $\mathsf{F}_4$ and of $6$ in type $\mathsf{G}_2$, and $d=\operatorname{lcm}(120,p)$ in type $\mathsf{E}_8$. In particular, $o(s)$ divides $d$. Thus we can apply Proposition~\ref{prop:galois-conjugates} with $e=d$. Since $\operatorname{Outdiag}(G)=1$, we obtain $\Q(\rho)\subseteq\Q(\zeta_d)$, and (i) holds.

For each pair $(r,\ell)$ of primes in Condition~\ref{cond:invariant-virtual-characters} with $\ell$ not dividing $d$, we can take a virtual character as in Lemma~\ref{lem:good-primes}(ii). The only other possible pair is $(2,2)$. It occurs only if $|B|$ is even and $4$ does not divide $d$. Then $G=G_2(q)$, and $q$ is odd. For this pair, we need a $B$-invariant virtual character $\Psi$ of $G$ that vanishes on the elements of even order and for which $\langle\rho,\Psi\rangle$ is odd.

Let $o(s)=3$. Then $p\ne3$, and $\Cent_{\mathbf{G}^*}(s)$ has type $\mathsf{A}_2$. By \cite[Corollary~B.23]{MalleTesterman}, the group $W$ contains $-1$. So we can take the virtual character $\Psi$ of Lemma~\ref{lem:components-of-type-a}(ii) for $\ell=2$.

Let $o(s)=2$. We show that $\rho(1)$ is odd. Then we can take the regular character of $G$ for $\Psi$, because it vanishes on all nonidentity elements, is fixed by every automorphism of $G$ and contains $\rho$ with multiplicity $\rho(1)$. The group $\mathbf{H}=\Cent_{\mathbf{G}^*}(s)$ has type $\mathsf{A}_1\times\mathsf{A}_1$. Its two simple components are stable under the Frobenius endomorphism $F^*$, because their roots have different lengths. So we have $|\mathbf{G}^{*F^*}:\mathbf{H}^{F^*}|_{p'}=(q^6-1)/(q^2-1)=q^4+q^2+1$ by \cite[Corollary~24.6 and Table~24.1]{MalleTesterman}, and the unipotent characters of $\mathbf{H}^{F^*}$ have the degrees $1$, $q$, $q$ and $q^2$ by \cite[Remark~4.2.1 and Proposition~4.3.1]{GeckMalle}. Since $\Zent(\mathbf{G})=1$, by \cite[Corollary~2.6.6]{GeckMalle} the degree $\rho(1)$ is the product of $q^4+q^2+1$ and one of these four degrees. As $q$ is odd, $\rho(1)$ is odd.

Suppose now that $s=1$. By a remark of Lusztig \cite[\S14.2, p.~356]{Lusztig1984}, the multiplicity of $\rho$ in $R_v$ is odd for some $v\in W$. The group $W$ is dihedral of order~$12$. Since $F$ acts trivially on $W$, the virtual character $R_v$ depends only on the conjugacy class of $v$. We show that we can take $v$ to be a rotation.

Every reflection in $W$ is conjugate to a simple reflection $a$. Let $\mathbf{P}_a$ be the standard parabolic subgroup of $\mathbf{G}$ with the standard Levi subgroup $\mathbf{L}_a$ whose Weyl group is $\{1,a\}$. We can choose $\mathbf{T}_a$ in $\mathbf{L}_a$. By \cite[Example~2.3.23]{GeckMalle}, the sum of the Deligne--Lusztig characters $R_{\mathbf{T}_1}^{\mathbf{L}_a}(1)$ and $R_{\mathbf{T}_a}^{\mathbf{L}_a}(1)$ is twice the trivial character of $\mathbf{L}_a^F$. Both tori lie in Borel subgroups of $\mathbf{G}$ that are contained in $\mathbf{P}_a$. So by transitivity of Lusztig induction \cite[Theorem~3.3.6]{GeckMalle}, we have
\[
 R_1+R_a=2R_{\mathbf{L}_a\subseteq\mathbf{P}_a}^{\mathbf{G}}(1).
\]
Hence the multiplicities of $\rho$ in $R_1$ and $R_a$ have the same parity. So if $v$ is a reflection, then we can replace it by~$1$.

The product of the two simple reflections generates the group of rotations. As $\varphi$ permutes the simple reflections, it maps each rotation to itself or to its inverse. Conjugation by either simple reflection inverts every rotation. So for the chosen rotation $v$, we can take $\Psi=\Psi_{\mathbf{T}_v,2}(1)$ by the observation before Case~1.

\proofcase{2}{The group $G$ is a Suzuki or Ree group.}
Then $f$ is odd, and $F=\varphi^f$. So $\varphi|_G$ has odd order, and $|B|$ is odd.

Let $s\ne1$. In type $\mathsf{B}_2$, the order of $s$ divides $4$ and is prime to $p=2$. So $G$ is a Ree group. The coefficients of the extended Dynkin diagram are $1,2,3$ in type $\mathsf{G}_2$ and $1,2,3,4,2$ in type $\mathsf{F}_4$. The order of $s$ is one of these coefficients and is prime to $p$. Thus for $G={}^2G_2(q)$, we have $o(s)=2$, and $\Cent_{\mathbf{G}^*}(s)$ has type $\mathsf{A}_1\times\mathsf{A}_1$. For $G={}^2F_4(q)$, we have $o(s)=3$, and $\Cent_{\mathbf{G}^*}(s)$ has type $\mathsf{A}_2\times\mathsf{A}_2$. In both cases, $W$ contains $-1$ by \cite[Corollary~B.23]{MalleTesterman}. So $\rho$ is rational by Lemma~\ref{lem:components-of-type-a}(i). We can therefore take $d'=2$. There is no pair of primes to consider in (ii), because $|B|$ is odd.

Let $s=1$. By \cite[Example~2.3.31 and Table~2.9]{GeckMalle}, the field $\Q(\rho)$ is $\Q$ or $\Q(i)$ for ${}^2B_2(q)$. For ${}^2F_4(q)$, it is $\Q$, $\Q(i)$ or $\Q(\sqrt{-3})=\Q(\zeta_3)$ by \cite[\S7]{Geck2003}. Now let $G={}^2G_2(q)$. The trivial character and the Steinberg character are rational. Suppose that $\rho$ is different from both. Then $3^{(f-1)/2}$ is the largest power of $3$ that divides $\rho(1)$ by \cite[Table~4.15]{GeckMalle}. Since $f\ge3$, only the characters $\xi_5,\dots,\xi_{10}$ in the character table in \cite[pp.~87--88]{Ward1966} have degrees with this property, and their values lie in $\Q(\sqrt{-3})$. So $\Q(\rho)$ is $\Q$ or $\Q(\zeta_3)$ in this case.

We take $d'=d$. By Table~\ref{tab:orders-of-fixed-elements}, the number $d$ is $4$ for ${}^2B_2(q)$, $12$ for ${}^2F_4(q)$ and $6$ for ${}^2G_2(q)$. In each case, $p$ divides $d$, and (i) holds. Since $|B|$ is odd, $\gcd(|B|,d)$ divides $3$. Thus every pair $(r,\ell)$ of primes in Condition~\ref{cond:invariant-virtual-characters} satisfies $r=3$, and $\ell$ does not divide $d$. In particular, $\ell\ne p$.

By Lusztig's tables \cite[\S14.2 and Appendix, pp.~373--376]{Lusztig1984}, there is an element $v\in W$ such that $\langle\rho,R_v\rangle$ is $1$, $-1$, $2$ or $-2$. In these tables, Lusztig writes $q$ for our $\sqrt{q}$. On $W$, we have $\varphi^2=1$ and hence $\varphi(v)=F(v)$, since $f$ is odd. Thus $\varphi(v)=zvF(z)^{-1}$ for $z=v^{-1}$. By the observation before Case~1, we can take $\Psi=\Psi_{\mathbf{T}_v,\ell}(1)$, because $\langle\rho,R_v\rangle$ is prime to $3$. This proves (ii).
\end{proof}

\section{Groups of types \texorpdfstring{$\mathsf{E}_6$ and $\mathsf{E}_7$}{E6 and E7}}\label{sec:groups-of-types-e-six-and-e-seven}

In this section, we verify Condition~\ref{cond:quasisimple-groups} for the groups of types $\mathsf{E}_6$ and $\mathsf{E}_7$. Let $\rho$ be an irreducible character of one of these groups, and let $\overline{B}$ be a nilpotent group of outer automorphisms that fix $\rho$. Let $E$ be the group generated by field and graph automorphisms as in Section~\ref{sec:lusztig-induction-and-the-semisimple-element}. If its image in the outer automorphism group contains a conjugate of $\overline{B}$, then we apply Corollary~\ref{cor:even-divisor}. Otherwise, all inner-diagonal automorphisms fix $\rho$. In this case, we apply Theorem~\ref{thm:extensions-and-the-lang-steinberg-theorem} to a group generated by the restriction of a Steinberg endomorphism and an automorphism induced by an element of a one-dimensional torus.

Let $p$ be a prime, and let $\mathbf{G}$ be a simple simply connected algebraic group over $\overline{\mathbb{F}}_p$ of type $\mathsf{E}_6$ or $\mathsf{E}_7$. Let $r=3$ in type $\mathsf{E}_6$ and $r=2$ in type $\mathsf{E}_7$. The group $\Zent(\mathbf{G})$ is cyclic of order $r$ if $p\ne r$ and trivial if $p=r$ \cite[Proposition~9.15 and Table~9.2]{MalleTesterman}. Let $\mathbf{T}_0$ and $F_p$ be the maximal torus and the Frobenius endomorphism that belong to the Chevalley generators of Section~\ref{sec:lusztig-induction-and-the-semisimple-element}. Let $\gamma$ be the graph automorphism of order $2$ in type $\mathsf{E}_6$, and let $\gamma=1$ in type $\mathsf{E}_7$. For $m\ge0$, let
\begin{equation}\label{eq:frobenius-and-graph-automorphism}
 \varphi_{p^m}=F_p^{\,m}\qquad\text{and}\qquad\varphi_{-p^m}=\gamma F_p^{\,m}.
\end{equation}
Since $\gamma$ commutes with $F_p$ and $\gamma^2=1$, we have $\varphi_k\varphi_{k'}=\varphi_{kk'}$ for all $k$ and $k'$ of the form $\pm p^m$. Let $F$ be a Steinberg endomorphism of $\mathbf{G}$. By Section~\ref{sec:lusztig-induction-and-the-semisimple-element}, we may assume that $F=\varphi_{\varepsilon q}$ with $q=p^f$ and $\varepsilon\in\{1,-1\}$, where $\varepsilon=1$ in type $\mathsf{E}_7$. The map $F$ is a Frobenius endomorphism by \cite[Proposition~1.4.28(iii)]{GeckMalle}, and $G=\mathbf{G}^F$ is quasisimple by \cite[Theorem~24.17]{MalleTesterman}.

Let $D=\operatorname{Outdiag}(G)$ and let $d=\operatorname{lcm}(24,p)$. Then $d/2=\operatorname{lcm}(12,p)$. The group $E$ of Section~\ref{sec:lusztig-induction-and-the-semisimple-element} is generated by the restrictions of $F_p$ and $\gamma$ to $G$. By \eqref{eq:automorphism-group}, we have $\Out(G)=D\rtimes E$, where we write $E$ also for its image in $\Out(G)$.

\begin{theorem}\label{thm:groups-of-types-e-six-and-e-seven}
Let $p$ be a prime, let $\mathbf{G}$ be a simple simply connected algebraic group over $\overline{\mathbb{F}}_p$ of type $\mathsf{E}_6$ or $\mathsf{E}_7$ and let $F$ be a Steinberg endomorphism of $\mathbf{G}$. Then $\mathbf{G}^F$ satisfies Condition~\ref{cond:quasisimple-groups}.
\end{theorem}

We prove this theorem at the end of the section, after Lemma~\ref{lem:invariant-extension}.

\subsection{Automorphisms}
For the construction in Lemma~\ref{lem:invariant-extension}, we need a one-dimensional torus containing $\Zent(\mathbf{G})$. In the numbering of \cite[Table~9.1]{MalleTesterman}, we omit node~$1$ of the Dynkin diagram in type $\mathsf{E}_6$ and node~$7$ in type $\mathsf{E}_7$. Let $\mathbf{M}$ be the standard Levi subgroup of $\mathbf{G}$ corresponding to the remaining nodes, let $\mathbf{L}=[\mathbf{M},\mathbf{M}]$ and let $\mathbf{A}=\Zent(\mathbf{M})^\circ$. We prove that $\mathbf{A}$ is such a torus and determine how the endomorphisms $\varphi_k$ in \eqref{eq:frobenius-and-graph-automorphism} act on $\mathbf{T}_0$, on $\Zent(\mathbf{G})$ and on $D$. Let $\dot{w}_0\in\Norm_{\mathbf{G}}(\mathbf{T}_0)$ represent the longest element $w_0$ of the Weyl group. For $k=\pm p^m$, let $v_k=1$ if $k>0$ and $v_k=\dot{w}_0$ if $k<0$.

\begin{lemma}\label{lem:one-dimensional-torus}
Let $p$, $\mathbf{G}$, $\mathbf{T}_0$ and $G$ be as at the beginning of this section, let $\varphi_k$ be as in \eqref{eq:frobenius-and-graph-automorphism} and let $\mathbf{M}$, $\mathbf{L}$, $\mathbf{A}$ and $v_k$ be as at the beginning of this subsection. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The group $\mathbf{A}$ is a one-dimensional torus and contains $\Zent(\mathbf{G})$. We have $\mathbf{M}=\Cent_{\mathbf{G}}(\mathbf{A})$. The group $\mathbf{L}$ is simply connected of type $\mathsf{D}_5$ if $\mathbf{G}$ has type $\mathsf{E}_6$, and of type $\mathsf{E}_6$ if $\mathbf{G}$ has type $\mathsf{E}_7$.
\item If $k=\pm p^m$ with $m\ge0$, then $v_k\varphi_k(t)v_k^{-1}=t^k$ for all $t\in\mathbf{T}_0$, and $\varphi_k(z)=z^k$ for all $z\in \Zent(\mathbf{G})$.
\item The group $D=\operatorname{Outdiag}(G)$ has order~$1$ or $r$, where $r=3$ in type $\mathsf{E}_6$ and $r=2$ in type $\mathsf{E}_7$, and it is trivial if $p=r$. For $k=\pm p^m$ with $m\ge0$, the restriction of $\varphi_k$ to $G$ acts on $D$ by $x\mapsto x^k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By \cite[Corollary~8.22 and Proposition~12.6]{MalleTesterman}, we have $\mathbf{M}=\Cent_{\mathbf{G}}(\mathbf{A})=\mathbf{L}\mathbf{A}$. The Dynkin diagram of $\mathbf{L}$ has type $\mathsf{D}_5$ or $\mathsf{E}_6$. So $\mathbf{A}$ has dimension $1$. Since $\mathbf{G}$ is simply connected, so is $\mathbf{L}$ by \cite[Proposition~12.14]{MalleTesterman}. Let $z\in\Zent(\mathbf{G})$. Since $z\in\mathbf{M}$, we can write $z=xa$ with $x\in\mathbf{L}$ and $a\in\mathbf{A}$. Then $x\in\Zent(\mathbf{L})$ because $a$ centralises $\mathbf{L}$. By \cite[Table~9.2]{MalleTesterman}, the order of $\Zent(\mathbf{L})$ divides $4$ in type $\mathsf{D}_5$ and $3$ in type $\mathsf{E}_6$. Thus $o(x)$ is prime to $r$, and $z^{o(x)}=a^{o(x)}\in\mathbf{A}$. As $|\Zent(\mathbf{G})|$ divides $r$, we obtain $z\in\mathbf{A}$.

(ii) By \cite[\S16.1]{MalleTesterman}, we have $w_0=-1$ in type $\mathsf{E}_7$, and in type $\mathsf{E}_6$ the map $-w_0$ induces the nontrivial symmetry of the Dynkin diagram. So $\gamma$ and $-w_0$ act in the same way on the simple coroots. These form a basis of $Y(\mathbf{T}_0)$, because $\mathbf{G}$ is simply connected. Hence $\dot{w}_0\gamma(t)\dot{w}_0^{-1}=t^{-1}$ for all $t\in\mathbf{T}_0$. Since $F_p(t)=t^p$, we obtain $v_k\varphi_k(t)v_k^{-1}=t^k$. In particular, $\varphi_k(z)=z^k$ for $z\in\Zent(\mathbf{G})$, because $v_k$ centralises $\Zent(\mathbf{G})\le\mathbf{T}_0$.

(iii) By \eqref{eq:automorphism-group} and Lemma~\ref{lem:lifts-of-automorphisms}(i), there is an isomorphism from $D$ onto $\Zent(G)=\Zent(\mathbf{G})^F$ that commutes with the actions of $\Aut(G)$. So the assertion on the order of $D$ holds, because $\Zent(\mathbf{G})$ has order $r$ if $p\ne r$ and is trivial if $p=r$. The assertion on the action of $\varphi_k$ follows from (ii).
\end{proof}

In both types, we use the regular embedding $\mathbf{G}\subseteq\widetilde{\mathbf{G}}$ in \cite[\S2.1]{CabanesSpath2019}. The group $\widetilde{\mathbf{G}}$ is the central product of $\mathbf{G}$ and the torus $\Zent(\widetilde{\mathbf{G}})$, which is a copy of a one-dimensional subtorus of $\mathbf{T}_0$ that contains $\Zent(\mathbf{G})$ and is stable under $F_p$ and $\gamma$. We let $F_p$ and $\gamma$ act on both factors and define $\varphi_k$ on $\widetilde{\mathbf{G}}$ by \eqref{eq:frobenius-and-graph-automorphism}. The extensions of $F_p$ and $\gamma$ commute and stabilise the maximal torus $\widetilde{\mathbf{T}}_0=\mathbf{T}_0\Zent(\widetilde{\mathbf{G}})$. Since $\gamma^2=1$ and $F_p(t)=t^p$ for all $t\in\widetilde{\mathbf{T}}_0$, the map $F=\varphi_{\varepsilon q}$ is a Frobenius endomorphism of $\widetilde{\mathbf{G}}$ by \cite[Proposition~1.4.28(iii)]{GeckMalle}. Let $\widetilde{G}=\widetilde{\mathbf{G}}^F$.

The next lemma describes the nilpotent subgroups of $\Out(G)_\rho$ up to conjugation. Either $E$ contains a conjugate of such a subgroup, or $D$ is nontrivial and fixes $\rho$. For the second case, we show that $\Cent_{E_\rho}(D)$ is generated by the restriction of an endomorphism $\varphi_{k_0}$ that has $F$ as a power.

\begin{lemma}\label{lem:nilpotent-subgroups-of-the-stabiliser}
Let $\mathbf{G}$, $F_p$, $\gamma$, $F$ and $G=\mathbf{G}^F$ be as defined at the beginning of this section. Let $D=\operatorname{Outdiag}(G)$, let $E$ be the group generated by the restrictions of $F_p$ and $\gamma$ to $G$ and let $\rho\in\Irr(G)$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a conjugate $\rho'$ of $\rho$ under $D$ such that $\rho'$ extends to $G\rtimes E_{\rho'}$ and $\Out(G)_{\rho'}=D_{\rho'}\rtimes E_{\rho'}$.
\item Suppose that $\Out(G)_\rho=D_\rho\rtimes E_\rho$, and let $\overline{B}$ be a nilpotent subgroup of $\Out(G)_\rho$. Then a conjugate of $\overline{B}$ under $D_\rho$ is contained in $E_\rho$, or $D_\rho=D\ne1$ and $\overline{B}\le D\times\Cent_{E_\rho}(D)$.
\item Suppose that $D_\rho=D\ne1$. Let $C=\Cent_{E_\rho}(D)$ and $n=|C|$. Then there is an integer $k_0=\pm p^m$ with $m\ge1$ such that the restriction of the endomorphism $F_1=\varphi_{k_0}$ in \eqref{eq:frobenius-and-graph-automorphism} to $G$ generates $C$ and $F_1^{\,n}=F$ on $\mathbf{G}$. If $\mathbf{G}$ has type $\mathsf{E}_6$, then $k_0\equiv1$ modulo $3$. If $\mathbf{G}$ has type $\mathsf{E}_7$, then we can choose $k_0\equiv3$ modulo $4$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Our group $E$ is the group $E$ of \cite[Definition~2.1]{CabanesSpath2019}. By \cite[Theorem~3.10]{CabanesSpath2019}, the condition $A(\infty)$ of \cite[Definition~2.2]{CabanesSpath2019} holds. So $\rho$ has a conjugate $\rho'$ under $\widetilde{G}$ such that $(\widetilde{G}\rtimes E)_{\rho'}=\widetilde{G}_{\rho'}\rtimes E_{\rho'}$ and $\rho'$ extends to $G\rtimes E_{\rho'}$. By \cite[Remark~1.7.6(a)]{GeckMalle}, the automorphisms of $G$ induced by $\widetilde{G}$ are the inner-diagonal automorphisms. This proves (i).

(ii) If $D_\rho=1$, then $\overline{B}\le E_\rho$. We may therefore assume that $D_\rho\ne1$. Then $D_\rho=D$ has prime order $r$ by Lemma~\ref{lem:one-dimensional-torus}(iii). If some element of $\overline{B}$ does not centralise $D_\rho$, then it fixes no nonidentity element of $D_\rho$, and by Lemma~\ref{lem:nilpotent-subgroup} the group $\overline{B}$ is conjugate under $D_\rho$ to a subgroup of $E_\rho$. Otherwise, $\overline{B}$ centralises $D_\rho$. Then $\overline{B}\le D_\rho\times\Cent_{E_\rho}(D_\rho)$, and (ii) holds.

(iii) By Corollary~\ref{cor:degrees-of-lifts}(ii) for $\Lambda=\langle\gamma\rangle$ and the group $C$ in place of $B$, we have $\mathfrak{X}_C\le\langle F_p,\gamma\rangle$ and $C_0\le\langle\gamma\rangle$. In type $\mathsf{E}_6$, the automorphism $\gamma=\varphi_{-1}$ inverts the group $D$ of order~$3$ by Lemma~\ref{lem:one-dimensional-torus}(iii), and in type $\mathsf{E}_7$ we have $\gamma=1$. Thus $C_0=1$. By Lemma~\ref{lem:lifts-of-automorphisms}(iv), there is a lift $F_1$ with $F_1^{\,n}=F$ such that $F_1|_G$ generates $C$. We have $F_1=\varphi_{k_0}$ with $k_0=\pm p^m$ and $m\ge1$. As $F_1|_G$ acts trivially on $D$, by Lemma~\ref{lem:one-dimensional-torus}(iii) we have $k_0\equiv1$ modulo $3$ in type $\mathsf{E}_6$. In type $\mathsf{E}_7$, we have $\varphi_{k_0}=\varphi_{-k_0}$, and the prime $p$ is odd because $D\ne1$. So we can choose $k_0\equiv3$ modulo $4$.
\end{proof}

\subsection{Fields of values}
In Proposition~\ref{prop:fields-of-values}, we bound the fields of values of the characters that remain after Theorem~\ref{thm:order-of-the-semisimple-element}. We first consider type $\mathsf{E}_6$ with $p\ne3$. In the proofs of Lemmas~\ref{lem:automorphisms-and-roots-of-unity} and~\ref{lem:invariant-extension}, we need the action of $\varphi_k$ on the maximal torus $\widetilde{\mathbf{T}}_0$ of $\widetilde{\mathbf{G}}$.

\begin{lemma}\label{lem:power-map-on-the-torus}
Let $\mathbf{G}$ be as at the beginning of this section. Suppose that $\mathbf{G}$ has type $\mathsf{E}_6$ and that $p\ne3$. Let $\widetilde{\mathbf{T}}_0$ be the maximal torus of $\widetilde{\mathbf{G}}$ defined before Lemma~\ref{lem:nilpotent-subgroups-of-the-stabiliser}. For $k=\pm p^m$ with $m\ge0$, let $\varphi_k$ be as in \eqref{eq:frobenius-and-graph-automorphism} and let $v_k$ be the element defined before Lemma~\ref{lem:one-dimensional-torus}. Then the extension of $\varphi_k$ to $\widetilde{\mathbf{G}}$ satisfies
\begin{equation}\label{eq:power-map-on-the-torus}
 v_k\,\varphi_k(t)\,v_k^{-1}=t^k\qquad\text{for all }t\in\widetilde{\mathbf{T}}_0 .
\end{equation}
\end{lemma}

\begin{proof}
The group $\Zent(\mathbf{G})$ has order~$3$, and $\gamma=\varphi_{-1}$ inverts it by Lemma~\ref{lem:one-dimensional-torus}(ii). Since the only automorphisms of a one-dimensional torus as an algebraic group are the identity and the inversion, $\gamma$ inverts $\Zent(\widetilde{\mathbf{G}})$. So we have $\varphi_k(t)=t^k$ for all $t\in\Zent(\widetilde{\mathbf{G}})$, and $v_k$ centralises this group. As $\widetilde{\mathbf{T}}_0=\mathbf{T}_0\Zent(\widetilde{\mathbf{G}})$, the assertion follows from Lemma~\ref{lem:one-dimensional-torus}(ii).
\end{proof}

In the next lemma, we give sufficient conditions for $\varphi_k$ and a Galois automorphism to act in the same way on an irreducible character of $\widetilde{G}$. We apply this lemma with $k=-1$ in Proposition~\ref{prop:fields-of-values} and with $k=k_0^2$ in Lemma~\ref{lem:invariant-extension}, where $k_0$ is the number in Lemma~\ref{lem:nilpotent-subgroups-of-the-stabiliser}(iii).

\begin{lemma}\label{lem:automorphisms-and-roots-of-unity}
Let $\mathbf{G}$, $F$ and $G=\mathbf{G}^F$ be as at the beginning of this section. Suppose that $\mathbf{G}$ has type $\mathsf{E}_6$ and that $p\ne3$, and let $\widetilde{G}=\widetilde{\mathbf{G}}^F$ for the regular embedding before Lemma~\ref{lem:nilpotent-subgroups-of-the-stabiliser}. Let $\widetilde{\rho}\in\Irr(\widetilde{G})$, let $\rho$ be an irreducible constituent of $\widetilde{\rho}|_G$ and let $D=\operatorname{Outdiag}(G)$. For $k=\pm p^m$ with $m\ge0$ and $\varphi_k$ as in \eqref{eq:frobenius-and-graph-automorphism}, let $\sigma\in\mathcal{G}=\Gal(\Qab/\Q)$ be an automorphism that raises every root of unity of order prime to $p$ to the $k$th power. Suppose that $D_\rho\ne D$ or that $\rho\circ\varphi_k|_G=\rho^\sigma$. Then $\widetilde{\rho}\circ\varphi_k=\widetilde{\rho}^{\,\sigma}$.
\end{lemma}

\begin{proof}
We first show that the Deligne--Lusztig characters satisfy
\begin{equation}\label{eq:action-of-the-endomorphism}
 R_{\mathbf{T}}^{\widetilde{\mathbf{G}}}(\theta)\circ\varphi_k=R_{\mathbf{T}}^{\widetilde{\mathbf{G}}}(\theta)^\sigma
\end{equation}
for every $F$-stable maximal torus $\mathbf{T}$ of $\widetilde{\mathbf{G}}$ and every $\theta\in\Irr(\mathbf{T}^F)$. Since $|\mathbf{T}^F|$ is prime to $p$, we have $\theta^\sigma=\theta^k$. As $\varphi_k$ commutes with $F$, equation \eqref{eq:action-of-the-endomorphism} follows from \eqref{eq:power-map-on-the-torus} and Lemma~\ref{lem:deligne-lusztig-characters}(i),(iii).

By \eqref{eq:action-of-the-endomorphism}, the characters $\widetilde{\rho}$ and $\widetilde{\rho}^{\,\prime}=(\widetilde{\rho}\circ\varphi_k)^{\sigma^{-1}}$ have the same multiplicity in every $R_{\mathbf{T}}^{\widetilde{\mathbf{G}}}(\theta)$. So they belong to the same rational Lusztig series $\mathcal{E}(\widetilde{G},\widetilde{s})$ for some semisimple element $\widetilde{s}\in\widetilde{\mathbf{G}}^{*F^*}$, where $(\widetilde{\mathbf{G}}^*,F^*)$ is dual to $(\widetilde{\mathbf{G}},F)$. We have to show that $\widetilde{\rho}^{\,\prime}=\widetilde{\rho}$.

Suppose first that $\widetilde{s}$ is central in $\widetilde{\mathbf{G}}^*$. Let $(\mathbf{G}^*,F^*)$ be dual to $(\mathbf{G},F)$. By \cite[Lemma~1.7.12]{GeckMalle}, the homomorphism $\widetilde{\mathbf{G}}^*\to\mathbf{G}^*$ dual to the regular embedding is surjective. So it maps $\widetilde{s}$ to a central element of the adjoint group $\mathbf{G}^*$, that is, to $1$. By \cite[Lemma~4.8]{SchaefferFryTaylorVinroot2025}, the restriction to $G$ is therefore a bijection from $\mathcal{E}(\widetilde{G},\widetilde{s})$ onto $\mathcal{E}(G,1)$. In particular, $\widetilde{\rho}|_G=\rho$. Since $\widetilde{G}$ induces all inner-diagonal automorphisms of $G$ \cite[Remark~1.7.6(a)]{GeckMalle}, we have $D_\rho=D$. By hypothesis, $\rho\circ\varphi_k|_G=\rho^\sigma$, and hence $\widetilde{\rho}^{\,\prime}|_G=\rho$. As the restriction is injective on $\mathcal{E}(\widetilde{G},\widetilde{s})$, we obtain $\widetilde{\rho}^{\,\prime}=\widetilde{\rho}$.

Suppose now that $\widetilde{s}$ is not central, and let $\mathbf{H}=\Cent_{\widetilde{\mathbf{G}}^*}(\widetilde{s})$. Since the centre of $\widetilde{\mathbf{G}}$ is connected, $\mathbf{H}$ is connected by \cite[Remark~2.6.3]{GeckMalle}. So the root system of $\mathbf{H}$ is a proper subsystem of a root system of type $\mathsf{E}_6$, and all components of $\mathbf{H}$ have type $\mathsf{A}$ or $\mathsf{D}$. As in the proof of Proposition~\ref{prop:galois-conjugates}, the restriction of $F^*$ to $\mathbf{H}$ is a Frobenius endomorphism.

By Jordan decomposition \cite[Theorem~2.6.4]{GeckMalle}, there is a bijection from $\mathcal{E}(\widetilde{G},\widetilde{s})$ onto the set of unipotent characters of $\mathbf{H}^{F^*}$. For every $F^*$-stable maximal torus $\mathbf{T}^*$ of $\mathbf{H}$, the multiplicities of corresponding characters in $R_{\mathbf{T}^*}^{\widetilde{\mathbf{G}}}(\widetilde{s})$ and $R_{\mathbf{T}^*}^{\mathbf{H}}(1)$ agree up to a sign independent of the character. Thus the unipotent characters corresponding to $\widetilde{\rho}$ and $\widetilde{\rho}^{\,\prime}$ have the same multiplicity in every $R_{\mathbf{T}^*}^{\mathbf{H}}(1)$. Since all components of $\mathbf{H}$ have classical type, these unipotent characters are equal by \cite[Theorem~4.4.23 and the second paragraph after Theorem~4.5.11]{GeckMalle}. Hence $\widetilde{\rho}^{\,\prime}=\widetilde{\rho}$, and $\widetilde{\rho}\circ\varphi_k=\widetilde{\rho}^{\,\sigma}$.
\end{proof}

By Theorem~\ref{thm:order-of-the-semisimple-element}, only characters in series $\mathcal{E}(G,s)$ with $s^{12}=1$ remain. The bad primes for $\mathbf{G}$ are $2$ and $3$, and $o(s)$ and $|\Zent(\mathbf{G})|$ have no other prime divisors. The numbers $d=\operatorname{lcm}(24,p)$ and $d/2$ are divisible by $4$ and have the same prime divisors as $6p$. So Lemma~\ref{lem:good-primes} applies to these characters with $d$ and also with $d/2$ in place of $d$.

\begin{proposition}\label{prop:fields-of-values}
Let $p$, $\mathbf{G}$, $F$ and $G=\mathbf{G}^F$ be as defined at the beginning of this section and let $(\mathbf{G}^*,F^*)$ be dual to $(\mathbf{G},F)$. Let $s\in\mathbf{G}^{*F^*}$ be semisimple with $s^{12}=1$, let $\rho\in\mathcal{E}(G,s)$, let $D=\operatorname{Outdiag}(G)$ and let $d=\operatorname{lcm}(24,p)$. If $\mathbf{G}$ has type $\mathsf{E}_6$, then $\Q(\rho)\subseteq\Q(\zeta_{d/2})$. If $\mathbf{G}$ has type $\mathsf{E}_7$, then $\Q(\rho)\subseteq\Q(\zeta_d)$, and $\Q(\rho)\subseteq\Q(\zeta_{d/2})$ if $D_\rho=D\ne1$.
\end{proposition}

\begin{proof}
Let $e=24$ if $\mathbf{G}$ has type $\mathsf{E}_7$ and $p=2$, and let $e=d/2$ in all other cases. Then $o(s)$ divides $e$. So Proposition~\ref{prop:galois-conjugates} applies to $\rho$ and $e$. If $D_\rho=D$, then $\Q(\rho)\subseteq\Q(\zeta_e)$ by part~(i). This proves the assertion in this case, because $p$ is odd if $\mathbf{G}$ has type $\mathsf{E}_7$ and $D\ne1$. Let $D_\rho\ne D$. By Lemma~\ref{lem:one-dimensional-torus}(iii), we have $D_\rho=1$ and $|D|=r\ne p$.

Let $\mathbf{G}$ have type $\mathsf{E}_6$, and let $\widetilde{\rho}\in\Irr(\widetilde{G})$ be a character over $\rho$. By Lemma~\ref{lem:automorphisms-and-roots-of-unity} for $k=-1$ and complex conjugation, we have $\widetilde{\rho}\circ\varphi_{-1}=\overline{\widetilde{\rho}}$. So $\rho\circ\gamma|_G$ is a constituent of the restriction of $\overline{\widetilde{\rho}}$ to $G$. As $\widetilde{G}$ induces the inner-diagonal automorphisms of $G$, the constituents of this restriction form the $D$-orbit of $\overline{\rho}$. By Lemma~\ref{lem:one-dimensional-torus}(iii), the automorphism $\gamma$ inverts the group $D$ of order $3$. So the image of $\gamma|_G$ in $\Out(G)$ has trivial centraliser in $D$, and $\Q(\rho)\subseteq\Q(\zeta_{d/2})$ by Proposition~\ref{prop:galois-conjugates}(ii).

Let $\mathbf{G}$ have type $\mathsf{E}_7$. Then $p$ is odd, and $d=2e$. Let $t=\operatorname{lcm}(d,c(\rho))$. Every prime divisor of $t$ divides $e$ by Lemma~\ref{lem:good-primes}(i). For each prime $\ell$ dividing $t$, the units modulo $t_\ell$ that are congruent to $1$ modulo $e_\ell$ form a cyclic $\ell$-group, where we use for $\ell=2$ that $4$ divides $e$. By the Chinese remainder theorem, $H=\Gal(\Q(\zeta_t)/\Q(\zeta_e))$ is the direct product of these groups and hence is cyclic. Since $|D|=2$, the stabiliser of $\rho$ in $H$ has index at most $2$ by Proposition~\ref{prop:galois-conjugates}(i). As $[\Q(\zeta_d):\Q(\zeta_e)]=2$, this stabiliser contains $\Gal(\Q(\zeta_t)/\Q(\zeta_d))$, the unique subgroup of index~$2$ in $H$. Hence $\Q(\rho)\subseteq\Q(\zeta_d)$.
\end{proof}

\subsection{Proof of Theorem~\texorpdfstring{\ref{thm:groups-of-types-e-six-and-e-seven}}{10.1}}
We now consider the second case of Lemma~\ref{lem:nilpotent-subgroups-of-the-stabiliser}(ii). In the next lemma, we construct the groups, the element and the extension that we need for Theorem~\ref{thm:extensions-and-the-lang-steinberg-theorem} in this case. Let $F_1=\varphi_{k_0}$ with $k_0=\pm p^m$ and $m\ge1$. If the restriction of $F_1$ to $G$ normalises a group $U$ of automorphisms of $G$, then $F_1$ acts on $G\rtimes U$ by $(x,a)\mapsto(F_1(x),F_1aF_1^{-1})$. A character of $G\rtimes U$ is called \emph{$F_1$-invariant} if this automorphism fixes it.

\begin{lemma}\label{lem:invariant-extension}
Let $p$, $\mathbf{G}$, $F$ and $G=\mathbf{G}^F$ be as defined at the beginning of this section and let $(\mathbf{G}^*,F^*)$ be dual to $(\mathbf{G},F)$. Let $s\in\mathbf{G}^{*F^*}$ be semisimple with $s^{12}=1$ and let $\rho\in\mathcal{E}(G,s)$. Suppose that $D=\operatorname{Outdiag}(G)$ is nontrivial and fixes $\rho$. Let $n\ge1$ and $k_0=\pm p^m$ with $m\ge1$ be integers such that the endomorphism $F_1=\varphi_{k_0}$ in \eqref{eq:frobenius-and-graph-automorphism} satisfies $F_1^{\,n}=F$ on $\mathbf{G}$ and $\rho\circ F_1|_G=\rho$. Suppose that $k_0\equiv1$ modulo $3$ if $\mathbf{G}$ has type $\mathsf{E}_6$, and that $k_0\equiv3$ modulo $4$ if $\mathbf{G}$ has type $\mathsf{E}_7$. Then there are an element $c\in\mathbf{G}$ and a group $U$ of automorphisms of $G$ such that the following hold for the conjugates $\mathbf{S}=c\mathbf{A}c^{-1}$ and $\mathbf{X}=c\mathbf{L}c^{-1}$ of the groups $\mathbf{A}$ and $\mathbf{L}$ in Lemma~\ref{lem:one-dimensional-torus}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The group $\mathbf{S}$ centralises $\mathbf{X}$, and $F_1(x)=x^{k_0}$ for all $x\in\mathbf{S}$. The group $\mathbf{X}$ contains an element $u$ of order $d=\operatorname{lcm}(24,p)$ with $F_1(u)=u$ and $\langle u\rangle\cap\mathbf{S}=1$.
\item Every element of $U$ is the restriction of $\operatorname{Int}(x)$ to $G$ for some $x\in\mathbf{S}$ with $x^{-1}F(x)\in \Zent(\mathbf{G})$. The restriction of $F_1$ to $G$ normalises $U$, and the image of $U$ in $\Out(G)$ is $D$. Moreover, for the map $\operatorname{Int}\colon G\to\Aut(G)$ we have $\operatorname{Int}^{-1}(U)\le\mathbf{S}$.
\item The character $\rho$ has an $F_1$-invariant extension to $G\rtimes U$ with values in $\Q(\zeta_d)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By the Lang--Steinberg theorem, there is an element $c\in\mathbf{G}$ with $c^{-1}F_1(c)=v_{k_0}$ for the element $v_{k_0}$ defined before Lemma~\ref{lem:one-dimensional-torus}. Hence by Lemma~\ref{lem:one-dimensional-torus}(ii), we have $F_1(ctc^{-1})=ct^{k_0}c^{-1}$ for all $t\in\mathbf{A}$. This means that $F_1(x)=x^{k_0}$ for all $x\in\mathbf{S}$. Thus $F_1$ stabilises $\mathbf{S}$ and also $\Cent_{\mathbf{G}}(\mathbf{S})=c\mathbf{M}c^{-1}$ and its derived subgroup $\mathbf{X}$. The group $\mathbf{S}$ centralises $\mathbf{X}$, because $\mathbf{X}\le\Cent_{\mathbf{G}}(\mathbf{S})$.

The restriction of $F_1$ to $\mathbf{X}$ is a Steinberg endomorphism by Section~\ref{sec:lusztig-induction-and-the-semisimple-element}. By Lemma~\ref{lem:one-dimensional-torus}(i), the group $\mathbf{X}$ is simple and simply connected of type $\mathsf{D}_5$ or $\mathsf{E}_6$. We can therefore apply \cite[Theorem~2.2.3]{GorensteinLyonsSolomon1998} to choose Chevalley generators of $\mathbf{X}$ such that $F_1|_{\mathbf{X}}=\tau\varphi^a$ for a graph automorphism $\tau$ and an integer $a\ge1$, where $\varphi$ is the endomorphism $F_p$ of $\mathbf{X}$ for these generators. Let $\delta$ be the graph automorphism of order $2$ for the same generators. By Lemma~\ref{lem:orders-of-fixed-elements}(ii), there is an element $u\in\mathbf{X}$ of order $d$ fixed by $\varphi$ and $\delta$ with $\langle u\rangle\cap\Zent(\mathbf{X})=1$. Since $\tau=1$ or $\tau=\delta$, we have $F_1(u)=u$. As $\mathbf{X}\cap\mathbf{S}\le\Zent(\mathbf{X})$, we obtain $\langle u\rangle\cap\mathbf{S}=1$.

(ii) Let $Z=\Zent(\mathbf{G})$. As $D\ne1$, we have $|D|=r\ne p$ and $Z\le\mathbf{A}$ by Lemma~\ref{lem:one-dimensional-torus}(i),(iii). Thus $|Z|=r$ and $Z\le\mathbf{S}$. Since $k_0\equiv1$ modulo $r$, by (i) the group $Z$ is fixed pointwise by $F_1$ and hence lies in $G$. Let $b$ be the largest power of $r$ dividing $k_0^n-1$. Since the torus $\mathbf{S}$ is divisible, we can choose $x\in\mathbf{S}$ such that $x^b$ generates $Z$. Then $o(x)=rb$ because $b$ is a power of $r$. By (i), we have $x^{-1}F(x)=x^{k_0^n-1}\in Z\setminus\{1\}$. Thus $y=\operatorname{Int}(x)|_G$ belongs to $\operatorname{Inndiag}(G)$. On $G$, we have $F_1yF_1^{-1}=y^{k_0}$, and so $F_1$ normalises $U=\langle y\rangle$. If $g\in G$ induces $y^i$, then $g\in x^iZ\subseteq\mathbf{S}$ by Lemma~\ref{lem:lifts-of-automorphisms}(i). So $y^i=1$ if and only if $x^i\in Z$, that is, if and only if $b$ divides $i$. Hence $U$ has order $b$, and $\operatorname{Int}^{-1}(U)\le\mathbf{S}$. Since $x\notin G$ and $Z\le G$, the automorphism $y$ is not inner. So $U$ maps onto the group $D$ of prime order.

(iii) We first extend $\rho$ to $G\rtimes U$ and then multiply the extension by a linear character of $U$ to obtain the invariance under $F_1$ and the required field of values. The group $U$ fixes $\rho$ since its image in $\Out(G)$ is $D=D_\rho$. In type $\mathsf{E}_7$, the character $\rho$ extends to $G\rtimes U$ because $U$ is cyclic. Let $\psi$ be any such extension.

In type $\mathsf{E}_6$, we obtain $\psi$ from a character of the group $\widetilde{G}=\widetilde{\mathbf{G}}^F$ in Lemma~\ref{lem:automorphisms-and-roots-of-unity}. As $\gamma\notin\langle F_p\rangle$, the equality $F_1^{\,n}=F$ implies $k_0^n=\varepsilon q$ and hence holds also on $\widetilde{\mathbf{G}}$. Since the torus $\Zent(\widetilde{\mathbf{G}})$ contains $x^b\in Z$ and is divisible, we can choose $t\in\Zent(\widetilde{\mathbf{G}})$ with $t^b=x^b$. We do not require $F(t)=t$. Let $z=xt^{-1}$. Then $z^b=1$, and by (i) and Lemma~\ref{lem:power-map-on-the-torus} we have $F_1(z)=z^{k_0}$, since $v_{k_0}$ centralises $\Zent(\widetilde{\mathbf{G}})$. Thus $F(z)=z^{k_0^n}=z$ because $b$ divides $k_0^n-1$. As $z$ induces $y$ on $G$, the map $(g,y^i)\mapsto gz^i$ is a homomorphism from $G\rtimes U$ to $\widetilde{G}$ that commutes with $F_1$. The group $\widetilde{G}$ induces inner-diagonal automorphisms of $G$, which fix $\rho$. The quotient $\widetilde{G}/G$ is cyclic because it embeds in the one-dimensional torus $\widetilde{\mathbf{G}}/\mathbf{G}$. Thus $\rho$ extends to a character $\widetilde{\rho}$ of $\widetilde{G}$. Let $\psi$ be the composite of $\widetilde{\rho}$ with the homomorphism $(g,y^i)\mapsto gz^i$. Its restriction to $G$ is $\rho$.

In both types, we have $\Q(\rho)\subseteq K=\Q(\zeta_{d/2})$ by Proposition~\ref{prop:fields-of-values}. Let $\sigma\in\mathcal{G}_K=\Gal(\Qab/K)$. As $F_1$ and $\sigma$ fix $\rho$, by Gallagher's theorem there are unique $\lambda,a_\sigma\in\Irr(U)$ with $\psi\circ F_1=\psi\lambda$ and $\psi^\sigma=\psi a_\sigma$. Since $4$ divides $d/2$, Condition~\ref{cond:invariant-virtual-characters} holds for $G\rtimes U$ and $\rho$ with $b$ and $d/2$ in place of $n$ and $d$ by Lemma~\ref{lem:good-primes}(ii). As $a_\sigma(y)^b=1$, by Theorem~\ref{thm:fields-of-values-of-extensions} there is a root of unity $\eta$ of $r$-power order with
\begin{equation}\label{eq:root-of-unity-of-prime-power-order}
 a_\sigma(y)=\sigma(\eta)/\eta\qquad\text{for all }\sigma\in\mathcal{G}_K .
\end{equation}
We show that we can choose $\eta$ with $\eta^{k_0-1}=\lambda(y)$ if we require \eqref{eq:root-of-unity-of-prime-power-order} only for those $\sigma$ that fix $\zeta_d$.

In type $\mathsf{E}_7$, the equality $(\psi\circ F_1)^\sigma=\psi^\sigma\circ F_1$ gives $\lambda^\sigma a_\sigma=\lambda a_\sigma^{k_0}$ by uniqueness. Thus $\lambda(y)/\eta^{k_0-1}$ is a root of unity of $2$-power order in $K$ by \eqref{eq:root-of-unity-of-prime-power-order}. Its order divides $4$ by \eqref{eq:intersection-of-cyclotomic-fields}, since $p$ is odd and $(d/2)_2=4$. As $k_0\equiv3$ modulo $4$, there is an eighth root of unity $\xi$ with $\xi^{k_0-1}=\lambda(y)/\eta^{k_0-1}$. We can replace $\eta$ by $\eta\xi$ since $8$ divides $d$.

In type $\mathsf{E}_6$, let $\sigma'\in\mathcal{G}$ fix the roots of unity of $p$-power order and satisfy $\sigma'(\zeta)=\zeta^{k_0^2}$ for every root of unity $\zeta$ of order prime to $p$. The largest divisor of $d/2$ prime to $p$ divides $12$ and is prime to $k_0$. Hence $k_0^2$ is congruent to $1$ modulo this divisor, and $\sigma'\in\mathcal{G}_K$. Since $\rho\circ F_1^2|_G=\rho=\rho^{\sigma'}$, by Lemma~\ref{lem:automorphisms-and-roots-of-unity} with $k=k_0^2$ we have $\widetilde{\rho}^{\,\sigma'}=\widetilde{\rho}\circ F_1^2$. Composing with $(g,y^i)\mapsto gz^i$, we obtain $\psi^{\sigma'}=\psi\circ F_1^2=\psi\lambda^{k_0+1}$. Thus $a_{\sigma'}=\lambda^{k_0+1}$ and $\eta^{k_0^2-1}=\lambda(y)^{k_0+1}$ by \eqref{eq:root-of-unity-of-prime-power-order}. Both $\eta$ and $\lambda(y)$ have $3$-power order, and $k_0+1$ is prime to $3$. Hence $\eta^{k_0-1}=\lambda(y)$.

In both types, $F_1^{\,n}$ acts trivially on $G\rtimes U$. Iterating $\psi\circ F_1=\psi\lambda$ gives $\lambda^{(k_0^n-1)/(k_0-1)}=1$ and hence $\eta^{k_0^n-1}=1$. Thus $\eta^b=1$ by the choice of $b$. Let $\nu\in\Irr(U)$ satisfy $\nu(y)=\eta$. Then $\nu\circ F_1=\nu^{k_0}=\nu\lambda$, and $\nu^\sigma=\nu a_\sigma$ for every $\sigma\in\mathcal{G}$ fixing $\zeta_d$. So $\psi\nu^{-1}$ is an $F_1$-invariant extension of $\rho$ with values in $\Q(\zeta_d)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:groups-of-types-e-six-and-e-seven}]
Let $\rho\in\Irr(G)$ and let $\overline{B}$ be a nilpotent subgroup of $\Out(G)_\rho$. We have to prove that the relation $\succeq$ holds for $\rho$ with respect to the full inverse image of $\overline{B}$ in $\Aut(G)$. As the relation $\succeq$ of Definition~\ref{def:relation-between-character-triples} is compatible with isomorphisms, we may replace $\rho$ and $\overline{B}$ by their conjugates under an element of $\Aut(G)$. So by Lemma~\ref{lem:nilpotent-subgroups-of-the-stabiliser}(i),(ii), we may assume that $\Out(G)_\rho=D_\rho\rtimes E_\rho$, that $\rho$ extends to $G\rtimes E_\rho$, and that either $\overline{B}\le E_\rho$ or $D_\rho=D\ne1$ and $\overline{B}\le D\times\Cent_{E_\rho}(D)$. Let $(\mathbf{G}^*,F^*)$ be dual to $(\mathbf{G},F)$ and let $s\in\mathbf{G}^{*F^*}$ be a semisimple element with $\rho\in\mathcal{E}(G,s)$. By Theorem~\ref{thm:order-of-the-semisimple-element}, we may assume that $s^{12}=1$. By Lemma~\ref{lem:surjective-homomorphism}, we may replace $\overline{B}$ by a larger subgroup of $\Out(G)_\rho$. So it is sufficient to consider the following two cases.

\proofcase{1}{For the chosen character $\rho\in\Irr(G)$, the subgroup $\overline{B}$ of $\Out(G)_\rho$ is the image in $\Out(G)$ of the stabiliser $E_\rho$ of $\rho$ in the group $E$ of Lemma~\ref{lem:nilpotent-subgroups-of-the-stabiliser}.}
Let $B=E_\rho$, regarded as a subgroup of $\Aut(G)$. The number $d=\operatorname{lcm}(24,p)$ occurs in Table~\ref{tab:orders-of-fixed-elements}, and we apply Corollary~\ref{cor:even-divisor} with $\varphi=F_p$ and $\delta=\gamma$. By Proposition~\ref{prop:fields-of-values}, we have $\Q(\rho)\subseteq\Q(\zeta_d)$. If $B\cap\langle\gamma|_G\rangle\ne1$, then $\mathbf{G}$ has type $\mathsf{E}_6$ and hence $\Q(\rho)\subseteq\Q(\zeta_{d/2})$. Since $8$ divides $d$ and $\rho$ extends to $G\rtimes E_\rho$, condition (a) holds. Condition (b) holds by Lemma~\ref{lem:good-primes}(ii). So the relation $\succeq$ holds for $\rho$ with respect to $\operatorname{Inn}(G)B$, the full inverse image of $\overline{B}$.

\proofcase{2}{The group $D=\operatorname{Outdiag}(G)$ is nontrivial and fixes $\rho$, and $\overline{B}=D\times C$ with $C=\Cent_{E_\rho}(D)$.}
Let $n=|C|$ and $F_1=\varphi_{k_0}$ be as in Lemma~\ref{lem:nilpotent-subgroups-of-the-stabiliser}(iii), where we choose $k_0\equiv3$ modulo $4$ in type $\mathsf{E}_7$. The restriction $g=F_1|_G$ generates $C$ and hence fixes $\rho$. So we can apply Lemma~\ref{lem:invariant-extension} to obtain $\mathbf{S}$, $\mathbf{X}$, $u$ and $U$. By part~(ii), the element $g$ normalises $U$, and $U$ maps onto $D$. Hence $B=U\langle g\rangle$ is a group with image $D\times C=\overline{B}$ in $\Out(G)$. We apply Theorem~\ref{thm:extensions-and-the-lang-steinberg-theorem} to $B$.

By Lemma~\ref{lem:invariant-extension}(ii), the elements of $U$ have lifts of degree~$0$, which are conjugations by elements of $\mathbf{S}$. Since $\deg F=n\deg F_1$, an element of $Ug^i$ has a lift of degree~$0$ only if $n$ divides $i$, and then $g^i=1$. So the subgroup $B_0$ of Lemma~\ref{lem:lifts-of-automorphisms}(iii) is $U$. As $\mathbf{S}$ centralises the connected group $\mathbf{X}$, we have $\mathbf{X}\le\mathbf{J}=(\mathbf{G}^{B_0})^\circ$. Inner automorphisms of $G$ also have lifts of degree~$0$. So $M=\operatorname{Int}^{-1}(B)$ is equal to $\operatorname{Int}^{-1}(U)$, and by Lemma~\ref{lem:invariant-extension}(ii) it is contained in $\mathbf{S}$.

(a) The element $u\in\mathbf{X}\le\mathbf{J}$ has order $d$. It is fixed by $F_1$ and hence by $F=F_1^{\,n}$ and $g$, and it is fixed by $U$. So $u\in\Cent_G(B)$. We have $\langle u\rangle\cap M\le\langle u\rangle\cap\mathbf{S}=1$. In particular, $M\ne G$.

(b) Let $V=U$, and let $\psi$ be the extension of $\rho$ to $G\rtimes U$ in Lemma~\ref{lem:invariant-extension}(iii). It is invariant under $g$ and $U$ and hence under $B$.

(c) The values of $\psi$ lie in $\Q(\zeta_d)$, and hence the values of the character $\omega$ in Theorem~\ref{thm:extensions-and-the-lang-steinberg-theorem} also lie in this field. As $d$ is even, $o(\omega)$ divides $d$, and we obtain $K=\Q(\zeta_d)$ and $e=d$.

(d) Since $4$ divides $d$ and $B$ fixes $\rho$, Condition~\ref{cond:invariant-virtual-characters} holds by Lemma~\ref{lem:good-primes}(ii).

By Theorem~\ref{thm:extensions-and-the-lang-steinberg-theorem}, the relation $\succeq$ holds for $\rho$ with respect to $\operatorname{Inn}(G)B$, the full inverse image of $\overline{B}$. This completes the proof.
\end{proof}

\section{Proof of the main theorem}

\begin{proof}[Proof of Theorem~\ref{thm:feit-conjecture}]
By Theorem~\ref{thm:reduction-to-universal-covering-groups}, it is enough to show that the universal covering group $\widehat{S}$ satisfies Condition~\ref{cond:quasisimple-groups} for every nonabelian finite simple group $S$. By the classification of finite simple groups \cite[Classification Theorem]{GorensteinLyonsSolomon1994}, the group $S$ is an alternating group, a sporadic group or a simple group of Lie type. For the alternating groups, the sporadic groups and the Tits group ${}^2F_4(2)'$, the assertion holds by Theorem~\ref{thm:universal-covering-groups}(i).

Let $S$ be any other simple group of Lie type. By \cite[Theorems~2.2.6 and 2.2.7(b) and Definition~2.2.8]{GorensteinLyonsSolomon1998}, the group $S$ is isomorphic to $G/\Zent(G)$ for a quasisimple group $G=\mathbf{G}^F$, where $\mathbf{G}$ is a simple simply connected algebraic group with a Steinberg endomorphism $F$, or $S$ is isomorphic to the derived subgroup of $\mathrm{Sp}_4(2)$, $G_2(2)$ or ${}^2G_2(3)$. By \cite[Table~II]{GorensteinLyonsSolomon1994}, these derived subgroups are isomorphic to $\mathfrak{A}_6$, $\PSU_3(3)$ and $\PSL_2(8)$, respectively. We may therefore assume that $S\cong G/\Zent(G)$ for a quasisimple group $G=\mathbf{G}^F$. By Theorem~\ref{thm:universal-covering-groups}(ii), it is enough to verify Condition~\ref{cond:quasisimple-groups} for one such group $G$.

Let $p$ be the characteristic of $\mathbf{G}$. After conjugating $F$ as in Section~\ref{sec:lusztig-induction-and-the-semisimple-element}, we may assume that $F$ is the product of a power $F_p^f$ with $f\ge1$ and a graph automorphism, or that $G$ is one of the groups ${}^2B_2(q)$, ${}^2G_2(q)$ and ${}^2F_4(q)$, where $q=p^f$ with $f$ odd. By \cite[Theorem~2.2.7(b)]{GorensteinLyonsSolomon1998}, the quasisimple group $G$ is none of the groups $\mathrm{Sp}_4(2)$, $G_2(2)$, ${}^2B_2(2)$, ${}^2G_2(3)$ and ${}^2F_4(2)$, which are excluded in Theorems~\ref{thm:groups-of-types-b-c-and-d} and~\ref{thm:exceptional-groups-with-trivial-centre}. For type $\mathsf{A}_n$, we use Theorem~\ref{thm:special-linear-and-unitary-groups} and Lemma~\ref{lem:surjective-homomorphism}. In types $\mathsf{E}_6$ and $\mathsf{E}_7$, the assertion follows from Theorem~\ref{thm:groups-of-types-e-six-and-e-seven}. We apply Theorem~\ref{thm:exceptional-groups-with-trivial-centre} to the Suzuki and Ree groups and to the groups of types $\mathsf{G}_2$, $\mathsf{F}_4$ and $\mathsf{E}_8$. In the remaining cases, $\mathbf{G}$ has type $\mathsf{C}_n$ with $n\ge2$, type $\mathsf{B}_n$ with $n\ge3$ or type $\mathsf{D}_n$ with $n\ge4$. If $p=2$ and $n\ge3$, then the types $\mathsf{B}_n$ and $\mathsf{C}_n$ with the same $f$ lead to isomorphic simple groups by \cite[Table~II]{GorensteinLyonsSolomon1994}, and in this case we choose $\mathsf{C}_n$ in place of $\mathsf{B}_n$. So we can apply Theorem~\ref{thm:groups-of-types-b-c-and-d}. This completes the proof of Theorem~\ref{thm:feit-conjecture}.
\end{proof}

\end{document}